%% file: latex source/dodecahedron_foreworded_paper-v2.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={},pdftitle={The dodecahedron web: integrated referee draft, version 5}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposedtheorem}[theorem]{Proposed theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\J}{J^\sharp}
\newcommand{\CF}{CF^\sharp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\End}{End}

\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\input{figures/foam_styles}
\title{The dodecahedron web and its instanton homology}
\author{P. B. Kronheimer and T. S. Mrowka}
\date{November 2026}
\begin{document}
\maketitle

\input{sections/foreword}

\begin{abstract}
For the planar dodecahedron web $D$, the octahedral diagram of instanton
homology reduces the possible values of $\dim_{\F}\J(D)$ to $60$ and
$64$. The remaining choice is determined by three coefficients of a
secondary map. We give a proposed proof that all three vanish and that
the dimension is $64$. We express the coefficients as counts of instantons
on specified foam cobordisms with one-parameter families of metrics.
The index calculation requires these instantons to have negative action.
An estimate uniform under neck stretching excludes them when the
perturbations are sufficiently small. The construction includes local
Floer complexes with zero differential, the marking calculation for
excision, and a simultaneous choice of regular perturbations compatible
with the families. Exact matrices and the supporting foam calculations
are provided separately.
\end{abstract}

\begingroup\small
\tableofcontents
\endgroup
\clearpage

\input{sections/introduction}
\input{sections/finite}

\input{sections/local_models}
\input{sections/localization}
\input{sections/operation}
\input{sections/geometry}
\input{sections/energy}
\input{sections/conclusion}
\appendix
\input{sections/computation}

\end{document}

%% file: latex source/figures/foam_styles.tex
\definecolor{foamBlue}{RGB}{37,92,125}
\definecolor{foamFloor}{RGB}{224,237,244}
\definecolor{foamDot}{RGB}{166,66,22}
\tikzset{foamWeb/.style={black,line width=.65pt},
  foamSeam/.style={foamBlue,line width=.85pt,dash pattern=on 2pt off 1.2pt},
  foamVertexLabel/.style={font=\fontsize{7}{8}\selectfont,inner sep=.3pt,fill=white,fill opacity=.85,text opacity=1}}

%% file: latex source/sections/foreword.tex
\section*{Foreword}\label{foreword:section}

With the exception of this foreword, the present paper is entirely AI-generated by
ChatGPT Astra 6, in response to prompts provided by the human authors. Some earlier
input came also from Claude Fable.

In \cite{KM-web}, an $\mathrm{SO}(3)$ instanton homology of webs was defined, and it was
conjectured there that the dimension of this instanton homology was equal to the
number of Tait colorings of the web if the web was planar. The correctness of this
conjecture would lead to a proof of the four-color theorem, independent of
the work of Appel and Haken. Since 2013, an important test case has been the
dodecahedron web. It has 60 Tait colorings. The dimension of its instanton
homology was eventually shown to be bounded below by 60 and bounded above by 64 (with
the latter bound being due to David Boozer in unpublished work). The paper here
presents a proposed proof that the instanton homology has dimension 64, contradicting
the conjecture.

The AI-generated text uses the term ``proposed theorem'' not because any gaps or
weaknesses in the argument are known, but because the paper has not been subject to
any human expert review. We use the same language, and for the same reason. In particular,
the authors make no claim to have examined the argument in any detail, though its
architecture is clear. The authors believe that a human-readable version of the
proof, written to high journal-ready standards, could be considerably shorter, and
the intention is to produce such a version in due course. The work in its present
form is being provided here because timeliness seems valuable.

The argument begins with algebraic steps which reduce the calculation of the
dimension to determining whether three mod-2 scalars vanish. Each scalar is a count of
instantons on a closed foam equipped with a 1-parameter family of metrics. All three
scalars are shown to vanish by demonstrating that the relevant instantons would live
in moduli spaces with negative action.

The paper is accompanied by the LaTeX source for this foreworded version, as well as
the original source from ChatGPT. The latter is in a folder which includes also
ChatGPT's extensive calculations which underlie the algebraic parts of the
argument.

\subparagraph{Acknowledgements.} The work of the first author was
supported by NSF grant
DMS-2304877. Both
authors were supported by Simons Foundation Awards \#994330 and \#14760-09,
\emph{Simons Collaboration on New Structures in Low-Dimensional
Topology}.
\clearpage

%% file: latex source/sections/introduction.tex
\section{Introduction}\label{intro:section}

A web is a trivalent graph embedded in $\mathbb R^3$, with the local
model of three coplanar rays at each vertex. A Tait coloring assigns one
of three colors to each edge, with three distinct colors at each vertex.
Colors are labelled: two colorings related by a permutation of the
colors are counted separately.

The instanton homology $\J(K)$ associates a finite-dimensional vector
space over $\F$ to a web $K$. It is defined in \cite{KM-web} using
$SO(3)$ orbifold connections. The local isotropy group at an edge
acts on the fiber by a nontrivial involution; at a vertex, the
isotropy representation is the standard Klein four-group in $SO(3)$. A disjoint Hopf link, placed
near infinity and equipped with marking data, removes automorphisms
from the configuration space. We use this marked theory throughout.

A foam is a cobordism between webs, with three sheets meeting along
seams and with isolated tetrahedral points allowed. It induces a map
on $\J$. Foams may also carry dots on their facets; each dot imposes
a degree-one cohomological constraint in the moduli-space count.
The elementary relations between these maps make it possible to
calculate $\J$ for many planar webs. In particular, a bigon, triangle
or square face can be removed by the relations in
\cite[Section~6]{KM-web}.

For planar webs the conjecture of \cite{KM-web} is
\[
 \dim_{\F}\J(K)=\#\{\text{Tait colorings of }K\}.
\]
The planar dodecahedron $D$ is the first test case to which none of
these three face reductions applies. It has sixty Tait colorings.
The deformation constructed in \cite{KM-def} gives the lower bound
$\dim\J(D)\geq60$: its generic rank is the Tait count, and the
undeformed dimension is at least this rank
\cite[Theorem~1.2 and Corollary~1.3]{KM-def}.

Choose an edge of $D$ and consider the local replacements used in the
octahedral diagram of \cite{KM-tri}. The webs agree outside a disk
containing this edge and its two endpoints. We denote this common
exterior by $E$; it is shown in Figure~\ref{fig:dodecahedron-exterior}.
Three of the resulting closed webs, denoted $K_0,K_1,L_1$, can be
reduced by the elementary face relations. Their homology groups and
the maps between them can therefore be calculated. The six local
pictures, together with the maps in the octahedron, are drawn in
Figure~\ref{fig:octahedron}.

\input{figures/dodecahedron_exterior}

The octahedron does not determine $\J(D)$ from these calculations
alone. There remains a map $h$ between subquotients of the known
groups. It is obtained by lifting through one map in an exact
triangle and then applying another; its definition is given in
\eqref{alg:h}. The calculation in Section~\ref{alg:section} gives
\begin{equation}\label{intro:reduction}
 \dim\J(D)=64-2\rk h,\qquad
 h=\iota
 \begin{pmatrix}0&\alpha&\chi\\\alpha&0&\beta\\\chi&\beta&0\end{pmatrix}
 \rho,
\end{equation}
where $\iota$ is injective and $\rho$ is surjective. Thus the unknown
part of the calculation consists of three coefficients in $\F$.
A nonzero alternating $3\times3$ matrix over $\F$ has rank two, so
the two remaining possibilities are $60$ and $64$. The upper bound
here is $64$, correcting the value $70$ reported in the earlier papers.

\begin{proposedtheorem}[Dodecahedron dimension]\label{intro:main}
For the planar dodecahedron web $D$, the three coefficients in
\eqref{intro:reduction} vanish:
\[
 \alpha=\beta=\chi=0,\qquad \dim_{\F}\J(D)=64.
\]
\end{proposedtheorem}

The proposed conclusion would give a counterexample to the planar
Tait-coloring conjecture. The word \emph{proposed} records the status
of the argument: the complete proof has not received independent
expert verification. In particular, the finite calculation leaving
$60$ or $64$ must be distinguished from the local perturbation,
excision and index arguments used here to select $64$. A proof of
the simultaneous choice of geometric data is included as
Theorem~\ref{en:simultaneous-data}, and the argument is assembled in
Section~\ref{conclusion:section}.

\subsection{Outline of the proof}

We first explain how the finite calculation is related to the geometry.
A foam from the empty web to a web $K$ determines an element of
$\J(K)$, since $\J(\varnothing)=\F$. Reversing the cobordism gives
a foam from $K$ to the empty web, and hence a linear functional on
$\J(K)$. Composing these two foams gives a closed foam whose invariant
is the value of the functional on the element. This is the pairing
used to verify bases and compute matrices in Section~\ref{alg:section}.
The reflection is in the cobordism coordinate; it is not an additional
operation on the planar web.

For $K_0,K_1,L_1$, repeated face reductions supply collections of
such foams. Evaluating their pairings gives dimensions $48,36,72$
and gives the two map ranks $35,11$ needed for the octahedron.
Dots on edges of the common exterior act on all the groups and
commute with all the maps. The resulting module relations, together
with the two extensions in the octahedron, constrain $h$ to the
form in \eqref{intro:reduction}. Specified incoming foams and
outgoing foams then extract its three coefficients. No identification
of $\J$ with a combinatorial foam homology is used.

To determine these coefficients we need more than relations on
homology. The definition of a secondary map involves choosing a
primitive for a boundary in a Floer complex. An arbitrary algebraic
choice of primitive would give no control over the topology of the
four-manifolds on which the relevant moduli spaces are defined. We instead
construct the primitive by counting instantons over specified
one-parameter families of metrics and perturbations.

The construction begins with the small webs that occur in the local
foam relations. In Section~\ref{lm:section} we choose perturbations
for which their actual Floer complexes have zero differential.
A relation between relative homology classes on one of these webs
is then an equality between the corresponding relative chains.
Section~\ref{loc:section} inserts these local relations into the
larger cobordisms and constructs the required chain homotopies by
stretching necks and applying excision. Combining the homotopies
along the sequence of face reductions gives a single primitive for
both source cycles that we need. Section~\ref{op:section} compares
this construction with the secondary map $h$, using the family
which proves the exact triangle for the three $L$-webs.

One point in excision requires particular care. Cutting the composite
of the Hopf-excision cobordism and its reverse produces two torus
ends. Each has two determinant-one lifts of its flat connection,
but the two lifts cannot be quotiented independently. The marking
data identify pairs by the simultaneous interchange
$(i,j)\mapsto(i+1,j+1)$, with indices in $\mathbb Z/2$.
There are consequently two joint states,
\[
 \mathcal T_\Delta=\F\mathfrak a\oplus\F\mathfrak b,
 \qquad \mathfrak a=[00]=[11],\quad \mathfrak b=[01]=[10].
\]
Both the flat cylinder and the pair of caps select the matching state
$\mathfrak a$, with multiplicity one. Section~\ref{loc:torus-geometry}
explains the geometry and marking data behind this assertion.

The final step is an index and action argument. Compose each incoming
foam, one-parameter operation and outgoing foam to obtain a capped
four-dimensional configuration $(X,\Sigma)$. Section~\ref{geo:section}
calculates the part of its index independent of the instanton action:
\[
 I_{\mathrm{top}}
 =-\tfrac32(\chi(X)+\sigma(X))+
   \chi(\Sigma)+\tfrac12\nu(\Sigma)-\tfrac12\tau(\Sigma)=\tfrac52.
\]
Here $\nu(\Sigma)$ is the foam self-intersection number and
$\tau(\Sigma)$ is the number of tetrahedral points. Including the
one family parameter and the dot constraints, a zero-dimensional
moduli space would have action $-1/16$ in the three-dot case or
$-3/16$ in the two-dot case.

For an unperturbed anti-self-dual connection the action is
nonnegative. With holonomy perturbations it need not be, but the
energy identity gives a lower bound $\kappa\geq-\delta$, where
$\delta$ bounds the total error introduced by the perturbations.
We must make this error less than $1/16$ for all the cobordisms and
families just described, uniformly as their necks become long.
Section~\ref{en:section} constructs compatible regular data with
this property. Both required negative action values are then
excluded, so the three counts vanish.

\subsection{Conventions}

All vector spaces are over $\F$. In Section~\ref{alg:section},
$A,B,C,W$ denote homology groups. In the later sections the same
letters denote geometric Floer complexes for the same webs, with
homology $HA,HB,HC,HW$. We retain the symbols for cobordism maps
when passing to homology, specifying the level when it matters.
Matrices act on column vectors. Basis subscripts are one-based;
arrays and branch indices in the supporting code are zero-based
unless otherwise stated.

All action comparisons retain the relative bundle class. The normal
number $\nu$ is the self-intersection of
\cite[Definition~2.5]{KM-web}, not the full relative Euler number of
the squared normal bundle. We use no absolute integer grading on
general $\J$. The auxiliary degree labels in the finite data are
not such a grading, and the obstruction calculation does not use them.

We take the theory of marked bifold connections, elliptic gauge fixing
and ordinary Floer compactification from the cited papers. The
additional local perturbations, families and index calculations are
developed here. The framed arcs and the specified augmentation of the
terminal web are part of the geometric data. An isomorphism between
homology groups does not identify their boundary webs: for example,
the two composites in the triangle relation have theta and prism
boundaries, respectively.

The supporting files contain both the exact linear algebra and the
lists of foam moves used to obtain its input. The former can check
ranks and identities once the matrices have been supplied; the latter
record the geometric calculation of those matrices. Neither replaces
a proof of transversality or gluing. Appendix~\ref{app:computation}
describes how to reproduce the calculations and the scope of the
checks. 

%% file: latex source/figures/dodecahedron_exterior.tex
\input{figures/exterior_paths}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.75pt,line cap=round,line join=round]
  \begin{scope}[xshift=-5.15cm,scale=.62]
    \drawDodecahedralExterior
    \draw (portNW)--(v0)--(portNE);
    \draw (portSW)--(v1)--(portSE);
    \draw[line width=1.45pt] (v0)--(v1);
    \fill (v0) circle[radius=1.8pt];
    \fill (v1) circle[radius=1.8pt];
    \node[font=\small,inner sep=1pt,anchor=east] at (1.05,.68) {$0$};
    \node[font=\small,inner sep=1pt,anchor=east] at (1.05,-.68) {$1$};
    \node[font=\normalsize] at (.35,-4.40) {$D=L_0$};
  \end{scope}
  \begin{scope}[scale=.62]
    \drawDodecahedralExterior
    \node[font=\small,inner sep=1pt,anchor=south west] at (-.39,1.54) {$9$};
    \node[font=\small,inner sep=1pt,anchor=south west] at (2.29,1.70) {$10$};
    \node[font=\small,inner sep=1pt,anchor=north west] at (2.29,-1.70) {$2$};
    \node[font=\small,inner sep=1pt,anchor=north west] at (-.39,-1.54) {$11$};
    \node[font=\normalsize] at (.35,-4.40) {$E$};
  \end{scope}
  \begin{scope}[xshift=5.15cm,scale=.62]
    \drawDodecahedralExterior
    \draw (portNE)--(1.16889297,0.18193783);
    \draw (1.00277702,-0.18193783)--(portSW);
    \draw (portNW)--(portSE);
    \node[font=\normalsize] at (.35,-4.40) {$K_2$};
  \end{scope}
\end{tikzpicture}
\caption{The dodecahedron $D$, the common exterior $E$, and $K_2$,
shown with the same planar exterior. Delete the portion inside the dashed
circle, including the bold edge $01$, to obtain $E$. Its four ends lead
to the labelled vertices $9,10,2,11$, in northwest, northeast, southeast
and southwest order. Reinsert two crossing arcs to obtain $K_2$; the
northwest--southeast arc passes over the other arc. The same four ends are used
in Figure~\ref{fig:octahedron}.}
\label{fig:exterior-webs}
\label{fig:dodecahedron-exterior}
\end{figure}

%% file: latex source/sections/finite.tex
\section{The octahedral calculation}\label{alg:section}

In this section we calculate the three homology groups in the octahedron
which are accessible by face reductions, together with the maps between
them. Exactness then expresses $\dim\J(D)$ in terms of one remaining
map $h$. The edge operators impose further conditions on $h$, leaving
the three coefficients in \eqref{intro:reduction}.

All the calculations here are on homology, over $\F$. In particular,
we do not require a Floer complex with zero differential for any of
the three large webs $K_0,K_1,L_1$. When we say that these webs can be
reduced, we mean by bigon, triangle and square relations; this has
nothing to do with reducibility of a connection.

\subsection{The webs and the octahedron}

The local pictures are those of \cite[Figure~1]{KM-tri}, reproduced
with our notation in Figure~\ref{fig:octahedron}. Outside the displayed
disk every web agrees with the exterior $E$ in
Figure~\ref{fig:dodecahedron-exterior}. Thus a local picture specifies
an entire closed web, not just a tangle considered in isolation.

For the calculations we also fix vertex labels. Regard $D$ as the
planar embedding of the generalized Petersen graph $G(10,2)$.
Its vertices are $0,\ldots,19$, and its unordered edges are
\begin{equation}\label{alg:Dedges}
 \{i,i+1\},\quad \{i,10+i\},\quad
 \{10+i,10+(i+2)\},\qquad i\in\mathbb Z/10.
\end{equation}
Only the indices within each set of ten vertices are reduced modulo ten.
Choose the edge joining $0$ to $1$. Delete its two endpoints and
the five edges incident to them. The remaining graph has 25 edges
and four vertices of valence two, labelled $(9,10,2,11)$ in cyclic
order. To regard it as the exterior $E$, attach a short arc from
each of these vertices to the boundary of the deleted disk. The
boundary points are northwest, northeast, southeast and southwest,
respectively. We use the same four labels for these attaching points.
The short arcs are suppressed in the following edge-list notation:
adding an edge between two of these labels means joining the
corresponding arcs through the disk. The three webs needed for the
calculation are
\begin{align}
 K_0&=E+\{9,10\}+\{2,11\},\nonumber\\
 K_1&=E+\{9,11\}+\{10,2\},\label{alg:webs}\\
 L_1&=E+\{20,21\}+\{20,9\}+\{20,11\}
                    +\{21,10\}+\{21,2\}.\nonumber
\end{align}
These are embedded using the planar exterior of $D$. To specify the
embedding for the supporting calculations, take the twelve simple
five-cycles of \eqref{alg:Dedges} as the faces. Orient the
lexicographically first cycle positively and orient the others so
that adjacent faces traverse their common edge in opposite directions.
This records the cyclic order of edges at each vertex, up to the
initial choice of orientation. The full lists are in
\texttt{support/finite/graph\_labels.json}.

Put
\[
 A=\J(K_0),\quad B=\J(K_1),\quad C=\J(L_1),\quad
 W=\J(K_2),\quad F=\J(L'_2),\quad M=\J(D).
\]
Here $D=L_0$. In $K_2$, the northwest--southeast arc passes below
the northeast--southwest arc, as drawn in the figures. The crossing
is a projection of two disjoint arcs in $\mathbb R^3$, not a vertex
of the web. The pertinent exact triangles of
\cite{KM-tri} are
\begin{align}
 A\xrightarrow{a}W\xrightarrow{r}C\xrightarrow{s}A,&\qquad
 W\xrightarrow{b}B\xrightarrow{t}M\xrightarrow{q}W,
 \label{alg:triangles}\\
 A\xrightarrow{\gamma}B\xrightarrow{\lambda}F\xrightarrow{\kappa}A,&\qquad
 C\xrightarrow{\eta}F\xrightarrow{\zeta}M\xrightarrow{\xi}C.
 \nonumber
\end{align}
The identities needed below are
\begin{equation}\label{alg:oct-identities}
 ba=\gamma,\qquad \kappa\eta=s,\qquad \lambda b=\eta r.
\end{equation}
The map $\gamma$ comes from the saddle cobordism between the two
smoothings. The foam defining $s$ has this saddle together with a
disk along the internal edge of $L_1$ that disappears. A dot on an
edge outside the disk can be moved through any of these cobordisms.
Consequently all the maps commute with the edge operators on $E$.

\input{sections/octahedron}

We collect these commuting edge operators into an algebra $R$.
For each of the 25 full edges of $E$, take one generator, represented
geometrically by a dot on that edge in the product cobordism.
The algebra is commutative.  At a trivalent exterior vertex, with incident
variables $x,y,z$, impose
\begin{equation}\label{alg:vertex-relations}
 x+y+z=0,\qquad xy+xz+yz=0,\qquad xyz=0.
\end{equation}
At a port the third variable means the sum of the two full-edge variables
incident to that vertex.  Impose the quadratic and cubic relations there
as well.  Each edge variable satisfies $x^3=0$.  These are the actual edge
relations of \cite{KM-web}; the algebra is not replaced by its image in
$\End(A\oplus B\oplus C)$.  Eliminating the 14 independent linear
relations leaves eleven generators.  A presentation uses their 55
commutators, the 18 quadratic and 18 cubic vertex relations, and their
eleven cubes.  The cube of any dependent edge follows from
\eqref{alg:vertex-relations}: if $z=x+y$, then
$x^2+xy+y^2=xy(x+y)=0$ implies $x^3=y^3=z^3=0$.

We now isolate the information about the two unknown groups $W,F$
which is needed to recover $M$. Set
\begin{equation}\label{alg:subquotients}
 V=\ker s,\quad U=\coker\gamma,\quad P=\coker s,\quad
 Z=\ker\gamma,\quad Q=Z/\im s.
\end{equation}
If $v\in V=\ker s$, exactness gives a lift $w\in W$ with $r(w)=v$.
Apply $b$ and pass to $U=B/\im\gamma$. This defines the secondary map
$h:V\to U$ by
\begin{equation}\label{alg:h}
 h(v)=[b(w)].
\end{equation}
Two choices differ by $a(x)$, and $ba(x)=\gamma(x)$, so this is well-defined.
The same observation with each exterior dot proves that $h$ is $R$-linear.

\begin{proposition}\label{alg:rank-formula}
For the octahedron \eqref{alg:triangles},
\[
 \dim M=\dim A+\dim B+\dim C
               -2\rk s-2\rk\gamma-2\rk h.
\]
\end{proposition}
\begin{proof}
Exactness gives
$\dim W=\dim A+\dim C-2\rk s$.
The subspace $\im\gamma$ lies in $\im b$ by $ba=\gamma$, and the image
of $\im b$ in $B/\im\gamma$ is precisely $\im h$.  Thus
$\rk b=\rk\gamma+\rk h$.  Apply the dimension identity for the second
triangle in \eqref{alg:triangles}.
\end{proof}

\subsection{Bases defined by foams}

We next explain the bases used to calculate the maps $s$ and $\gamma$.
A foam $I$ from the empty web to $K$ gives a class
$\J(I)(1)\in\J(K)$. The elementary face relations provide such
classes by reversing a sequence of reductions of $K$ to small webs.
For a bigon there are two creation foams, distinguished by a dot;
for a square the two resolutions give two collections of classes.
A triangle has a single reduction. Repeating the process for
$K_0,K_1,L_1$ ends at theta webs.

There is also a direct way to check that the resulting classes form
bases. Reflect a creation foam $I$ in the cobordism coordinate to
obtain $\overline I$, now a cobordism from $K$ to the empty web.
It defines a functional $\J(K)\to\F$. Joining $I_i$ to
$\overline I_j$ produces a closed dotted foam, whose invariant is
the pairing of the two classes. We will calculate these pairings
using the foam relations of \cite{KM-web}. Thus the matrix input
comes from maps in $\J$ itself; no comparison with a combinatorial
foam theory is assumed.

Here are the ordering conventions which specify the classes uniquely.
Give every graph the lexicographic ordering of
its unordered edge list.  Find a cycle by depth-first search, starting at
the least vertex and taking incident edges in this order.  Search first
for a bigon, then a triangle, then a square.  Use the standard creation
foams for the inverse reductions.  A new vertex produced by triangle
collapse receives the least unused label greater than every current label.
For a square with cyclically ordered exterior legs $0,1,2,3$, the two
branches are ordered $(01,23)$ and $(03,12)$.  The search is repeated in
each branch, in depth-first order.  For these three webs every selected
cycle is facial in the inherited rotation system.  This is a finite
check, recorded with the full reduction trees.

A bigon contributes the undotted creation and the creation with a dot on
its first cycle edge. At a terminal theta web use the six foams
\[
 x^iy^j\theta_-,\qquad 0\leq i\leq2,\quad0\leq j\leq1,
\]
where $\theta_-$ is the standard foam from the empty web to the
theta web, and $x,y$ place dots on its first two facets at the
outgoing edges. These are the ``half-foams'' used below: each has
one empty end, and becomes a closed foam after composition with a
reflected half-foam. Several examples are drawn in
Section~\ref{alg:foam-pictures}. Exponents and branches
are ordered lexicographically; the complete basis records give the edge
and stage of every dot.  Write the resulting classes as
$A_1,\ldots,A_{48}$, $B_1,\ldots,B_{36}$ and
$C_1,\ldots,C_{72}$.  The dimension formulas for bigons, triangles and
squares in \cite[Propositions 6.5--6.8]{KM-web} give the same dimensions.
Ignoring dots, the branch sizes are
\begin{equation}\label{alg:branch-sizes}
 A:(24,6,6,12),\qquad B:(12,12,12),\qquad
 C:(12,12,12,12,12,12).
\end{equation}
The assertion that these particular half-foams are bases can also be checked
by their nonsingular Gram matrices, as follows.

For $X=A,B,C$, let $I_i^X$ denote the creation foam representing
the $i$th class in the corresponding group. Its reflection
$\overline I_i^X$ has the opposite direction. The pairing matrix and
the matrices obtained by inserting $s$ or $\gamma$ between two
such foams are
\begin{align*}
 G_X(j,i)&=\J(\overline I_j^X I_i^X),\\
 P_s(j,i)&=\J(\overline I_j^A s I_i^C),&
 P_\gamma(j,i)&=\J(\overline I_j^B\gamma I_i^A).
\end{align*}
We compose from right to left in these formulas. For example,
$P_s(j,i)$ is obtained by creating $C_i$, applying the foam for $s$,
and closing with the reflection of the foam for $A_j$.
The ordinary product Hopf marking stays outside all these moves.
A \emph{movie} describes the resulting foam by its successive
three-dimensional slices. There are 97 movies after the dots have
been forgotten. Different dot placements give the remaining matrix
entries without introducing further underlying foams.

The closed foams can be evaluated by removing pairs of tetrahedral
points and then applying neck-cutting. The following form of
neck-cutting is convenient for this calculation.
Suppose a facet closes to an embedded disk $\Delta$, with boundary traversing
one seam circle once and with two distinct other incident facets.  Put $d$
dots on $\Delta$, and let $F_{a,b}$ be the foam obtained by deleting
$\Delta$ and its seam, capping the two other facets by parallel copies of
$\Delta$, and putting $a,b$ dots on the new caps.  Embedded neck-cutting
and the theta evaluation give
\begin{equation}\label{alg:disk-peel}
 \J(F)=\sum_{u,v=0}^2\Theta(d,u,v)\J(F_{2-u,2-v}),
\end{equation}
where $\Theta(d,u,v)=1$ exactly when $(d,u,v)$ is a permutation of
$(0,1,2)$.  Indeed, two small disjoint push-offs of $\Delta$ supply the
framed surgery disks in the adjacent sheets.  Neck-cutting separates a
standard theta foam from $F_{2-u,2-v}$.  This proves
\eqref{alg:disk-peel} by \cite[Propositions 5.6 and 6.1]{KM-web}.
No compression disk inferred solely from an abstract surface is used.

The supporting record specifies the facets of each movie after
separating them along the seams, their Euler characteristics, the
order in which their boundaries traverse the seams, and the
locations of the dots throughout the reductions.
A nonbipartite seam graph gives zero by
\cite[Corollary 8.5]{KM-web}, with dots covered by the dotted form of
Proposition 8.2, or by dot-to-handle replacement.
Otherwise use the embedded cancellation of two tetrahedral points along
a seam, \cite[Proposition 6.7]{KM-web}.  Its local boundary is the triangular
prism of Figure 11.  Follow the three seam-leg pairings and the bands on the
opposite corners.  After cancellation the certificate checks trivial sheet
monodromy and three distinct facets at every seam circle.  A connected
facet with Euler characteristic one and one boundary component is then an
embedded disk to which \eqref{alg:disk-peel} applies.  Repetition leaves
spheres in $\mathbb R^3$, evaluated by
\cite[Proposition 5.3]{KM-web}.  Dots are retained on tracked facets at
every step.

\begin{center}
\begin{tabular}{lrrr}
\hline
Family & Movies & Nonbipartite & Reduced to spheres\\\hline
$\overline I_j^A I_i^A$ &16&6&10\\
$\overline I_j^B I_i^B$ &9&2&7\\
$\overline I_j^C I_i^C$ &36&6&30\\
$\overline I_j^A s I_i^C$ &24&7&17\\
$\overline I_j^B\gamma I_i^A$ &12&9&3\\\hline
Total &97&30&67\\\hline
\end{tabular}
\end{center}

The full list of movies and local replacements is supplied with the
draft. These geometric calculations are distinct from the subsequent
linear algebra: checking a matrix rank does not establish that its
entries are the invariants of the specified embedded foams.
The evaluations use the listed relations for $\J$ and do not assume
a general equality between $J^\flat$ and $\J$.

\begin{proposition}[Finite pairing calculation]\label{alg:finite-input}
The specified half-foams have nonsingular Gram matrices of ranks
$48,36,72$.  In these bases, the capped evaluations and the exterior dot
evaluations give the matrices supplied with this draft, with
\begin{equation}\label{alg:input-ranks}
 \dim(A,B,C)=(48,36,72),\qquad
 \rk s=35,\qquad \rk\gamma=11.
\end{equation}
\end{proposition}
\begin{proof}[Computational proof and its scope]
Construct the 97 movies by stacking the specified reduction half-foams
and, when appropriate, the saddle or unzip.  The certificate applies the
preceding embedded moves, and evaluates their decorations by
\eqref{alg:disk-peel} and the sphere rule.  Nonsingularity of $G_X$,
together with the independently known dimensions, proves basis
completeness.  The matrices of the actual maps are consequently
\[
 s=G_A^{-1}P_s,\qquad \gamma=G_B^{-1}P_\gamma.
\]
Adding a dot at an exterior edge computes its action by the same method.
The full binary matrices and the move-by-move certificate are supporting
data.  The independently written checker accompanying this draft verifies
\eqref{alg:input-ranks}, the vertex relations and all subquotient and
intertwining identities from these matrices.  It does not constitute a
second implementation of the geometric movie evaluator.
\end{proof}

It follows already that $\dim W=50$ and
\begin{equation}\label{alg:64minus}
 \dim\J(D)=64-2\rk h.
\end{equation}
The dimensions of $(P,Z,Q,U,V)$ are $(13,37,2,25,37)$.

\subsection{The two extension constraints}

Commuting with the edge operators is not the only condition on $h$.
It must occur in the actual octahedron, in which the unknown groups
$W$ and $F$ are extensions of known $R$-modules. We spell out the
conditions for these extensions to exist. This turns the remaining
restriction on $h$ into a linear calculation, without trying to
construct $W$ or $F$ geometrically.

The exact sequences
\begin{align}
 0\longrightarrow Q\longrightarrow P\xrightarrow{\bar\gamma}B
       \longrightarrow U\longrightarrow0,&\label{alg:yoneda-bottom}\\
 0\longrightarrow V\longrightarrow C\xrightarrow{s_Z}Z
       \longrightarrow Q\longrightarrow0&\label{alg:yoneda-top}
\end{align}
define classes $e\in\operatorname{Ext}^2_R(U,Q)$ and
$f\in\operatorname{Ext}^2_R(Q,V)$.  The actual octahedron implies
$h^*e=0$ and $h_*f=0$. The following equations express these two
conditions directly in terms of the edge-operator matrices.

Choose vector-space splittings of the short exact sequences furnished by
\eqref{alg:triangles}.  For $0\to P\to W\to V\to0$, an exterior
generator acts by
\[
 \begin{pmatrix}P_e&\omega_e\\0&V_e\end{pmatrix},
 \qquad b=(\bar\gamma,f_0).
\]
The condition that $b$ be $R$-linear and induce $h$ is
\begin{equation}\label{alg:bottom-equations}
 B_e f_0+f_0V_e=\bar\gamma\omega_e,\qquad \pi f_0=h,
\end{equation}
where $\pi:B\to U$ is the quotient.  In addition the upper triangular
matrices must obey every relation of $R$.
For $0\to U\xrightarrow{\lambda}F\xrightarrow{\kappa}Z\to0$,
write the action and $\eta$ as
\[
 \begin{pmatrix}U_e&\omega'_e\\0&Z_e\end{pmatrix},
 \qquad \eta=\begin{pmatrix}g_0\\s_Z\end{pmatrix}.
\]
Then
\begin{equation}\label{alg:top-equations}
 U_e g_0+g_0C_e=\omega'_e s_Z,\qquad g_0i_V=h,
\end{equation}
where $i_V:V\hookrightarrow C$ is the inclusion.  The second equality
follows from $\eta r=\lambda b$.
These equations prove necessity of both extension constraints without
asserting that their solutions are realizable by geometric octahedra.

For completeness, the relation equations are linear, including cubic
relations.  If a word $w=e_1\cdots e_k$ acts on an extension of $Y$ by
$X$, its upper-right block is
\begin{equation}\label{alg:linear-relations}
 \sum_{j=1}^k X_{e_1}\cdots X_{e_{j-1}}
       \omega_{e_j}Y_{e_{j+1}}\cdots Y_{e_k}.
\end{equation}
For a polynomial relation, sum these expressions over its words.  There is
exactly one unknown block in each term.  Thus
\eqref{alg:bottom-equations} and \eqref{alg:top-equations}, together with
\eqref{alg:linear-relations}, are finite binary linear systems.

\begin{proposition}[Computed obstruction space]\label{alg:alternating}
There are an injection $\iota:\F^3\to U$ and a surjection
$\rho:V\to\F^3$, specified in the supporting data, such that the actual
map $h$ has the form
\begin{equation}\label{alg:H}
 h=\iota H\rho,\qquad
 H=\begin{pmatrix}0&\alpha&\chi\\
                  \alpha&0&\beta\\
                  \chi&\beta&0\end{pmatrix}.
\end{equation}
In particular $\rk h$ is zero or two, and $\dim\J(D)$ is 64 or 60.
\end{proposition}
\begin{proof}[Exact finite verification]
First solve all equations $U_eh=hV_e$ on the 925 entries of $h$; their
solution space has dimension 48.  Next solve the two full extension systems,
retaining all entries as unknowns and eliminating extension variables
before the entries of $h$.  No grading or restriction to homogeneous
extensions is imposed.  For the eleven-generator presentation above the
results are
\begin{center}
\begin{tabular}{lrrrr}
\hline
System & Variables & Rank & Constraints on $h$ & Allowed $h$ dimension\\\hline
\eqref{alg:bottom-equations} &7548&6928&922&3\\
\eqref{alg:top-equations} &12900&11868&922&3\\\hline
\end{tabular}
\end{center}
The two projected three-dimensional subspaces agree.  Their union with
the three coefficient matrices of $\iota H\rho$ still has dimension
three.  The checks also give $\rk\iota=\rk\rho=3$, proving the asserted
normal form for every admissible $h$.  The independently written program
\texttt{support/finite/check\_finite.py} constructs these ungraded systems
directly from the stored edge matrices.  It imports no code from the
original evaluator and uses a different set of eleven independent edges.
Its outputs include the newly computed bases of both projected spaces.

Finally, a nonzero alternating $3\times3$ matrix over $\F$ has rank two:
a nonzero off-diagonal entry gives a nonsingular $2\times2$ minor, whereas
its determinant vanishes.  Injectivity of $\iota$ and surjectivity of
$\rho$ preserve rank.  Apply \eqref{alg:64minus}.
\end{proof}

\subsection{Extracting the three coefficients}

To use gauge theory to calculate $h$, we need to express its three
coefficients by specified foams at the incoming and outgoing ends.
The following choices do this. They fix the coordinates in the
normal form \eqref{alg:H}, as well as the dots which will enter the
index calculation. Put
\begin{align*}
 c_1&=C_{14}+C_{19},\\
 c_2&=C_4+C_{40}+C_{65}+C_{68},\\
 c_3&=C_2+C_{14}+C_{15}+C_{27}+C_{38}+C_{50}+C_{51}+C_{67}.
\end{align*}
These satisfy $s(c_j)=0$ and $\rho(c_j)=e_j$.  Here and below we identify
$V$ with its inclusion in $C$. Reflecting the foam which represents
$B_i$ gives a cobordism from $K_1$ to the empty web. Let
$\operatorname{cap}(B_i):B\to\F$ be the resulting functional.
Its value on $B_j$ is $G_B(i,j)$, so its matrix is the $i$th row
of the pairing matrix, rather than the $i$th coordinate covector.
Define
\begin{align*}
 \ell_1&=\operatorname{cap}(B_2)+\operatorname{cap}(B_7),\\
 \ell_2&=\operatorname{cap}(B_{33}),\\
 \ell_3&=\operatorname{cap}(B_2)+\operatorname{cap}(B_{15})
           +\operatorname{cap}(B_{19})+\operatorname{cap}(B_{26}).
\end{align*}
Each $\ell_i$ annihilates $\im\gamma$ and so descends to $U$.
The supporting matrices verify $\ell_i\iota=e_i^T$; equivalently this can
be checked against the three quotient lifts
\begin{align*}
 x_1&=B_{11}+B_{18},\\
 x_2&=B_4+B_8+B_9+B_{16}+B_{17}+B_{21}+B_{28},\\
 x_3&=B_6+B_{11},
\end{align*}
for which $[x_j]=\iota(e_j)$ and $\ell_i(x_j)=\delta_{ij}$.
Consequently only two sources and two caps are needed:
\begin{equation}\label{alg:scalar-tests}
 \alpha=\ell_2h(c_1),\qquad
 \beta=\ell_2h(c_3),\qquad
 \chi=\ell_1h(c_3).
\end{equation}
Every summand of $c_1,c_3$ has one dot; the cap $B_{33}$ has two dots,
and each of $B_2,B_7$ has one dot.  Thus the three geometric expressions
have respectively three, three and two dots.  All dot locations are
specified by the stage and edge labels in the basis data.

For the last coefficient, it is essential to retain the two caps
together. It is their sum
$\operatorname{cap}(B_2)+\operatorname{cap}(B_7)$ that annihilates
$\im\gamma$; this is not asserted for either summand separately.
The source and cap identities, with the caps interpreted as the
pairing-matrix rows just described, are checked by the independent
linear-algebra calculation.

The classes $c_j$ are represented by the corresponding sums of actual
relative foam cycles for any compatible geometric Floer data.  The equality
$s(c_j)=0$ in this section means that their images are boundaries, not
that the image chain is literally zero. Sections~\ref{loc:section}
and~\ref{op:section} construct primitives for those boundaries and
identify the resulting secondary operation with \eqref{alg:h};
Section~\ref{en:section} supplies their simultaneous analytic control.

\input{sections/half_foam_pictures}

%% file: latex source/sections/octahedron.tex
\input{figures/web_macros}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,line width=.65pt,
 every node/.style={font=\small},
 vertex/.style={circle,minimum size=1.38cm,inner sep=0pt},
 arrow/.style={->,shorten >=3pt,shorten <=3pt}]
\node[vertex] (F) at (0,3.4) {};
\node[vertex] (M) at (-3.25,.8) {};
\node[vertex] (C) at (3.25,.8) {};
\node[vertex] (B) at (-3.25,-2.6) {};
\node[vertex] (A) at (3.25,-2.6) {};
\node[vertex] (W) at (0,-5.2) {};
\draw[arrow] (F)--node[above left]{$\zeta$}(M);
\draw[arrow] (C)--node[above right]{$\eta$}(F);
\draw[arrow] (B)--node[left]{$t$}(M);
\draw[arrow] (C)--node[right]{$s$}(A);
\draw[arrow] (A)--node[below right]{$a$}(W);
\draw[arrow] (W)--node[below left]{$b$}(B);
\draw[arrow] (M)--node[above]{$\xi$}(C);
\draw[arrow] (A)--node[below]{$\gamma$}(B);
\draw[arrow,preaction={draw=white,line width=3.5pt}]
  (B)--node[pos=.66,left,fill=white,inner sep=1pt]{$\lambda$}(F);
\draw[arrow,preaction={draw=white,line width=3.5pt}]
  (F)--node[pos=.66,right,fill=white,inner sep=1pt]{$\kappa$}(A);
\draw[arrow,preaction={draw=white,line width=3.5pt}]
  (M)--node[pos=.64,left,fill=white,inner sep=1pt]{$q$}(W);
\draw[arrow,preaction={draw=white,line width=3.5pt}]
  (W)--node[pos=.64,right,fill=white,inner sep=1pt]{$r$}(C);
\foreach \p in {F,M,C,B,A,W}
  \filldraw[fill=white,draw=black!65,densely dotted] (\p) circle (.69);
\begin{scope}[shift={(F)},scale=.69]\webLtwoprime\end{scope}
\begin{scope}[shift={(M)},scale=.69]\webLzero\end{scope}
\begin{scope}[shift={(C)},scale=.69]\webLone\end{scope}
\begin{scope}[shift={(B)},scale=.69]\webKone\end{scope}
\begin{scope}[shift={(A)},scale=.69]\webKzero\end{scope}
\begin{scope}[shift={(W)},scale=.69]\webKtwo\end{scope}
\node[above,align=center] at (0,4.18) {$L'_2$\\$F=\J(L'_2)$};
\node[left,align=center] at (-4.02,.8) {$L_0=D$\\$M=\J(D)$};
\node[right,align=center] at (4.02,.8) {$L_1$\\$C=\J(L_1)$};
\node[left,align=center] at (-4.02,-2.6) {$K_1$\\$B=\J(K_1)$};
\node[right,align=center] at (4.02,-2.6) {$K_0$\\$A=\J(K_0)$};
\node[below,align=center] at (0,-5.98) {$K_2$\\$W=\J(K_2)$};
\end{tikzpicture}
\caption{The octahedron of \cite[Figure~1]{KM-tri}, with the local webs
and the homology groups used here shown together. Each dotted circle is
filled into the common exterior $E$ of Figure~\ref{fig:exterior-webs},
without rotating the four ends. The four exact triangles are those in
\eqref{alg:triangles}; the other faces express composition identities.
The northwest--southeast strand passes over in $K_2$ and under in $L'_2$,
as in the source figure. Intersections of arrows are not vertices.}
\label{fig:octahedron}
\end{figure}

%% file: latex source/figures/web_macros.tex
\providecommand{\webKzero}{%
  \draw (-.707107,.707107) .. controls (-.43,.32) and (-.22,.32) .. (0,.32)
        .. controls (.22,.32) and (.43,.32) .. (.707107,.707107);
  \draw (-.707107,-.707107) .. controls (-.43,-.32) and (-.22,-.32) .. (0,-.32)
        .. controls (.22,-.32) and (.43,-.32) .. (.707107,-.707107);}
\providecommand{\webKone}{\begin{scope}[rotate=90]\webKzero\end{scope}}
\providecommand{\webKtwo}{%
  \draw (-.707107,-.707107)--(-.11,-.11);
  \draw (.11,.11)--(.707107,.707107);
  \draw (-.707107,.707107)--(.707107,-.707107);}
\providecommand{\webCrossUnder}{%
  \draw (-.707107,.707107)--(-.11,.11);
  \draw (.11,-.11)--(.707107,-.707107);
  \draw (-.707107,-.707107)--(.707107,.707107);}
\providecommand{\webLzero}{%
  \webKzero\draw (0,.32)--(0,-.32);
  \fill (0,.32) circle (1.25pt);\fill (0,-.32) circle (1.25pt);}
\providecommand{\webLone}{\begin{scope}[rotate=90]\webLzero\end{scope}}
\providecommand{\webLtwoprime}{%
  \webCrossUnder\draw (-.38,-.38)--(.38,-.38);
  \fill (-.38,-.38) circle (1.25pt);\fill (.38,-.38) circle (1.25pt);}

%% file: latex source/sections/half_foam_pictures.tex
\subsection{Pictures of the source and cap foams}\label{alg:foam-pictures}

We illustrate some of these basis elements before turning to the gauge
theory. The pairs $C_{14},C_{19}$ and $B_2,B_7$ each have a common
underlying undotted foam; the two members of each pair differ only in
the position of one dot. We include $B_{33}$ as well, since the expression
for $\alpha$ in \eqref{alg:scalar-tests} uses $C_{14}+C_{19}$ at its
incoming end and $\operatorname{cap}(B_{33})$ at its outgoing end.
The caps of $B_2$ and $B_7$ occur in the expression for $\chi$.

It is easiest to draw the foams in the direction of reduction, from the
web to the empty web. The creation foam is obtained by reversing this
direction. Outside the face being reduced, the edges sweep out product
sheets, or ``walls''. Within that face, sheets close off or join along
seams as in Figure~\ref{fig:elementary-foams}. There are several such
levels in a complete half-foam. In particular, a triangle reduction
has a tetrahedral point, where four seams meet. The representatives
of $C_{14},C_{19}$ have two tetrahedral points; those of $B_2,B_7$
have five, and that of $B_{33}$ has three. A single shaded subset of
the original planar web would not, by itself, specify these recorded
constructions.

\begin{figure}[p]
\centering
\resizebox{.95\textwidth}{!}{\input{figures/local_foam_models}}
\caption{Transparent views of the elementary reduction foams. Time
increases upwards. Black curves are boundary webs, blue curves are
seams, and the shaded regions are sheets. The faint vertical sides
bound the displayed portion of the product sheets. The corners may
be rounded. Each local model is extended by the product outside its
support; the terminal theta cap has no outgoing web.}
\label{fig:elementary-foams}
\end{figure}

Figures~\ref{fig:C-half-foams}--\ref{fig:B33-half-foam} give the complete
reduction sequences for these examples. In each frame the shaded region
is the planar face to which the next elementary foam is applied.
Thus it marks the support of a move, rather than an additional sheet
lying in the incoming slice. The dashed blue curves are the projections
of its seam arcs; at a triangle the fourth seam leaves the plane towards
the new vertex. The web is redrawn between frames, with its inherited
cyclic orders retained; a different face may be chosen as the unbounded
face. Vertex names are those of the reduction record;
a name may be reused after its previous vertex has disappeared.

The tuple below a frame gives the vertices of the selected face in
cyclic order. At a square, $(01)(23)$ or $(03)(12)$ specifies which
successive positions in that tuple are joined by the seam arcs.
A colored dot on an edge means a dot on the incident facet, just inside
the collar of that slice. It does not mean a marked vertex of the web.
Frame numbers start at one; edge numbers in the dot annotations retain
the zero-based convention of the supporting records. In the first two
movies the marked positions are alternatives: each of the indicated
half-foams has one dot. In the movie for $B_{33}$ both positions are used.

\clearpage
\begin{figure}[p]
\centering
\input{figures/half_foam_C}
\caption{The common reduction movie for $C_{14}$ and $C_{19}$, beginning
with $L_1$. Read the frames from left to right, then downwards. The
creation foams run through these elementary cobordisms in reverse.
The choices at the three squares are part of the specification.}
\label{fig:C-half-foams}
\end{figure}
\begin{figure}[p]
\centering
\input{figures/half_foam_B}
\caption{The common reduction movie for $B_2$ and $B_7$, beginning with
$K_1$. These are the two dotted caps whose sum defines $\ell_1$.
The five triangle steps account for the five tetrahedral points of
the undotted foam.}
\label{fig:B-half-foams}
\end{figure}
\begin{figure}[p]
\centering
\input{figures/half_foam_B33}
\caption{The reduction movie for $B_{33}$ after the first two triangle
steps of Figure~\ref{fig:B-half-foams}. The different square resolution
at step 3 changes the subsequent movie. Both indicated dots are present.
This cap represents $\ell_2$, which is used in the tests for $\alpha$
and $\beta$.}
\label{fig:B33-half-foam}
\end{figure}
\clearpage

%% file: latex source/figures/local_foam_models.tex
\begin{tikzpicture}[x={(.85cm,0cm)},y={(.38cm,.40cm)},z={(0cm,.95cm)},
  line cap=round,line join=round,
  sheet/.style={fill=foamFloor,fill opacity=.7,draw=none},
  wall/.style={fill=black!7,fill opacity=.6,draw=none},
  boundary/.style={black,line width=.85pt},
  seam/.style={foamBlue,line width=1.05pt},
  collar/.style={black!40,line width=.45pt}]
\begin{scope}
  \coordinate (l) at (-1,0,0);\coordinate (r) at (1,0,0);
  \coordinate (u) at (0,.65,0);\coordinate (d) at (0,-.65,0);
  \coordinate (q) at (0,0,.85);
  \coordinate (el) at (-1.7,0,0);\coordinate (er) at (1.7,0,0);
  \coordinate (tl) at (-1.7,0,1.9);\coordinate (tr) at (1.7,0,1.9);
  \path[wall] (el)--(l)--(q)--(r)--(er)--(tr)--(tl)--cycle;
  \path[sheet] (l)--(u)--(r)--(q)--cycle;
  \path[sheet] (l)--(d)--(r)--(q)--cycle;
  \draw[collar] (el)--(tl) (er)--(tr);
  \draw[boundary] (el)--(l)--(u)--(r)--(er) (l)--(d)--(r) (tl)--(tr);
  \draw[seam] (l)--(q)--(r);
  \foreach \v in {l,r}{\fill (\v) circle[radius=1.3pt];}
  \draw[-{Latex[length=1.7mm]},black!55] (-2.35,0,.2)--(-2.35,0,1.6)
    node[midway,left,font=\footnotesize] {$t$};
  \node[font=\small] at (0,0,3.05) {Bigon};
  \node[font=\footnotesize,align=center] at (0,0,-1.35)
    {two disks on a common seam\\and one sheet continuing upwards};
\end{scope}
\begin{scope}[shift={(7,0,0)}]
  \coordinate (a) at (-1,-.6,0);\coordinate (b) at (1,-.6,0);
  \coordinate (c) at (0,1,0);
  \coordinate (ea) at (-1.6,-.96,0);\coordinate (eb) at (1.6,-.96,0);
  \coordinate (ec) at (0,1.6,0);
  \coordinate (ta) at (-1.6,-.96,2);\coordinate (tb) at (1.6,-.96,2);
  \coordinate (tc) at (0,1.6,2);
  \coordinate (T) at (0,-.067,1);\coordinate (v) at (0,-.067,2);
  \path[wall] (c)--(ec)--(tc)--(v)--(T)--cycle;
  \path[wall] (a)--(ea)--(ta)--(v)--(T)--cycle;
  \path[wall] (b)--(eb)--(tb)--(v)--(T)--cycle;
  \path[sheet] (a)--(b)--(T)--cycle;
  \path[sheet] (b)--(c)--(T)--cycle;
  \path[sheet] (c)--(a)--(T)--cycle;
  \draw[collar] (ea)--(ta) (eb)--(tb) (ec)--(tc);
  \draw[boundary] (a)--(b)--(c)--cycle (ea)--(a) (eb)--(b) (ec)--(c)
    (ta)--(v)--(tb) (v)--(tc);
  \draw[seam] (a)--(T)--(b) (c)--(T)--(v);
  \foreach \w in {a,b,c,v}{\fill (\w) circle[radius=1.3pt];}
  \fill[foamBlue] (T) circle[radius=2.2pt];
  \node[font=\footnotesize,text=foamBlue,right=3pt] at (T) {$T$};
  \node[font=\small] at (0,0,3.05) {Triangle};
  \node[font=\footnotesize,align=center] at (0,0,-1.35)
    {four seams meet at $T$;\\$T$ is a tetrahedral point};
\end{scope}
\begin{scope}[shift={(0,0,-6)}]
  \coordinate (a) at (-.9,-.9,0);\coordinate (b) at (.9,-.9,0);
  \coordinate (c) at (.9,.9,0);\coordinate (d) at (-.9,.9,0);
  \coordinate (ea) at (-1.45,-1.45,0);\coordinate (eb) at (1.45,-1.45,0);
  \coordinate (ec) at (1.45,1.45,0);\coordinate (ed) at (-1.45,1.45,0);
  \coordinate (ta) at (-1.45,-1.45,1.9);\coordinate (tb) at (1.45,-1.45,1.9);
  \coordinate (tc) at (1.45,1.45,1.9);\coordinate (td) at (-1.45,1.45,1.9);
  \coordinate (p) at (0,-.9,.9);\coordinate (q) at (0,.9,.9);
  \path[wall] (ed)--(d)--(q)--(c)--(ec)--(tc)--(td)--cycle;
  \path[sheet] (a)--(p)--(b)--(c)--(q)--(d)--cycle;
  \path[sheet] (a)--(b)--(p)--cycle;
  \path[sheet] (c)--(d)--(q)--cycle;
  \path[wall] (ea)--(a)--(p)--(b)--(eb)--(tb)--(ta)--cycle;
  \draw[collar] (ea)--(ta) (eb)--(tb) (ec)--(tc) (ed)--(td);
  \draw[boundary] (a)--(b)--(c)--(d)--cycle
    (ea)--(a) (eb)--(b) (ec)--(c) (ed)--(d) (ta)--(tb) (tc)--(td);
  \draw[seam] (a)--(p)--(b) (c)--(q)--(d);
  \foreach \v in {a,b,c,d}{\fill (\v) circle[radius=1.3pt];}
  \node[font=\small] at (0,0,3.05) {Square: one of the two resolutions};
  \node[font=\footnotesize,align=center] at (0,0,-1.35)
    {two seam arcs; rotate the local picture\\through $90^\circ$ for the other resolution};
\end{scope}
\begin{scope}[shift={(7,0,-6)}]
  \coordinate (l) at (-1.5,0,0);\coordinate (r) at (1.5,0,0);
  \coordinate (u) at (0,.9,0);\coordinate (d) at (0,-.9,0);
  \coordinate (q) at (0,0,1.45);
  \path[sheet] (l)--(u)--(r)--(q)--cycle;
  \path[sheet] (l)--(r)--(q)--cycle;
  \path[sheet] (l)--(d)--(r)--(q)--cycle;
  \draw[boundary] (l)--(u)--(r)--(d)--cycle (l)--(r);
  \draw[seam] (l)--(q)--(r);
  \foreach \v in {l,r}{\fill (\v) circle[radius=1.3pt];}
  \node[font=\small] at (0,0,3.05) {Terminal theta cap};
  \node[font=\footnotesize,align=center] at (0,0,-1.35)
    {three disks sharing one seam interval;\\the outgoing web is empty};
\end{scope}
\end{tikzpicture}

%% file: latex source/figures/half_foam_C.tex
\begin{tikzpicture}[line cap=round,line join=round]
\begin{scope}[shift={(0.0,0.0)}]
\fill[foamFloor] (0.94037,-0.82365)--(1.07418,-0.41182)--(1.20799,0.00000)--(1.07418,0.41182)--(0.94037,0.82365)--(0.81469,0.41182)--(0.68900,0.00000)--(0.81469,-0.41182)--cycle;
\draw[foamSeam] (0.94037,-0.82365) .. controls (0.97076,-0.36241) and (1.05997,-0.08786) .. (1.20799,0.00000);
\draw[foamSeam] (0.94037,0.82365) .. controls (0.91540,0.36241) and (0.83161,0.08786) .. (0.68900,0.00000);
\draw[foamWeb] (0.94037,-0.82365)--(0.59006,-1.07817)--(0.23974,-1.33269);
\draw[foamWeb] (0.94037,-0.82365)--(1.07418,-0.41182)--(1.20799,0.00000);
\draw[foamWeb] (0.94037,-0.82365)--(0.81469,-0.41182)--(0.68900,0.00000);
\draw[foamWeb] (0.23974,-1.33269)--(0.33596,-1.62885)--(0.43219,-1.92500);
\draw[foamWeb] (0.23974,-1.33269)--(-0.19328,-1.33269)--(-0.62630,-1.33269);
\draw[foamWeb] (0.43219,-1.92500)--(-0.69930,-1.55736)--(-1.83078,-1.18972);
\draw[foamWeb] (0.43219,-1.92500)--(1.13149,-0.96250)--(1.83078,0.00000);
\draw[foamWeb] (-1.83078,-1.18972)--(-1.83078,0.00000)--(-1.83078,1.18972);
\draw[foamWeb] (-1.83078,-1.18972)--(-1.57886,-1.00668)--(-1.32694,-0.82365);
\draw[foamWeb] (-1.83078,1.18972)--(-1.57886,1.00668)--(-1.32694,0.82365);
\draw[foamWeb] (-1.83078,1.18972)--(-0.69930,1.55736)--(0.43219,1.92500);
\draw[foamWeb] (-1.32694,0.82365)--(-0.97662,1.07817)--(-0.62630,1.33269);
\draw[foamWeb] (-1.32694,0.82365)--(-1.46075,0.41182)--(-1.59456,-0.00000);
\draw[foamWeb] (-0.62630,1.33269)--(-0.53007,1.03654)--(-0.43385,0.74038);
\draw[foamWeb] (-0.62630,1.33269)--(-0.19328,1.33269)--(0.23974,1.33269);
\draw[foamWeb] (-0.43385,0.74038)--(-0.70281,0.37019)--(-0.97177,-0.00000);
\draw[foamWeb] (-0.43385,0.74038)--(-0.24869,0.37019)--(-0.06353,0.00000);
\draw[foamWeb] (0.94037,0.82365)--(1.07418,0.41182)--(1.20799,0.00000);
\draw[foamWeb] (0.94037,0.82365)--(0.59006,1.07817)--(0.23974,1.33269);
\draw[foamWeb] (0.94037,0.82365)--(0.81469,0.41182)--(0.68900,0.00000);
\draw[foamWeb] (-0.43385,-0.74038)--(-0.53007,-1.03654)--(-0.62630,-1.33269);
\draw[foamWeb] (-0.43385,-0.74038)--(-0.70281,-0.37019)--(-0.97177,-0.00000);
\draw[foamWeb] (-0.43385,-0.74038)--(-0.24869,-0.37019)--(-0.06353,0.00000);
\draw[foamWeb] (1.20799,0.00000)--(1.51939,0.00000)--(1.83078,0.00000);
\draw[foamWeb] (-0.62630,-1.33269)--(-0.97662,-1.07817)--(-1.32694,-0.82365);
\draw[foamWeb] (1.83078,0.00000)--(1.13149,0.96250)--(0.43219,1.92500);
\draw[foamWeb] (-1.32694,-0.82365)--(-1.46075,-0.41182)--(-1.59456,-0.00000);
\draw[foamWeb] (0.43219,1.92500)--(0.33596,1.62885)--(0.23974,1.33269);
\draw[foamWeb] (-1.59456,-0.00000)--(-1.28316,-0.00000)--(-0.97177,-0.00000);
\draw[foamWeb] (-0.06353,0.00000)--(0.31274,0.00000)--(0.68900,0.00000);
\fill (0.94037,-0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.08195,-0.92651) {2};
\fill (0.23974,-1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.18566,-1.16626) {3};
\fill (0.43219,-1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.48627,-2.09143) {4};
\fill (-1.83078,-1.18972) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.97236,-1.29258) {5};
\fill (-1.83078,1.18972) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.97236,1.29258) {6};
\fill (-1.32694,0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.18536,0.72079) {7};
\fill (-0.62630,1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.68038,1.49913) {8};
\fill (-0.43385,0.74038) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.27192,0.80675) {9};
\fill (0.94037,0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.08195,0.92651) {10};
\fill (-0.43385,-0.74038) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.27192,-0.80675) {11};
\fill (1.20799,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.30799,0.22000) {12};
\fill (-0.62630,-1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.68038,-1.49913) {13};
\fill (1.83078,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.00578,0.00000) {14};
\fill (-1.32694,-0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.18536,-0.72079) {15};
\fill (0.43219,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.48627,2.09143) {16};
\fill (-1.59456,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.76956,0.00000) {17};
\fill (0.23974,1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.18566,1.16626) {18};
\fill (-0.97177,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.05122,-0.15593) {19};
\fill (-0.06353,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.06353,0.22000) {20};
\fill (0.68900,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.68900,-0.22000) {21};
\node[font=\small] at (0,2.37) {1. $L_1$: square};
\node[font=\footnotesize] at (0,-2.48) {$(2,12,10,21)$\quad $(01)(23)$};
\end{scope}
\begin{scope}[shift={(5.25,0.0)}]
\fill[foamFloor] (-1.30149,-1.42426)--(-1.04714,-0.81969)--(-0.99621,-0.39976)--(-1.32329,-0.13151)--(-1.92500,0.12954)--(-1.79057,-0.71852)--cycle;
\draw[foamSeam] (-1.30149,-1.42426)--(-1.39728,-0.56070);
\draw[foamSeam] (-0.99621,-0.39976)--(-1.39728,-0.56070);
\draw[foamSeam] (-1.92500,0.12954)--(-1.39728,-0.56070);
\fill[foamBlue] (-1.39728,-0.56070) circle[radius=1.7pt];
\draw[foamWeb] (-1.30149,-1.42426)--(-1.04714,-0.81969)--(-0.99621,-0.39976);
\draw[foamWeb] (-1.30149,-1.42426)--(-0.55464,-1.84791)--(0.30207,-1.90556);
\draw[foamWeb] (-1.30149,-1.42426)--(-1.79057,-0.71852)--(-1.92500,0.12954);
\draw[foamWeb] (-0.99621,-0.39976)--(-0.74129,-0.29746)--(-0.50072,-0.20093);
\draw[foamWeb] (-0.99621,-0.39976)--(-1.32329,-0.13151)--(-1.92500,0.12954);
\draw[foamWeb] (-0.50072,-0.20093)--(-0.47881,0.13172)--(-0.37881,0.44744);
\draw[foamWeb] (-0.50072,-0.20093)--(-0.25494,-0.42616)--(0.03556,-0.58518);
\draw[foamWeb] (-0.37881,0.44744)--(-0.08339,0.45058)--(0.15575,0.38939);
\draw[foamWeb] (-0.37881,0.44744)--(-0.62548,0.83202)--(-1.09894,1.58579);
\draw[foamWeb] (0.15575,0.38939)--(0.29457,0.58571)--(0.50019,0.73405);
\draw[foamWeb] (0.15575,0.38939)--(0.26206,0.10516)--(0.38172,-0.17372);
\draw[foamWeb] (0.50019,0.73405)--(0.74580,0.56548)--(0.96149,0.38583);
\draw[foamWeb] (0.50019,0.73405)--(0.48877,1.12113)--(0.55464,1.84791);
\draw[foamWeb] (0.96149,0.38583)--(0.92981,0.10691)--(0.86886,-0.18468);
\draw[foamWeb] (0.96149,0.38583)--(1.25471,0.50349)--(1.79057,0.71852);
\draw[foamWeb] (1.67816,-0.95193)--(1.09894,-1.58579)--(0.30207,-1.90556);
\draw[foamWeb] (1.67816,-0.95193)--(1.12817,-0.47228)--(0.86886,-0.18468);
\draw[foamWeb] (1.67816,-0.95193)--(1.92500,-0.12954)--(1.79057,0.71852);
\draw[foamWeb] (0.30207,-1.90556)--(0.12315,-1.03359)--(0.03556,-0.58518);
\draw[foamWeb] (-1.92500,0.12954)--(-1.67816,0.95193)--(-1.09894,1.58579);
\draw[foamWeb] (0.03556,-0.58518)--(0.25120,-0.38324)--(0.38172,-0.17372);
\draw[foamWeb] (-1.09894,1.58579)--(-0.30207,1.90556)--(0.55464,1.84791);
\draw[foamWeb] (0.38172,-0.17372)--(0.61773,-0.21963)--(0.86886,-0.18468);
\draw[foamWeb] (0.55464,1.84791)--(1.30149,1.42426)--(1.79057,0.71852);
\fill (-1.30149,-1.42426) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.41954,-1.55345) {3};
\fill (-0.99621,-0.39976) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.15862,-0.46493) {4};
\fill (-0.50072,-0.20093) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.33831,-0.13576) {5};
\fill (-0.37881,0.44744) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.55229,0.42445) {6};
\fill (0.15575,0.38939) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.03883,0.25918) {7};
\fill (0.50019,0.73405) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.65382,0.81786) {8};
\fill (0.96149,0.38583) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.79908,0.32065) {9};
\fill (1.67816,-0.95193) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.83038,-1.03828) {11};
\fill (0.30207,-1.90556) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.32946,-2.07840) {13};
\fill (-1.92500,0.12954) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.09961,0.14128) {14};
\fill (0.03556,-0.58518) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.10570,-0.68849) {15};
\fill (-1.09894,1.58579) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.19862,1.72963) {16};
\fill (0.38172,-0.17372) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.20722,-0.16045) {17};
\fill (0.55464,1.84791) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.60495,2.01552) {18};
\fill (0.86886,-0.18468) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.03781,-0.13904) {19};
\fill (1.79057,0.71852) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.95298,0.78369) {20};
\node[font=\small] at (0,2.37) {2. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(3,4,14)$};
\end{scope}
\begin{scope}[shift={(10.5,0.0)}]
\fill[foamFloor] (-0.79064,-0.31727)--(-0.74320,-0.01178)--(-0.65260,0.29647)--(-0.93024,0.61930)--(-1.52951,1.20081)--(-1.92500,0.27518)--(-1.80469,-0.72419)--(-1.14219,-0.45834)--cycle;
\draw[foamSeam] (-0.79064,-0.31727) .. controls (-0.95685,-0.05810) and (-0.91084,0.14649) .. (-0.65260,0.29647);
\draw[foamSeam] (-1.52951,1.20081) .. controls (-1.40484,0.50099) and (-1.49657,-0.14068) .. (-1.80469,-0.72419);
\draw[foamWeb] (-0.79064,-0.31727)--(-0.74320,-0.01178)--(-0.65260,0.29647);
\draw[foamWeb] (-0.79064,-0.31727)--(-0.54519,-0.50522)--(-0.26664,-0.66535);
\draw[foamWeb] (-0.79064,-0.31727)--(-1.14219,-0.45834)--(-1.80469,-0.72419);
\draw[foamWeb] (-0.65260,0.29647)--(-0.36356,0.32775)--(-0.11275,0.28097);
\draw[foamWeb] (-0.65260,0.29647)--(-0.93024,0.61930)--(-1.52951,1.20081);
\draw[foamWeb] (-0.11275,0.28097)--(0.03616,0.48814)--(0.26664,0.66535);
\draw[foamWeb] (-0.11275,0.28097)--(-0.00000,-0.00000)--(0.11275,-0.28097);
\draw[foamWeb] (0.26664,0.66535)--(0.54519,0.50522)--(0.79064,0.31727);
\draw[foamWeb] (0.26664,0.66535)--(0.24411,1.09055)--(0.27518,1.92500);
\draw[foamWeb] (0.79064,0.31727)--(0.74320,0.01178)--(0.65260,-0.29647);
\draw[foamWeb] (0.79064,0.31727)--(1.14219,0.45834)--(1.80469,0.72419);
\draw[foamWeb] (1.52951,-1.20081)--(0.72419,-1.80469)--(-0.27518,-1.92500);
\draw[foamWeb] (1.52951,-1.20081)--(0.93024,-0.61930)--(0.65260,-0.29647);
\draw[foamWeb] (1.52951,-1.20081)--(1.92500,-0.27518)--(1.80469,0.72419);
\draw[foamWeb] (-0.27518,-1.92500)--(-0.24411,-1.09055)--(-0.26664,-0.66535);
\draw[foamWeb] (-0.27518,-1.92500)--(-1.20081,-1.52951)--(-1.80469,-0.72419);
\draw[foamWeb] (-0.26664,-0.66535)--(-0.03616,-0.48814)--(0.11275,-0.28097);
\draw[foamWeb] (-1.52951,1.20081)--(-0.72419,1.80469)--(0.27518,1.92500);
\draw[foamWeb] (-1.52951,1.20081)--(-1.92500,0.27518)--(-1.80469,-0.72419);
\draw[foamWeb] (0.11275,-0.28097)--(0.36356,-0.32775)--(0.65260,-0.29647);
\draw[foamWeb] (0.27518,1.92500)--(1.20081,1.52951)--(1.80469,0.72419);
\fill (-0.79064,-0.31727) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.92763,-0.20837) {5};
\fill (-0.65260,0.29647) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.58828,0.45922) {6};
\fill (-0.11275,0.28097) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.06098,0.25988) {7};
\fill (0.26664,0.66535) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.10766,0.73849) {8};
\fill (0.79064,0.31727) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.92763,0.20837) {9};
\fill (1.52951,-1.20081) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.66715,-1.30888) {11};
\fill (-0.27518,-1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.29995,-2.09824) {13};
\fill (-0.26664,-0.66535) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.10766,-0.73849) {15};
\fill (-1.52951,1.20081) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.66715,1.30888) {16};
\fill (0.11275,-0.28097) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.06098,-0.25988) {17};
\fill (0.27518,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.29995,2.09824) {18};
\fill (0.65260,-0.29647) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.58828,-0.45922) {19};
\fill (1.80469,0.72419) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.96710,0.78936) {20};
\fill (-1.80469,-0.72419) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.96710,-0.78936) {21};
\node[font=\small] at (0,2.37) {3. square};
\node[font=\footnotesize] at (0,-2.48) {$(5,6,16,21)$\quad $(01)(23)$};
\end{scope}
\begin{scope}[shift={(0.0,-5.85)}]
\fill[foamFloor] (-1.84106,0.56323)--(-1.82051,-0.62649)--(-1.10458,-1.57691)--(-0.74251,-0.73606)--(-0.63296,-0.21782)--(-1.03823,0.12326)--cycle;
\draw[foamSeam] (-1.84106,0.56323)--(-1.19664,-0.41180);
\draw[foamSeam] (-1.10458,-1.57691)--(-1.19664,-0.41180);
\draw[foamSeam] (-0.63296,-0.21782)--(-1.19664,-0.41180);
\fill[foamBlue] (-1.19664,-0.41180) circle[radius=1.7pt];
\draw[foamWeb] (-1.84106,0.56323)--(-1.15839,1.53781)--(-0.03326,1.92500);
\draw[foamWeb] (-1.84106,0.56323)--(-1.82051,-0.62649)--(-1.10458,-1.57691);
\draw[foamWeb] (-1.84106,0.56323)--(-1.03823,0.12326)--(-0.63296,-0.21782);
\draw[foamWeb] (-0.03326,1.92500)--(0.08183,0.96157)--(0.17259,0.53049);
\draw[foamWeb] (-0.03326,1.92500)--(1.10458,1.57691)--(1.82051,0.62649);
\draw[foamWeb] (0.17259,0.53049)--(-0.01304,0.29463)--(-0.05784,-0.01990);
\draw[foamWeb] (0.17259,0.53049)--(0.46345,0.42744)--(0.69564,0.23939);
\draw[foamWeb] (0.46249,-0.31194)--(0.65623,-0.70758)--(1.15839,-1.53781);
\draw[foamWeb] (0.46249,-0.31194)--(0.17103,-0.24026)--(-0.05784,-0.01990);
\draw[foamWeb] (0.46249,-0.31194)--(0.62834,-0.05172)--(0.69564,0.23939);
\draw[foamWeb] (1.15839,-1.53781)--(0.03326,-1.92500)--(-1.10458,-1.57691);
\draw[foamWeb] (1.15839,-1.53781)--(1.84106,-0.56323)--(1.82051,0.62649);
\draw[foamWeb] (-1.10458,-1.57691)--(-0.74251,-0.73606)--(-0.63296,-0.21782);
\draw[foamWeb] (-0.63296,-0.21782)--(-0.30223,-0.10401)--(-0.05784,-0.01990);
\draw[foamWeb] (1.82051,0.62649)--(1.05657,0.36360)--(0.69564,0.23939);
\fill (-1.84106,0.56323) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.00841,0.61442) {7};
\fill (-0.03326,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.03628,2.09997) {8};
\fill (0.17259,0.53049) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.00219,0.57032) {9};
\fill (0.46249,-0.31194) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.35269,-0.44820) {11};
\fill (1.15839,-1.53781) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.26369,-1.67759) {13};
\fill (-1.10458,-1.57691) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.20498,-1.72024) {15};
\fill (-0.63296,-0.21782) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.60093,-0.04578) {17};
\fill (1.82051,0.62649) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.98598,0.68343) {18};
\fill (-0.05784,-0.01990) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.10763,0.03704) {19};
\fill (0.69564,0.23939) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.82566,0.12226) {20};
\node[font=\small] at (0,2.37) {4. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(7,15,17)$};
\end{scope}
\begin{scope}[shift={(5.25,-5.85)}]
\fill[foamFloor] (-0.24735,1.92500)--(-1.53609,1.18627)--(-1.92500,-0.24735)--(-0.89684,-0.11524)--(-0.44071,-0.05663)--(-0.29666,0.22910)--(-0.05663,0.44071)--(-0.11524,0.89684)--cycle;
\draw[foamSeam] (-1.92500,-0.24735) .. controls (-1.20650,0.12645) and (-0.71174,0.19003) .. (-0.44071,-0.05663);
\draw[foamSeam] (-0.24735,1.92500) .. controls (-0.42737,1.13534) and (-0.36379,0.64057) .. (-0.05663,0.44071);
\draw[foamWeb] (-1.92500,-0.24735)--(-1.53609,1.18627)--(-0.24735,1.92500);
\draw[foamWeb] (-1.92500,-0.24735)--(-1.18627,-1.53609)--(0.24735,-1.92500);
\draw[foamWeb] (-1.92500,-0.24735)--(-0.89684,-0.11524)--(-0.44071,-0.05663);
\draw[foamWeb] (-0.24735,1.92500)--(-0.11524,0.89684)--(-0.05663,0.44071);
\draw[foamWeb] (-0.24735,1.92500)--(1.18627,1.53609)--(1.92500,0.24735);
\draw[foamWeb] (0.44071,0.05663)--(0.29666,-0.22910)--(0.05663,-0.44071);
\draw[foamWeb] (0.44071,0.05663)--(0.22910,0.29666)--(-0.05663,0.44071);
\draw[foamWeb] (0.44071,0.05663)--(0.89684,0.11524)--(1.92500,0.24735);
\draw[foamWeb] (0.05663,-0.44071)--(0.11524,-0.89684)--(0.24735,-1.92500);
\draw[foamWeb] (0.05663,-0.44071)--(-0.22910,-0.29666)--(-0.44071,-0.05663);
\draw[foamWeb] (0.24735,-1.92500)--(1.53609,-1.18627)--(1.92500,0.24735);
\draw[foamWeb] (-0.05663,0.44071)--(-0.29666,0.22910)--(-0.44071,-0.05663);
\fill (-1.92500,-0.24735) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.09857,-0.26966) {8};
\fill (-0.24735,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.26966,2.09857) {9};
\fill (0.44071,0.05663) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.54180,-0.08622) {11};
\fill (0.05663,-0.44071) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.22040,-0.50240) {13};
\fill (0.24735,-1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.26966,-2.09857) {18};
\fill (-0.05663,0.44071) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.22040,0.50240) {19};
\fill (1.92500,0.24735) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.09857,0.26966) {20};
\fill (-0.44071,-0.05663) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.54180,0.08622) {21};
\node[font=\small] at (0,2.37) {5. square};
\node[font=\footnotesize] at (0,-2.48) {$(8,9,19,21)$\quad $(03)(12)$};
\end{scope}
\begin{scope}[shift={(10.5,-5.85)}]
\fill[foamFloor] (-0.24735,1.92500)--(0.63830,0.82652)--(1.92500,0.24735)--(1.18627,1.53609)--cycle;
\draw[foamSeam] (1.92500,0.24735) .. controls (1.21753,0.82813) and (0.49342,1.38735) .. (-0.24735,1.92500);
\draw[foamWeb] (1.92500,0.24735)--(1.53609,-1.18627)--(0.24735,-1.92500);
\draw[foamWeb] (1.92500,0.24735)--(0.63830,0.82652)--(-0.24735,1.92500);
\draw[foamWeb] (1.92500,0.24735)--(1.18627,1.53609)--(-0.24735,1.92500);
\draw[foamWeb] (0.24735,-1.92500)--(-0.63830,-0.82652)--(-1.92500,-0.24735);
\draw[foamWeb] (0.24735,-1.92500)--(-1.18627,-1.53609)--(-1.92500,-0.24735);
\draw[foamWeb] (-1.92500,-0.24735)--(-1.53609,1.18627)--(-0.24735,1.92500);
\fill (1.92500,0.24735) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.09857,0.26966) {11};
\fill (0.24735,-1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.26966,-2.09857) {13};
\fill (-1.92500,-0.24735) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.09857,-0.26966) {18};
\fill (-0.24735,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.26966,2.09857) {20};
\fill[white] (0.63830,0.82652) circle[radius=3.6pt];
\fill[foamDot] (0.63830,0.82652) circle[radius=2.5pt];
\node[font=\small] at (0,2.37) {6. bigon};
\node[font=\footnotesize,align=center] at (0,-2.55) {\textcolor{foamDot}{dot for $C_{19}$}\\[-1pt]edge 1 in the record};
\end{scope}
\begin{scope}[shift={(0.0,-11.7)}]
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,0.00000) and (0.80000,0.00000) .. (1.50000,0.00000);
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,1.40000) and (0.80000,1.40000) .. (1.50000,0.00000);
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,-1.40000) and (0.80000,-1.40000) .. (1.50000,0.00000);
\fill (-1.50000,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.67500,0.00000) {13};
\fill (1.50000,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.67500,0.00000) {18};
\fill[white] (0.00000,1.05000) circle[radius=3.6pt];
\fill[foamDot] (0.00000,1.05000) circle[radius=2.5pt];
\node[font=\small] at (0,2.37) {7. $\theta$ cap};
\node[font=\footnotesize,align=center] at (0,-2.55) {\textcolor{foamDot}{dot for $C_{14}$}\\[-1pt]edge 1 in the record};
\end{scope}
\node[align=left,font=\small,text width=8.7cm,anchor=north west] at (3.0,-10.0) {$C_{14}$ and $C_{19}$ have the same undotted foam.\\[5pt]For $C_{14}$, put one dot at step 7.\\For $C_{19}$, put one dot at step 6.\\[5pt]The two orange marks are alternatives, not two dots on one foam.\\[5pt]Read $1\to7$ to obtain the reflected cap; reverse the cobordism to obtain the creation foam.};
\end{tikzpicture}

%% file: latex source/figures/half_foam_B.tex
\begin{tikzpicture}[line cap=round,line join=round]
\begin{scope}[shift={(0.0,0.0)}]
\fill[foamFloor] (0.94037,0.82365)--(0.94037,0.00000)--(0.94037,-0.82365)--(1.07418,-0.41182)--(1.20799,0.00000)--(1.07418,0.41182)--cycle;
\draw[foamSeam] (0.94037,-0.82365)--(1.02958,0.00000);
\draw[foamSeam] (0.94037,0.82365)--(1.02958,0.00000);
\draw[foamSeam] (1.20799,0.00000)--(1.02958,0.00000);
\fill[foamBlue] (1.02958,0.00000) circle[radius=1.7pt];
\draw[foamWeb] (0.94037,-0.82365)--(0.59006,-1.07817)--(0.23974,-1.33269);
\draw[foamWeb] (0.94037,-0.82365)--(0.94037,0.00000)--(0.94037,0.82365);
\draw[foamWeb] (0.94037,-0.82365)--(1.07418,-0.41182)--(1.20799,0.00000);
\draw[foamWeb] (0.23974,-1.33269)--(0.33596,-1.62885)--(0.43219,-1.92500);
\draw[foamWeb] (0.23974,-1.33269)--(-0.19328,-1.33269)--(-0.62630,-1.33269);
\draw[foamWeb] (0.43219,-1.92500)--(-0.69930,-1.55736)--(-1.83078,-1.18972);
\draw[foamWeb] (0.43219,-1.92500)--(1.13149,-0.96250)--(1.83078,0.00000);
\draw[foamWeb] (-1.83078,-1.18972)--(-1.83078,0.00000)--(-1.83078,1.18972);
\draw[foamWeb] (-1.83078,-1.18972)--(-1.57886,-1.00668)--(-1.32694,-0.82365);
\draw[foamWeb] (-1.83078,1.18972)--(-1.57886,1.00668)--(-1.32694,0.82365);
\draw[foamWeb] (-1.83078,1.18972)--(-0.69930,1.55736)--(0.43219,1.92500);
\draw[foamWeb] (-1.32694,0.82365)--(-0.97662,1.07817)--(-0.62630,1.33269);
\draw[foamWeb] (-1.32694,0.82365)--(-1.46075,0.41182)--(-1.59456,-0.00000);
\draw[foamWeb] (-0.62630,1.33269)--(-0.53007,1.03654)--(-0.43385,0.74038);
\draw[foamWeb] (-0.62630,1.33269)--(-0.19328,1.33269)--(0.23974,1.33269);
\draw[foamWeb] (-0.43385,0.74038)--(-0.43385,0.00000)--(-0.43385,-0.74038);
\draw[foamWeb] (-0.43385,0.74038)--(-0.70281,0.37019)--(-0.97177,-0.00000);
\draw[foamWeb] (0.94037,0.82365)--(1.07418,0.41182)--(1.20799,0.00000);
\draw[foamWeb] (0.94037,0.82365)--(0.59006,1.07817)--(0.23974,1.33269);
\draw[foamWeb] (-0.43385,-0.74038)--(-0.53007,-1.03654)--(-0.62630,-1.33269);
\draw[foamWeb] (-0.43385,-0.74038)--(-0.70281,-0.37019)--(-0.97177,-0.00000);
\draw[foamWeb] (1.20799,0.00000)--(1.51939,0.00000)--(1.83078,0.00000);
\draw[foamWeb] (-0.62630,-1.33269)--(-0.97662,-1.07817)--(-1.32694,-0.82365);
\draw[foamWeb] (1.83078,0.00000)--(1.13149,0.96250)--(0.43219,1.92500);
\draw[foamWeb] (-1.32694,-0.82365)--(-1.46075,-0.41182)--(-1.59456,-0.00000);
\draw[foamWeb] (0.43219,1.92500)--(0.33596,1.62885)--(0.23974,1.33269);
\draw[foamWeb] (-1.59456,-0.00000)--(-1.28316,-0.00000)--(-0.97177,-0.00000);
\fill (0.94037,-0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.08195,-0.92651) {2};
\fill (0.23974,-1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.18566,-1.16626) {3};
\fill (0.43219,-1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.48627,-2.09143) {4};
\fill (-1.83078,-1.18972) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.97236,-1.29258) {5};
\fill (-1.83078,1.18972) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.97236,1.29258) {6};
\fill (-1.32694,0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.18536,0.72079) {7};
\fill (-0.62630,1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.68038,1.49913) {8};
\fill (-0.43385,0.74038) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.26100,0.76776) {9};
\fill (0.94037,0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.08195,0.92651) {10};
\fill (-0.43385,-0.74038) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.26100,-0.76776) {11};
\fill (1.20799,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.30799,0.22000) {12};
\fill (-0.62630,-1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.68038,-1.49913) {13};
\fill (1.83078,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.00578,0.00000) {14};
\fill (-1.32694,-0.82365) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.18536,-0.72079) {15};
\fill (0.43219,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.48627,2.09143) {16};
\fill (-1.59456,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.76956,0.00000) {17};
\fill (0.23974,1.33269) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.18566,1.16626) {18};
\fill (-0.97177,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.05122,-0.15593) {19};
\node[font=\small] at (0,2.37) {1. $K_1$: triangle};
\node[font=\footnotesize] at (0,-2.48) {$(2,10,12)$};
\end{scope}
\begin{scope}[shift={(5.25,0.0)}]
\fill[foamFloor] (1.73437,-0.83523)--(1.92500,0.00000)--(1.73437,0.83523)--(1.27420,0.36992)--(1.07100,-0.00000)--(1.27420,-0.36992)--cycle;
\draw[foamSeam] (1.73437,0.83523)--(1.50219,0.00000);
\draw[foamSeam] (1.73437,-0.83523)--(1.50219,0.00000);
\draw[foamSeam] (1.07100,-0.00000)--(1.50219,0.00000);
\fill[foamBlue] (1.50219,0.00000) circle[radius=1.7pt];
\draw[foamWeb] (-1.20022,-1.50503)--(-0.86916,-0.85652)--(-0.73592,-0.49385);
\draw[foamWeb] (-1.20022,-1.50503)--(-0.42835,-1.87674)--(0.42835,-1.87674);
\draw[foamWeb] (-1.20022,-1.50503)--(-1.73437,-0.83523)--(-1.92500,0.00000);
\draw[foamWeb] (-0.73592,-0.49385)--(-0.49040,-0.43290)--(-0.28891,-0.30269);
\draw[foamWeb] (-0.73592,-0.49385)--(-0.90070,-0.24650)--(-1.03367,0.00000);
\draw[foamWeb] (-0.28891,-0.30269)--(-0.28173,0.00000)--(-0.28891,0.30269);
\draw[foamWeb] (-0.28891,-0.30269)--(-0.09020,-0.44821)--(0.18451,-0.55508);
\draw[foamWeb] (-0.28891,0.30269)--(-0.09020,0.44821)--(0.18451,0.55508);
\draw[foamWeb] (-0.28891,0.30269)--(-0.49040,0.43290)--(-0.73592,0.49385);
\draw[foamWeb] (0.18451,0.55508)--(0.27002,1.00284)--(0.42835,1.87674);
\draw[foamWeb] (0.18451,0.55508)--(0.39442,0.29989)--(0.53831,-0.00000);
\draw[foamWeb] (0.42835,1.87674)--(1.20022,1.50503)--(1.73437,0.83523);
\draw[foamWeb] (0.42835,1.87674)--(-0.42835,1.87674)--(-1.20022,1.50503);
\draw[foamWeb] (1.73437,0.83523)--(1.92500,0.00000)--(1.73437,-0.83523);
\draw[foamWeb] (1.73437,0.83523)--(1.27420,0.36992)--(1.07100,-0.00000);
\draw[foamWeb] (1.73437,-0.83523)--(1.20022,-1.50503)--(0.42835,-1.87674);
\draw[foamWeb] (1.73437,-0.83523)--(1.27420,-0.36992)--(1.07100,-0.00000);
\draw[foamWeb] (0.42835,-1.87674)--(0.27002,-1.00284)--(0.18451,-0.55508);
\draw[foamWeb] (-1.03367,0.00000)--(-0.90070,0.24650)--(-0.73592,0.49385);
\draw[foamWeb] (-1.03367,0.00000)--(-1.34892,0.00000)--(-1.92500,0.00000);
\draw[foamWeb] (0.18451,-0.55508)--(0.39442,-0.29989)--(0.53831,-0.00000);
\draw[foamWeb] (-0.73592,0.49385)--(-0.86916,0.85652)--(-1.20022,1.50503);
\draw[foamWeb] (0.53831,-0.00000)--(0.79694,-0.00000)--(1.07100,-0.00000);
\draw[foamWeb] (-1.20022,1.50503)--(-1.73437,0.83523)--(-1.92500,0.00000);
\fill (-1.20022,-1.50503) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.30933,-1.64185) {3};
\fill (-0.73592,-0.49385) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.90971,-0.51442) {4};
\fill (-0.28891,-0.30269) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.13191,-0.22540) {5};
\fill (-0.28891,0.30269) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.13191,0.22540) {6};
\fill (0.18451,0.55508) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.35408,0.59834) {7};
\fill (0.42835,1.87674) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.46729,2.04735) {8};
\fill (1.73437,0.83523) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.89203,0.91116) {9};
\fill (1.73437,-0.83523) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.89203,-0.91116) {11};
\fill (0.42835,-1.87674) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.46729,-2.04735) {13};
\fill (-1.03367,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.85867,0.00000) {14};
\fill (0.18451,-0.55508) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.35408,-0.59834) {15};
\fill (-0.73592,0.49385) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.90971,0.51442) {16};
\fill (0.53831,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.36331,-0.00000) {17};
\fill (-1.20022,1.50503) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.30933,1.64185) {18};
\fill (1.07100,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.24600,-0.00000) {19};
\fill (-1.92500,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.10000,0.00000) {20};
\node[font=\small] at (0,2.37) {2. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(9,11,19)$};
\end{scope}
\begin{scope}[shift={(10.5,0.0)}]
\fill[foamFloor] (-0.96250,-1.66710)--(-0.62632,-0.91192)--(-0.49026,-0.51297)--(-0.68714,-0.26317)--(-0.84334,0.00000)--(-1.21834,0.00000)--(-1.92500,0.00000)--(-1.66710,-0.96250)--cycle;
\draw[foamSeam] (-0.96250,-1.66710) .. controls (-0.95293,-1.03291) and (-0.79552,-0.64820) .. (-0.49026,-0.51297);
\draw[foamSeam] (-0.84334,0.00000) .. controls (-1.05354,-0.24467) and (-1.41409,-0.24467) .. (-1.92500,0.00000);
\draw[foamWeb] (-0.96250,-1.66710)--(-0.62632,-0.91192)--(-0.49026,-0.51297);
\draw[foamWeb] (-0.96250,-1.66710)--(-0.00000,-1.92500)--(0.96250,-1.66710);
\draw[foamWeb] (-0.96250,-1.66710)--(-1.66710,-0.96250)--(-1.92500,0.00000);
\draw[foamWeb] (-0.49026,-0.51297)--(-0.21318,-0.43514)--(0.00000,-0.29970);
\draw[foamWeb] (-0.49026,-0.51297)--(-0.68714,-0.26317)--(-0.84334,0.00000);
\draw[foamWeb] (0.00000,-0.29970)--(-0.00000,-0.00000)--(-0.00000,0.29970);
\draw[foamWeb] (0.00000,-0.29970)--(0.21318,-0.43514)--(0.49026,-0.51297);
\draw[foamWeb] (-0.00000,0.29970)--(0.21318,0.43514)--(0.49026,0.51297);
\draw[foamWeb] (-0.00000,0.29970)--(-0.21318,0.43514)--(-0.49026,0.51297);
\draw[foamWeb] (0.49026,0.51297)--(0.62632,0.91192)--(0.96250,1.66710);
\draw[foamWeb] (0.49026,0.51297)--(0.68714,0.26317)--(0.84334,-0.00000);
\draw[foamWeb] (0.96250,1.66710)--(-0.00000,1.92500)--(-0.96250,1.66710);
\draw[foamWeb] (0.96250,1.66710)--(1.66710,0.96250)--(1.92500,-0.00000);
\draw[foamWeb] (0.96250,-1.66710)--(0.62632,-0.91192)--(0.49026,-0.51297);
\draw[foamWeb] (0.96250,-1.66710)--(1.66710,-0.96250)--(1.92500,-0.00000);
\draw[foamWeb] (-0.84334,0.00000)--(-0.68714,0.26317)--(-0.49026,0.51297);
\draw[foamWeb] (-0.84334,0.00000)--(-1.21834,0.00000)--(-1.92500,0.00000);
\draw[foamWeb] (0.49026,-0.51297)--(0.68714,-0.26317)--(0.84334,-0.00000);
\draw[foamWeb] (-0.49026,0.51297)--(-0.62632,0.91192)--(-0.96250,1.66710);
\draw[foamWeb] (0.84334,-0.00000)--(1.21834,-0.00000)--(1.92500,-0.00000);
\draw[foamWeb] (-0.96250,1.66710)--(-1.66710,0.96250)--(-1.92500,0.00000);
\fill (-0.96250,-1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.05000,-1.81865) {3};
\fill (-0.49026,-0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.36996,-0.64006) {4};
\fill (0.00000,-0.29970) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.15338,-0.21543) {5};
\fill (-0.00000,0.29970) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.15338,0.21543) {6};
\fill (0.49026,0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.36996,0.64006) {7};
\fill (0.96250,1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.05000,1.81865) {8};
\fill (0.96250,-1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.05000,-1.81865) {13};
\fill (-0.84334,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.92993,-0.15208) {14};
\fill (0.49026,-0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.36996,-0.64006) {15};
\fill (-0.49026,0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.36996,0.64006) {16};
\fill (0.84334,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.92993,0.15208) {17};
\fill (-0.96250,1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.05000,1.81865) {18};
\fill (-1.92500,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.10000,0.00000) {20};
\fill (1.92500,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.10000,-0.00000) {21};
\node[font=\small] at (0,2.37) {3. square};
\node[font=\footnotesize] at (0,-2.48) {$(3,4,14,20)$\quad $(01)(23)$};
\end{scope}
\begin{scope}[shift={(0.0,-5.85)}]
\fill[foamFloor] (-0.43266,1.87575)--(-1.20367,1.50227)--(-1.73628,0.83124)--(-0.94377,1.18630)--cycle;
\draw[foamSeam] (-1.73628,0.83124) .. controls (-1.29931,1.17733) and (-0.86477,1.52549) .. (-0.43266,1.87575);
\draw[foamWeb] (-0.42404,-1.87772)--(-1.19676,-1.50778)--(-1.73245,-0.83921);
\draw[foamWeb] (-0.42404,-1.87772)--(0.43266,-1.87575)--(1.20367,-1.50227);
\draw[foamWeb] (-0.42404,-1.87772)--(0.05259,-1.30002)--(0.42251,-1.04411);
\draw[foamWeb] (-1.73245,-0.83921)--(-0.59856,-0.22725)--(0.06245,0.05439);
\draw[foamWeb] (-1.73245,-0.83921)--(-1.92500,-0.00442)--(-1.73628,0.83124);
\draw[foamWeb] (0.06245,0.05439)--(0.41527,0.63090)--(1.19676,1.50778);
\draw[foamWeb] (0.06245,0.05439)--(0.35332,-0.22527)--(0.61917,-0.41411);
\draw[foamWeb] (1.19676,1.50778)--(0.42404,1.87772)--(-0.43266,1.87575);
\draw[foamWeb] (1.19676,1.50778)--(1.73245,0.83921)--(1.92500,0.00442);
\draw[foamWeb] (1.20367,-1.50227)--(0.76727,-1.18873)--(0.42251,-1.04411);
\draw[foamWeb] (1.20367,-1.50227)--(1.73628,-0.83124)--(1.92500,0.00442);
\draw[foamWeb] (0.42251,-1.04411)--(0.46956,-0.75387)--(0.61917,-0.41411);
\draw[foamWeb] (-1.73628,0.83124)--(-1.20367,1.50227)--(-0.43266,1.87575);
\draw[foamWeb] (-1.73628,0.83124)--(-0.94377,1.18630)--(-0.43266,1.87575);
\draw[foamWeb] (0.61917,-0.41411)--(1.12671,-0.22034)--(1.92500,0.00442);
\fill (-0.42404,-1.87772) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.46259,-2.04842) {5};
\fill (-1.73245,-0.83921) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.88994,-0.91550) {6};
\fill (0.06245,0.05439) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.05191,0.18685) {7};
\fill (1.19676,1.50778) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.30556,1.64485) {8};
\fill (1.20367,-1.50227) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.31310,-1.63884) {13};
\fill (0.42251,-1.04411) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.27454,-0.95069) {15};
\fill (-1.73628,0.83124) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.89413,0.90681) {16};
\fill (0.61917,-0.41411) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.73978,-0.54091) {17};
\fill (-0.43266,1.87575) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.47200,2.04628) {18};
\fill (1.92500,0.00442) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.10000,0.00482) {21};
\fill[white] (-1.20367,1.50227) circle[radius=3.6pt];
\fill[foamDot] (-1.20367,1.50227) circle[radius=2.5pt];
\node[font=\small] at (0,2.37) {4. bigon};
\node[font=\footnotesize,align=center] at (0,-2.55) {\textcolor{foamDot}{dot for $B_7$}\\[-1pt]edge 12 in the record};
\end{scope}
\begin{scope}[shift={(5.25,-5.85)}]
\fill[foamFloor] (-1.06227,-1.60765)--(0.08556,-1.92500)--(1.20070,-1.50707)--(0.56760,-0.94906)--(0.12359,-0.66875)--(-0.35680,-0.94016)--cycle;
\draw[foamSeam] (-1.06227,-1.60765)--(0.09306,-1.26628);
\draw[foamSeam] (1.20070,-1.50707)--(0.09306,-1.26628);
\draw[foamSeam] (0.12359,-0.66875)--(0.09306,-1.26628);
\fill[foamBlue] (0.09306,-1.26628) circle[radius=1.7pt];
\draw[foamWeb] (-1.06227,-1.60765)--(-1.80435,-0.67623)--(-1.85722,0.51349);
\draw[foamWeb] (-1.06227,-1.60765)--(0.08556,-1.92500)--(1.20070,-1.50707);
\draw[foamWeb] (-1.06227,-1.60765)--(-0.35680,-0.94016)--(0.12359,-0.66875);
\draw[foamWeb] (-1.85722,0.51349)--(-0.88683,0.47408)--(-0.34638,0.58526);
\draw[foamWeb] (-1.85722,0.51349)--(-1.20070,1.50707)--(-0.08556,1.92500);
\draw[foamWeb] (-0.34638,0.58526)--(-0.19597,1.08834)--(-0.08556,1.92500);
\draw[foamWeb] (-0.34638,0.58526)--(-0.06194,0.32401)--(0.27005,0.10121);
\draw[foamWeb] (-0.08556,1.92500)--(1.06227,1.60765)--(1.80435,0.67623);
\draw[foamWeb] (1.20070,-1.50707)--(0.56760,-0.94906)--(0.12359,-0.66875);
\draw[foamWeb] (1.20070,-1.50707)--(1.85722,-0.51349)--(1.80435,0.67623);
\draw[foamWeb] (0.12359,-0.66875)--(0.16627,-0.28491)--(0.27005,0.10121);
\draw[foamWeb] (0.27005,0.10121)--(0.83439,0.31271)--(1.80435,0.67623);
\fill (-1.06227,-1.60765) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.15874,-1.75365) {5};
\fill (-1.85722,0.51349) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.02589,0.56012) {6};
\fill (-0.34638,0.58526) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.39306,0.41660) {7};
\fill (-0.08556,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.09333,2.09983) {8};
\fill (1.20070,-1.50707) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.30975,-1.64394) {13};
\fill (0.12359,-0.66875) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.02244,-0.57232) {15};
\fill (0.27005,0.10121) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.29035,0.27503) {17};
\fill (1.80435,0.67623) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.96822,0.73764) {21};
\node[font=\small] at (0,2.37) {5. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(5,13,15)$};
\end{scope}
\begin{scope}[shift={(10.5,-5.85)}]
\fill[foamFloor] (-1.81569,0.90667)--(-1.92500,-0.64278)--(-0.90667,-1.81569)--(-0.54290,-0.75692)--(-0.41911,-0.13995)--(-0.88876,0.27887)--cycle;
\draw[foamSeam] (-1.81569,0.90667)--(-1.08302,-0.36163);
\draw[foamSeam] (-0.90667,-1.81569)--(-1.08302,-0.36163);
\draw[foamSeam] (-0.41911,-0.13995)--(-1.08302,-0.36163);
\fill[foamBlue] (-1.08302,-0.36163) circle[radius=1.7pt];
\draw[foamWeb] (-1.81569,0.90667)--(-1.92500,-0.64278)--(-0.90667,-1.81569);
\draw[foamWeb] (-1.81569,0.90667)--(-0.88876,0.27887)--(-0.41911,-0.13995);
\draw[foamWeb] (-1.81569,0.90667)--(-0.64278,1.92500)--(0.90667,1.81569);
\draw[foamWeb] (-0.90667,-1.81569)--(-0.54290,-0.75692)--(-0.41911,-0.13995);
\draw[foamWeb] (-0.90667,-1.81569)--(0.64278,-1.92500)--(1.81569,-0.90667);
\draw[foamWeb] (-0.41911,-0.13995)--(-0.00000,0.00000)--(0.41911,0.13995);
\draw[foamWeb] (1.81569,-0.90667)--(0.88876,-0.27887)--(0.41911,0.13995);
\draw[foamWeb] (1.81569,-0.90667)--(1.92500,0.64278)--(0.90667,1.81569);
\draw[foamWeb] (0.41911,0.13995)--(0.54290,0.75692)--(0.90667,1.81569);
\fill (-1.81569,0.90667) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.97226,0.98485) {6};
\fill (-0.90667,-1.81569) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.98485,-1.97226) {7};
\fill (-0.41911,-0.13995) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.58510,-0.19537) {8};
\fill (1.81569,-0.90667) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.97226,-0.98485) {17};
\fill (0.41911,0.13995) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.58510,0.19537) {21};
\fill (0.90667,1.81569) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.98485,1.97226) {22};
\node[font=\small] at (0,2.37) {6. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(6,7,8)$};
\end{scope}
\begin{scope}[shift={(0.0,-11.7)}]
\fill[foamFloor] (-1.92500,-0.22649)--(-0.76635,-1.78035)--(1.15865,-1.55385)--(0.40301,-0.54047)--(-0.00000,-0.00000)--(-0.66957,-0.07878)--cycle;
\draw[foamSeam] (1.15865,-1.55385)--(-0.29988,-0.69666);
\draw[foamSeam] (-1.92500,-0.22649)--(-0.29988,-0.69666);
\draw[foamSeam] (-0.00000,-0.00000)--(-0.29988,-0.69666);
\fill[foamBlue] (-0.29988,-0.69666) circle[radius=1.7pt];
\draw[foamWeb] (1.15865,-1.55385)--(-0.76635,-1.78035)--(-1.92500,-0.22649);
\draw[foamWeb] (1.15865,-1.55385)--(0.40301,-0.54047)--(-0.00000,-0.00000);
\draw[foamWeb] (1.15865,-1.55385)--(1.92500,0.22649)--(0.76635,1.78035);
\draw[foamWeb] (-1.92500,-0.22649)--(-0.66957,-0.07878)--(-0.00000,-0.00000);
\draw[foamWeb] (-1.92500,-0.22649)--(-1.15865,1.55385)--(0.76635,1.78035);
\draw[foamWeb] (-0.00000,-0.00000)--(0.26656,0.61925)--(0.76635,1.78035);
\fill (1.15865,-1.55385) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.26326,-1.69414) {17};
\fill (-1.92500,-0.22649) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.09880,-0.24694) {21};
\fill (-0.00000,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.17380,0.02045) {22};
\fill (0.76635,1.78035) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.83554,1.94109) {23};
\node[font=\small] at (0,2.37) {7. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(17,21,22)$};
\end{scope}
\begin{scope}[shift={(5.25,-11.7)}]
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,0.00000) and (0.80000,0.00000) .. (1.50000,0.00000);
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,1.40000) and (0.80000,1.40000) .. (1.50000,0.00000);
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,-1.40000) and (0.80000,-1.40000) .. (1.50000,0.00000);
\fill (-1.50000,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.67500,0.00000) {23};
\fill (1.50000,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.67500,0.00000) {24};
\fill[white] (0.00000,1.05000) circle[radius=3.6pt];
\fill[foamDot] (0.00000,1.05000) circle[radius=2.5pt];
\node[font=\small] at (0,2.37) {8. $\theta$ cap};
\node[font=\footnotesize,align=center] at (0,-2.55) {\textcolor{foamDot}{dot for $B_2$}\\[-1pt]edge 1 in the record};
\end{scope}
\node[align=left,font=\small,text width=4.15cm,anchor=north] at (10.5,-10.0) {$B_2$ and $B_7$ have the same undotted foam.\\[5pt]For $B_2$, use the dot at step 8; for $B_7$, use the dot at step 4.\\[5pt]Each foam has just one dot.};
\end{tikzpicture}

%% file: latex source/figures/half_foam_B33.tex
\begin{tikzpicture}[line cap=round,line join=round]
\begin{scope}[shift={(0.0,0.0)}]
\fill[foamFloor] (-0.96250,-1.66710)--(-0.62632,-0.91192)--(-0.49026,-0.51297)--(-0.68714,-0.26317)--(-0.84334,0.00000)--(-1.21834,0.00000)--(-1.92500,0.00000)--(-1.66710,-0.96250)--cycle;
\draw[foamSeam] (-0.96250,-1.66710) .. controls (-1.10597,-0.97819) and (-1.42680,-0.42249) .. (-1.92500,0.00000);
\draw[foamSeam] (-0.49026,-0.51297) .. controls (-0.78281,-0.47038) and (-0.90050,-0.29938) .. (-0.84334,0.00000);
\draw[foamWeb] (-0.96250,-1.66710)--(-0.62632,-0.91192)--(-0.49026,-0.51297);
\draw[foamWeb] (-0.96250,-1.66710)--(-0.00000,-1.92500)--(0.96250,-1.66710);
\draw[foamWeb] (-0.96250,-1.66710)--(-1.66710,-0.96250)--(-1.92500,0.00000);
\draw[foamWeb] (-0.49026,-0.51297)--(-0.21318,-0.43514)--(0.00000,-0.29970);
\draw[foamWeb] (-0.49026,-0.51297)--(-0.68714,-0.26317)--(-0.84334,0.00000);
\draw[foamWeb] (0.00000,-0.29970)--(-0.00000,-0.00000)--(-0.00000,0.29970);
\draw[foamWeb] (0.00000,-0.29970)--(0.21318,-0.43514)--(0.49026,-0.51297);
\draw[foamWeb] (-0.00000,0.29970)--(0.21318,0.43514)--(0.49026,0.51297);
\draw[foamWeb] (-0.00000,0.29970)--(-0.21318,0.43514)--(-0.49026,0.51297);
\draw[foamWeb] (0.49026,0.51297)--(0.62632,0.91192)--(0.96250,1.66710);
\draw[foamWeb] (0.49026,0.51297)--(0.68714,0.26317)--(0.84334,-0.00000);
\draw[foamWeb] (0.96250,1.66710)--(-0.00000,1.92500)--(-0.96250,1.66710);
\draw[foamWeb] (0.96250,1.66710)--(1.66710,0.96250)--(1.92500,-0.00000);
\draw[foamWeb] (0.96250,-1.66710)--(0.62632,-0.91192)--(0.49026,-0.51297);
\draw[foamWeb] (0.96250,-1.66710)--(1.66710,-0.96250)--(1.92500,-0.00000);
\draw[foamWeb] (-0.84334,0.00000)--(-0.68714,0.26317)--(-0.49026,0.51297);
\draw[foamWeb] (-0.84334,0.00000)--(-1.21834,0.00000)--(-1.92500,0.00000);
\draw[foamWeb] (0.49026,-0.51297)--(0.68714,-0.26317)--(0.84334,-0.00000);
\draw[foamWeb] (-0.49026,0.51297)--(-0.62632,0.91192)--(-0.96250,1.66710);
\draw[foamWeb] (0.84334,-0.00000)--(1.21834,-0.00000)--(1.92500,-0.00000);
\draw[foamWeb] (-0.96250,1.66710)--(-1.66710,0.96250)--(-1.92500,0.00000);
\fill (-0.96250,-1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.05000,-1.81865) {3};
\fill (-0.49026,-0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.36996,-0.64006) {4};
\fill (0.00000,-0.29970) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.15338,-0.21543) {5};
\fill (-0.00000,0.29970) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.15338,0.21543) {6};
\fill (0.49026,0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.36996,0.64006) {7};
\fill (0.96250,1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.05000,1.81865) {8};
\fill (0.96250,-1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.05000,-1.81865) {13};
\fill (-0.84334,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.92993,-0.15208) {14};
\fill (0.49026,-0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.36996,-0.64006) {15};
\fill (-0.49026,0.51297) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.36996,0.64006) {16};
\fill (0.84334,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.92993,0.15208) {17};
\fill (-0.96250,1.66710) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.05000,1.81865) {18};
\fill (-1.92500,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-2.10000,0.00000) {20};
\fill (1.92500,-0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.10000,-0.00000) {21};
\node[font=\small] at (0,2.37) {3. square};
\node[font=\footnotesize] at (0,-2.48) {$(3,4,14,20)$\quad $(03)(12)$};
\end{scope}
\begin{scope}[shift={(5.25,0.0)}]
\fill[foamFloor] (0.23559,1.92500)--(-0.94089,1.69583)--(-1.75798,0.81892)--(-0.86041,0.60734)--(-0.32713,0.58961)--(-0.05993,1.05146)--cycle;
\draw[foamSeam] (0.23559,1.92500)--(-0.61846,1.11469);
\draw[foamSeam] (-1.75798,0.81892)--(-0.61846,1.11469);
\draw[foamSeam] (-0.32713,0.58961)--(-0.61846,1.11469);
\fill[foamBlue] (-0.61846,1.11469) circle[radius=1.7pt];
\draw[foamWeb] (0.23559,1.92500)--(-0.94089,1.69583)--(-1.75798,0.81892);
\draw[foamWeb] (0.23559,1.92500)--(1.32208,1.41888)--(1.90359,0.37080);
\draw[foamWeb] (0.23559,1.92500)--(-0.05993,1.05146)--(-0.32713,0.58961);
\draw[foamWeb] (-1.75798,0.81892)--(-1.90359,-0.37080)--(-1.32208,-1.41888);
\draw[foamWeb] (-1.75798,0.81892)--(-0.86041,0.60734)--(-0.32713,0.58961);
\draw[foamWeb] (-1.32208,-1.41888)--(-0.58670,-0.77509)--(-0.22825,-0.51349);
\draw[foamWeb] (-1.32208,-1.41888)--(-0.23559,-1.92500)--(0.94089,-1.69583);
\draw[foamWeb] (-0.22825,-0.51349)--(-0.20831,-0.21181)--(-0.02989,0.05388);
\draw[foamWeb] (-0.22825,-0.51349)--(0.05896,-0.63233)--(0.35953,-0.64800);
\draw[foamWeb] (0.55648,-0.07810)--(0.96815,0.08758)--(1.90359,0.37080);
\draw[foamWeb] (0.55648,-0.07810)--(0.28996,0.06464)--(-0.02989,0.05388);
\draw[foamWeb] (0.55648,-0.07810)--(0.50531,-0.38469)--(0.35953,-0.64800);
\draw[foamWeb] (1.90359,0.37080)--(1.75798,-0.81892)--(0.94089,-1.69583);
\draw[foamWeb] (-0.32713,0.58961)--(-0.15620,0.28154)--(-0.02989,0.05388);
\draw[foamWeb] (0.94089,-1.69583)--(0.54607,-0.98422)--(0.35953,-0.64800);
\fill (0.23559,1.92500) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.25685,2.09870) {5};
\fill (-1.75798,0.81892) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.91662,0.89281) {6};
\fill (-1.32208,-1.41888) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.44138,-1.54692) {7};
\fill (-0.22825,-0.51349) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.38156,-0.42911) {8};
\fill (0.55648,-0.07810) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.56602,0.09664) {13};
\fill (1.90359,0.37080) circle[radius=1.15pt];
\node[foamVertexLabel] at (2.07536,0.40426) {15};
\fill (-0.32713,0.58961) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.41841,0.44030) {16};
\fill (0.94089,-1.69583) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.02579,-1.84886) {17};
\fill (-0.02989,0.05388) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.05501,-0.09914) {18};
\fill (0.35953,-0.64800) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.26684,-0.79644) {21};
\node[font=\small] at (0,2.37) {4. triangle};
\node[font=\footnotesize] at (0,-2.48) {$(5,6,16)$};
\end{scope}
\begin{scope}[shift={(10.5,0.0)}]
\fill[foamFloor] (-1.25860,1.46376)--(-1.92500,0.14507)--(-1.46376,-1.25860)--(-0.68195,-0.58637)--(-0.33511,-0.28814)--(-0.37177,0.02802)--(-0.28814,0.33511)--(-0.58637,0.68195)--cycle;
\draw[foamSeam] (-1.25860,1.46376) .. controls (-0.97613,0.70931) and (-0.65264,0.33310) .. (-0.28814,0.33511);
\draw[foamSeam] (-1.46376,-1.25860) .. controls (-1.07141,-0.55501) and (-0.69519,-0.23152) .. (-0.33511,-0.28814);
\draw[foamWeb] (-1.25860,1.46376)--(-1.92500,0.14507)--(-1.46376,-1.25860);
\draw[foamWeb] (-1.25860,1.46376)--(0.14507,1.92500)--(1.46376,1.25860);
\draw[foamWeb] (-1.25860,1.46376)--(-0.58637,0.68195)--(-0.28814,0.33511);
\draw[foamWeb] (-1.46376,-1.25860)--(-0.68195,-0.58637)--(-0.33511,-0.28814);
\draw[foamWeb] (-1.46376,-1.25860)--(-0.14507,-1.92500)--(1.25860,-1.46376);
\draw[foamWeb] (0.28814,-0.33511)--(0.37177,-0.02802)--(0.33511,0.28814);
\draw[foamWeb] (0.28814,-0.33511)--(-0.02802,-0.37177)--(-0.33511,-0.28814);
\draw[foamWeb] (0.28814,-0.33511)--(0.58637,-0.68195)--(1.25860,-1.46376);
\draw[foamWeb] (0.33511,0.28814)--(0.68195,0.58637)--(1.46376,1.25860);
\draw[foamWeb] (0.33511,0.28814)--(0.02802,0.37177)--(-0.28814,0.33511);
\draw[foamWeb] (1.46376,1.25860)--(1.92500,-0.14507)--(1.25860,-1.46376);
\draw[foamWeb] (-0.33511,-0.28814)--(-0.37177,0.02802)--(-0.28814,0.33511);
\fill (-1.25860,1.46376) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.37269,1.59645) {7};
\fill (-1.46376,-1.25860) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.59645,-1.37269) {8};
\fill (0.28814,-0.33511) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.45884,-0.29656) {13};
\fill (0.33511,0.28814) circle[radius=1.15pt];
\node[foamVertexLabel] at (0.29656,0.45884) {15};
\fill (1.46376,1.25860) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.59645,1.37269) {17};
\fill (-0.33511,-0.28814) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.29656,-0.45884) {18};
\fill (1.25860,-1.46376) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.37269,-1.59645) {21};
\fill (-0.28814,0.33511) circle[radius=1.15pt];
\node[foamVertexLabel] at (-0.22444,0.49811) {22};
\node[font=\small] at (0,2.37) {5. square};
\node[font=\footnotesize] at (0,-2.48) {$(7,8,18,22)$\quad $(03)(12)$};
\end{scope}
\begin{scope}[shift={(0.0,-5.85)}]
\fill[foamFloor] (-1.46376,-1.25860)--(-0.14507,-1.92500)--(1.25860,-1.46376)--(-0.07806,-1.03579)--cycle;
\draw[foamSeam] (-1.46376,-1.25860) .. controls (-0.55834,-1.35401) and (0.34911,-1.42240) .. (1.25860,-1.46376);
\draw[foamWeb] (-1.46376,-1.25860)--(-1.92500,0.14507)--(-1.25860,1.46376);
\draw[foamWeb] (-1.46376,-1.25860)--(-0.14507,-1.92500)--(1.25860,-1.46376);
\draw[foamWeb] (-1.46376,-1.25860)--(-0.07806,-1.03579)--(1.25860,-1.46376);
\draw[foamWeb] (-1.25860,1.46376)--(0.14507,1.92500)--(1.46376,1.25860);
\draw[foamWeb] (-1.25860,1.46376)--(0.07806,1.03579)--(1.46376,1.25860);
\draw[foamWeb] (1.46376,1.25860)--(1.92500,-0.14507)--(1.25860,-1.46376);
\fill (-1.46376,-1.25860) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.59645,-1.37269) {13};
\fill (-1.25860,1.46376) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.37269,1.59645) {15};
\fill (1.46376,1.25860) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.59645,1.37269) {17};
\fill (1.25860,-1.46376) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.37269,-1.59645) {21};
\fill[white] (-0.14507,-1.92500) circle[radius=3.6pt];
\fill[foamDot] (-0.14507,-1.92500) circle[radius=2.5pt];
\node[font=\small] at (0,2.37) {6. bigon};
\node[font=\footnotesize,align=center] at (0,-2.55) {\textcolor{foamDot}{dot for $B_{33}$}\\[-1pt]edge 1 in the record};
\end{scope}
\begin{scope}[shift={(5.25,-5.85)}]
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,-1.40000) and (0.80000,-1.40000) .. (1.50000,0.00000);
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,1.40000) and (0.80000,1.40000) .. (1.50000,0.00000);
\draw[foamWeb] (-1.50000,0.00000) .. controls (-0.80000,0.00000) and (0.80000,0.00000) .. (1.50000,0.00000);
\fill (-1.50000,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (-1.67500,0.00000) {15};
\fill (1.50000,0.00000) circle[radius=1.15pt];
\node[foamVertexLabel] at (1.67500,0.00000) {17};
\fill[white] (0.00000,-1.05000) circle[radius=3.6pt];
\fill[foamDot] (0.00000,-1.05000) circle[radius=2.5pt];
\node[font=\small] at (0,2.37) {7. $\theta$ cap};
\node[font=\footnotesize,align=center] at (0,-2.55) {\textcolor{foamDot}{dot for $B_{33}$}\\[-1pt]edge 0 in the record};
\end{scope}
\node[align=left,font=\small,text width=4.15cm,anchor=north] at (10.5,-4.2) {Begin with steps 1 and 2 of the preceding figure.\\[5pt]At step 3 take the other square resolution.\\[5pt]Both orange marks are used: $B_{33}$ has two dots.};
\end{tikzpicture}

%% file: latex source/sections/local_models.tex
\section{Floer complexes for the local webs}\label{lm:section}

The bigon, triangle and square relations in \cite{KM-web} are relations
between maps on instanton homology. Our argument will also need their
chain-level representatives. For example, if two foams with the same
boundary define the same homology class, their relative invariants differ
by a boundary in the Floer complex of that boundary web. We shall arrange
that, for the particular local webs needed here, the differential is zero.
The two relative invariants will then be equal as chains.

We call such a choice of Floer complex \emph{perfect}. This means that the
complex is defined by nondegenerate critical points and counts of
trajectories, with a choice of perturbation for which its differential
vanishes. Simply replacing a Floer complex by its homology would not
provide the geometric representatives needed later. The task in this
section is to construct perfect complexes by choosing the perturbations.
Section~\ref{loc:section} will explain how to use the resulting local
chain relations inside a larger foam cobordism.

Write $\mathcal F=SO(3)/V_4$ for the space of ordered triples of mutually
orthogonal unoriented lines in $\mathbb R^3$. We refer to its points as
orthogonal flags. In this section $L_n$ denotes the planar $n$-sided prism,
so that $L_4$ is the cube. This prism notation is local to this section;
it should not be confused with the six webs in the octahedral diagram.
Let $N$ be the double-bigon theta web. More explicitly, its vertices are $p,q,r,s,t,u$, and its edges are
\[
 pq,\ pr,\ ps,\ qt,\ qu,\ ru,\ ru,\ ts,\ ts.
\]
The doubled edges bound the two specified bigons; collapsing both gives
the theta web $\Theta$. These webs are drawn in
Figure~\ref{fig:local-webs}; the marking Hopf link is omitted.

\input{figures/local_webs}

\begin{proposition}\label{lm:perfect}
For each of the following planar webs, there are arbitrarily small good
holonomy perturbations for which the geometric complex $\CF(Q)$ has the
indicated number of generators and differential zero:
\[
\begin{array}{c|rrrrrr}
Q&\varnothing&\Theta&L_2&L_3&L_4&N\\ \hline
\dim\CF(Q)&1&6&12&6&24&24.
\end{array}
\]
The generators may all be chosen to be flat connections.  For each fixed
$Q$, their unperturbed Chern--Simons lifts can be chosen equal.  The planar
handcuff web has an empty complex for all sufficiently small perturbations.
\end{proposition}

As in the definition of $\J$, the Hopf link used for marking is present
in every occurrence of $\CF$. Thus even for the empty web there is a
three-dimensional gauge-theory problem: $\CF(\varnothing)$ is the
one-generator complex of the marked Hopf link. This observation matters
when the empty-web factor is retained in a cobordism or an excision.

We use the holonomy perturbations and the notion of a good perturbation
from \cite[Section 3.2]{KM-web}. The proof has two parts. First we find
small perturbations with exactly the numbers of critical points listed
above. We then compare those numbers with known lower bounds for the
homology dimensions. Equality forces the differentials to vanish. Most
of the flat loci are Morse--Bott; the cube requires a separate analysis
at the intersection of three branches.

\subsection{Analytic reduction and trace perturbations}

The marking allows us to describe the flat connections by holonomy
without taking a quotient by overall conjugation. More precisely,
\cite[Lemma 2.10]{KM-web} identifies $\mathcal R^\sharp(Q)$ with the
representations of the web complement for which every meridian has
order two. For a planar web, choose the usual meridians associated to
its edges. The holonomy of an edge meridian is a half-turn $R_v$ about
an unoriented line $v$. At a vertex, the three lines are mutually
orthogonal. The representation varieties below can therefore be
calculated in terms of these lines.  The identity
\begin{equation}\label{lm:trace}
 \operatorname{tr}(R_vR_w)=4(v\mathbin{\cdot}w)^2-1
\end{equation}
holds for unit representatives.  Words in based meridians define the
allowed cylinder functions after the usual thickening and integration
over a transverse disk.  We may include the finitely many functions used
here in the defining collection of cylinder functions.  This enlargement
preserves the analytic estimates and the separation property in the
construction of the perturbation space.

Two elementary properties will be useful.  The function
$(3-\operatorname{tr}g)/4$ is nonnegative on $SO(3)$ and vanishes at the
identity.  Also, the differential of trace is zero at the identity and
at every half-turn: writing a tangent vector as $gX$, with $X$ skew
symmetric, gives $\operatorname{tr}(gX)=0$ whenever $g$ is symmetric.
Consequently a trace word whose holonomy is an identity or a half-turn
has zero differential on the full configuration space.  This remains
true after thickening, since flat holonomies of the parallel loops are
conjugate.  Thus the flat critical points constructed below persist
exactly, rather than merely up to an unspecified displacement.

Here is the analytic reduction used in the smooth cases.  Suppose the
entire flat locus $M$ is compact and smooth, and the kernel of the
gauge-fixed Chern--Simons Hessian is $TM$.  In a Coulomb slice, its
self-adjoint elliptic Hessian is invertible on the normal complement.
Compactness of $M$ gives a uniform inverse on finitely many charts.
The implicit function theorem therefore solves the normal equation for
$\operatorname{CS}+\epsilon f$, and its reduced function on $M$ is
\begin{equation}\label{lm:mb-reduced}
 \operatorname{CS}|_M+\epsilon f|_M+O(\epsilon^2)
\end{equation}
in $C^2$, uniformly on those charts.  If $f|_M$ is Morse, there is
precisely one critical point near each of its critical points and none
elsewhere near $M$.  If those specified flat points are already critical
for the full $f$, they are the unique resulting critical points.

We also use uniform compactness as the perturbation tends to zero, not
merely compactness for each fixed perturbation.  For the fixed finite
collection of cylinder functions, the perturbed critical equation bounds
curvature by a constant tending to zero with the coefficients.  Local
orbifold gauge fixing on a finite cover, followed by the elliptic
estimates for that equation, gives convergence modulo gauge to a flat
connection for any sequence of critical points with perturbations
tending to zero.  The same argument applies in the tame perturbation
norm of \cite[Section 3.2]{KM-web}.  Thus a complete description of the
flat locus excludes additional small-perturbation critical points away
from its neighborhoods.  Strong marking supplies the gauge slices used
here.  All these statements concern the ordinary three-dimensional
critical-point problem; they make no assertion about regularity for a
new four-dimensional excision family.

Once finitely many nondegenerate critical points have been obtained,
\cite[Section 3.2]{KM-web} permits a further arbitrarily small good
perturbation that vanishes near their neighborhoods.  It preserves the
critical points and makes the trajectory moduli spaces regular.  The
absence of other critical points is stable under a sufficiently small
such perturbation, by the same compactness argument.

Let $h_1,h_2$ be the two marked Hopf meridians and put $h_3=h_1h_2$.
Their flat axes give the reference orthogonal flag.  For a vertex with
meridians $m_1,m_2,m_3$, set
\begin{equation}\label{lm:flag-height}
 f_{\mathcal F}=
 \sum_{i,j=1}^3\lambda_i\mu_j
 \frac{\operatorname{tr}\operatorname{Hol}(m_ih_j)+1}{4},
 \qquad \lambda=(0,1,3),\quad\mu=(0,1,4).
\end{equation}
On a flat flag this is $\operatorname{tr}(D_\lambda R^tD_\mu R)$.
Its critical equation is
$[D_\lambda,R^tD_\mu R]=0$.  Since both diagonal matrices have simple
spectra, there are exactly six critical flags.  In an $ik$ rotation
direction the Hessian is a nonzero multiple of
$(\lambda_i-\lambda_k)(\mu_{\sigma(i)}-\mu_{\sigma(k)})$.
Every critical point is therefore nondegenerate.  At each of these flags
every word in \eqref{lm:flag-height} is an identity or a half-turn, so
the full differential vanishes there.

\subsection{The smooth local and terminal models}

The theta flat space is $\mathcal F$.  Its Hessian kernel is its tangent
space, and \eqref{lm:flag-height} gives six flat generators by
\eqref{lm:mb-reduced}.  Its homology rank is six by
\cite[Proposition 5.7]{KM-web}.

For $L_3$, name the top vertices $t_0,t_1,t_2$ and the corresponding bottom
vertices $b_0,b_1,b_2$.  The top triangle's edge axes are pairwise
orthogonal, so write
\[
 t_0t_1=z,\qquad t_1t_2=x,\qquad t_2t_0=y.
\]
The vertical axes are forced to be $x,y,z$, respectively, and the bottom
axes are forced to agree with their corresponding top axes.  These
assignments satisfy all the bottom vertex relations.  They describe the
whole representation space, so $\mathcal R^\sharp(L_3)=\mathcal F$.
The description is also valid infinitesimally: each forced axis is a
nonzero cross product of two transverse axes, so it is obtained by an
invertible local elimination in projective coordinates.  No additional
infinitesimal variables remain.  Equivalently, the orthogonality
Jacobian has rank fifteen on the eighteen axis coordinates, with kernel
the three simultaneous rotations.  Holonomy identifies this kernel with
the kernel of the gauge-fixed Chern--Simons Hessian.  Thus this is a
Morse--Bott flat manifold, and \eqref{lm:flag-height} gives six flat
generators.

The two-sided prism has a different unperturbed flat space.  Write its
two bigon edge pairs as $a,b$ and $u,v$, and its other two edges as $c,d$.
The planar meridian presentation gives
\[
 ab=c=d=uv,\qquad a^2=b^2=u^2=v^2=c^2=d^2=1.
\]
The first vertex determines an orthogonal flag $(x,y,z)$, with
$a=R_x$, $b=R_y$, and $c=d=R_z$.  The remaining axes are
\begin{equation}\label{lm:l2-axes}
 u=R_{\cos\theta\,x+\sin\theta\,y},\qquad
 v=R_{-\sin\theta\,x+\cos\theta\,y},
 \qquad \theta\in\mathbb R/\pi\mathbb Z.
\end{equation}
This exhausts the representations.  The sign changes of an oriented
frame act on $\theta$ by reflection, and hence
\begin{equation}\label{lm:l2-space}
 \mathcal R^\sharp(L_2)
 =SO(3)\mathbin{\times_{V_4}}\mathbb{RP}^1
 =\mathbb P(L_x\oplus L_y)\longrightarrow\mathcal F,
\end{equation}
where the $L_i$ are the tautological lines.  This is a connected smooth
four-manifold.  The action on the $SO(3)$ factor is free, including at
the reflection-fixed fiber points.  The elimination leading to
\eqref{lm:l2-axes} solves all remaining axes smoothly and over the dual
numbers; it leaves exactly one fiber tangent direction.  It therefore
also proves the Morse--Bott assertion.

The cylinder function
\[
 q=\frac{3-\operatorname{tr}\operatorname{Hol}(m_am_u)}4
\]
restricts to $\sin^2\theta$.  For any fixed $\delta>0$, the restriction of
$f_{\mathcal F}+\delta q$ has exactly twelve Morse critical points,
the six coordinate flags with $\theta=0,\pi/2$.  In local flag and fiber
coordinates its Hessian is block diagonal, with fiber entry
$\pm2\delta$.  All twelve points are full critical points, by the trace
observation above.  Multiplying this function by a sufficiently small
positive number gives precisely twelve nondegenerate flat generators.

\begin{remark}\label{lm:l2-remark}
The literal unperturbed description of $L_2$ as two flag manifolds in
the proof of \cite[Lemma 5.12]{KM-web} is not used here.
Equation \eqref{lm:l2-axes} exhibits the intervening family explicitly:
$\operatorname{tr}(R_xR_{\cos\theta x+\sin\theta y})
=4\cos^2\theta-1$ varies.  Two flag critical manifolds are obtained
\emph{after} perturbing by a small multiple of $q$.
\end{remark}

For $N$, fix the axes at $p$ by
$pq=x$, $pr=y$, $ps=z$.  The first bigon forces $qu=y$ and the second
forces $qt=z$.  The two internal ordered axis pairs can be written
\[
\begin{split}
 ru &: (\cos\theta\,x+\sin\theta\,z,
             -\sin\theta\,x+\cos\theta\,z),\\
 ts &: (\cos\phi\,x+\sin\phi\,y,
             -\sin\phi\,x+\cos\phi\,y).
\end{split}
\]
There is no equation coupling $\theta$ and $\phi$.  Thus
\[
 \mathcal R^\sharp(N)=SO(3)\mathbin{\times_{V_4}}
    (\mathbb{RP}^1\times\mathbb{RP}^1)
 =\mathbb P(L_x\oplus L_z)\mathbin{\times_{\mathcal F}}
   \mathbb P(L_x\oplus L_y).
\]
The same invertible axis eliminations give a smooth five-dimensional
Morse--Bott flat manifold.  Pairing the first edge of each bigon with
$pq$ in the trace formula gives $q_1=\sin^2\theta$ and
$q_2=\sin^2\phi$.  The function
$f_{\mathcal F}+\delta(q_1+q_2)$ has exactly $6\cdot2\cdot2=24$
nondegenerate restricted critical points, all full flat critical points.
The reduction and compactness arguments give precisely these twenty-four
generators.

The empty web has the single nondegenerate flat point of the marked
Hopf model.  For the planar handcuff, a sphere meeting its bridge once
shows that the bridge meridian is null-homotopic in the complement:
the meridian contracts on the once-punctured sphere.  It cannot have
order-two holonomy.  There are no flat points, and uniform
small-perturbation compactness gives an empty critical set.

\subsection{A finite-dimensional lemma for the singular cube model}

For the cube, fixing one orthogonal flag leaves three one-dimensional
branches of flat connections, meeting at a point. Near that point the
normal part of the Chern--Simons function will have the form
$\lambda xyz$, with $\lambda\ne0$. We first give two elementary lemmas
for this singularity. The first removes higher-order terms; the second
shows how a small quadratic perturbation of mixed signs leaves only
one critical point near the intersection. The estimate in the second
lemma is needed to exclude critical points at distances larger than
the perturbation scale but still tending to the intersection.

\begin{lemma}\label{lm:normal-form}
Let $f$ be a real analytic germ on $\mathbb R^3$ whose full differential
vanishes on the three coordinate axes, with $f(0)=0$, zero quadratic
part, and cubic part $\lambda xyz$, where $\lambda\ne0$.  There is an
analytic change of variables tangent to the identity taking $f$ to
$\lambda xyz$.  The construction is uniform in compact parameter
families for which these hypotheses hold and $|\lambda|$ is bounded
away from zero.
\end{lemma}

\begin{proof}
The ideal of analytic germs vanishing on the coordinate axes is
$I=(yz,xz,xy)$.  This follows by grouping the convergent monomial series
according to which two variables occur.  Write $f=\lambda xyz+h$.
Then $h$ has order at least four, and every component of $\nabla h$
belongs to $I$.  With $\mathbf i=(yz,xz,xy)^t$, choose analytic
$R=O(|(x,y,z)|)$ and $b=O(|(x,y,z)|^2)$ such that
$\nabla h=R\mathbf i$ and $h=b^t\mathbf i$.  These choices follow by
the same monomial grouping, with convergence on a smaller fixed
neighborhood.  For $f_t=\lambda xyz+th$, put
$M_t=\lambda\mathbf 1+tR$.  Shrinking the neighborhood makes $M_t$
invertible for every $t\in[0,1]$.  The analytic vector field
$V_t=-M_t^{-t}b$ has order at least two and satisfies
$df_t(V_t)=-h$.  Its time-dependent local flow $\varphi_t$ obeys
\[
 \frac d{dt}f_t(\varphi_t)=h(\varphi_t)+df_t(V_t)(\varphi_t)=0.
\]
Thus $f\circ\varphi_1=\lambda xyz$.  Uniform bounds give the parameter
statement.  For parameters $r$ the flow fixes $r$ and solves the normal
equation fiberwise; no group action on nonflat configurations is needed.
\end{proof}

\begin{lemma}\label{lm:mixed-sign}
Suppose
\[
 f_\epsilon(x,y,z)=\lambda xyz+\epsilon q_\epsilon(x,y,z),
 \quad dq_\epsilon(0)=0,
 \quad \operatorname{Hess}q_\epsilon(0)
       \longrightarrow\operatorname{diag}(a,b,c),
\]
where $abc\ne0$, $\lambda\ne0$, and the $q_\epsilon$ are uniformly
$C^3$ on a fixed neighborhood.  If $a,b,c$ have mixed signs, then for
all sufficiently small positive $\epsilon$ the origin is the only
critical point in a fixed neighborhood, and it is nondegenerate.
The conclusion is uniform with compact additional parameters and
uniform nonzero bounds on the displayed coefficients.
\end{lemma}

\begin{proof}
Let $e_\epsilon$ denote the norm of the difference between the Hessian
and its diagonal limit.  Taylor expansion gives
\[
 \nabla q_\epsilon=(ax,by,cz)
       +O(e_\epsilon r+r^2),\qquad
 r=\max(|x|,|y|,|z|).
\]
We claim that every nonzero critical point has $r\le M\epsilon$ for
one fixed $M$.  Suppose, after relabeling, that $|x|=r$, and put
$s=\max(|y|,|z|)$.  The $y,z$ critical equations give
\[
 rs\le C\epsilon(s+e_\epsilon r+r^2).
\]
For $r\ge M\epsilon$ with $M$ large enough, absorption yields
$s\le C'\epsilon(e_\epsilon+r)$.  On a sufficiently small fixed
neighborhood and for small $e_\epsilon$, the $x$ equation then gives
\[
 \tfrac12\epsilon|a|r\le|\lambda yz|
       \le C''\epsilon^2(e_\epsilon+r)^2,
 \qquad r\le C'''\epsilon(e_\epsilon+r)^2.
\]
Shrinking that neighborhood and then taking $\epsilon$ small contradicts
$r\ge M\epsilon$, proving the claim.

Rescale $(x,y,z)=\epsilon(u,v,w)$ and divide the gradient equations by
$\epsilon^2$.  On the resulting fixed compact set, they converge in
$C^1$ to
\[
 \lambda vw+au=0,\qquad
 \lambda uw+bv=0,\qquad
 \lambda uv+cw=0.
\]
A nonzero solution must have all three coordinates nonzero, and hence
$u^2=bc/\lambda^2$, $v^2=ac/\lambda^2$, and
$w^2=ab/\lambda^2$.  These equations are impossible for mixed signs.
The origin has invertible derivative $\operatorname{diag}(a,b,c)$.
Uniform local invertibility excludes additional solutions near it;
compactness excludes solutions on the remaining bounded set.  The
original origin is exactly critical and has nondegenerate Hessian
$\epsilon\operatorname{Hess}q_\epsilon(0)$.
\end{proof}

Diagonality in the branch coordinates is essential in this lemma.
An arbitrary indefinite quadratic form is not covered.  Likewise,
rescaling alone would not exclude solutions whose distance is much
larger than $\epsilon$; that is the role of the preceding estimate.

\subsection{The Chern--Simons function near the cube's flat connections}

We now calculate the flat connections on the cube and relate that
calculation to the two preceding lemmas. It is necessary to keep track
of infinitesimal deformations as well as the set of flat connections:
the latter alone would not determine the first nonzero term of the
Chern--Simons function.

Number the top square $0,1,2,3$ and the bottom square $4,5,6,7$,
with spokes $i(i+4)$.  Fix the axes at vertex $0$ as
$v_{01}=e_1$, $v_{03}=e_2$, $v_{04}=e_3$.  Every remaining
representation is described by homogeneous coordinates
$[A_0:A_1],[B_0:B_1],[C_0:C_1]\in\mathbb{RP}^1$ with
\[
\begin{array}{lll}
v_{12}=(0,A_0,A_1),&v_{15}=(0,-A_1,A_0),\\
v_{23}=(B_0,0,B_1),&v_{37}=(-B_1,0,B_0),\\
v_{45}=(C_0,C_1,0),&v_{47}=(-C_1,C_0,0).
\end{array}
\]
The relations at vertices $2,5,7$ are exactly
\begin{equation}\label{lm:cube-homogeneous}
 A_1B_1=A_1C_1=B_1C_1=0.
\end{equation}
The axes $v_{26},v_{56},v_{67}$ are forced by cross products; they
are nonzero on this solution set, and their vertex-$6$ equations follow
from \eqref{lm:cube-homogeneous}.  Thus the fixed-frame flat variety
is three projective lines meeting at their common origin.

In the affine chart at that origin set $a=A_1/A_0$, $b=B_1/B_0$,
$c=C_1/C_0$.  The forced remaining vectors are
\[
 v_{26}=(b,a,-1),\qquad
 v_{56}=(-c,1,a),\qquad
 v_{67}=(-1,-c,-b).
\]
The three vertex-$6$ pairings are
\begin{equation}\label{lm:vertex6}
 v_{26}\cdot v_{56}=-bc,\qquad
 v_{26}\cdot v_{67}=-ac,\qquad
 v_{56}\cdot v_{67}=-ab.
\end{equation}
Thus the local ideal is exactly $(ab,ac,bc)$.  All eliminations used
invert nonzero coordinate functions and take nonzero cross products,
so this is a scheme-level local calculation, not merely a description
of the real zero set.  Away from the common point the fixed-frame
variety is smooth of dimension one.  Restoring the flag gives a
six-dimensional Hessian kernel at the common flag and a
four-dimensional kernel on the smooth branches.

For clarity we explain why the cubic in the reduced Chern--Simons
function is nonzero.  The local holonomy correspondence used here
also identifies infinitesimal flat deformations, including their
second-order obstructions.  Indeed parallel transport of a flat
connection with coefficients in $\mathbb R[t]/(t^3)$ gives a
representation over that ring; conversely the representation gives
locally constant transition functions and a flat bundle.  Gauge
equivalence is the corresponding change of trivializations.  The
finite local isotropy and the fixed marked Hopf factor impose their
same relations in both descriptions; the latter is rigid and fixes
the local framing.  This is the infinitesimal version of
\cite[Lemma 2.10]{KM-web}, applied in a gauge slice.

Elliptic Lyapunov--Schmidt reduction at the common flag gives a real
analytic reduced potential $g(r,a,b,c)$, where $r$ is a flag chart and
$a,b,c$ are the three normal kernel directions.  The three smooth
flat sheets can simultaneously be straightened onto the three normal
coordinate axes: their normal tangent lines are independent, so the
sum of their graph parametrizations has invertible differential.
All these axes consist of critical points and have the same
Chern--Simons value $C_0$.  The normal quadratic part vanishes, and
the only possible cubic is
\[
 g(r,a,b,c)=C_0+\lambda(r)abc+O(|(a,b,c)|^4).
\]
Every other cubic monomial has a derivative that is nonzero on some
coordinate axis.

If $\lambda(r)$ vanished, the full reduced gradient at that flag
would have no quadratic obstruction in the three normal directions.
The flag derivatives also have no such term, because the normal
Hessian vanishes along the entire flag.  Every first-order normal
vector would then extend through second order.  But the vector
$(a,b,c)=(t,t,0)$ cannot extend to a solution modulo $t^3$:
the coefficient of $t^2$ in $ab$ is one, independently of all
second-order corrections.  The infinitesimal holonomy correspondence
contradicts the alleged vanishing.  Thus $\lambda(r)\ne0$, uniformly
away from zero on finitely many charts of the compact flag.
Lemma~\ref{lm:normal-form} supplies the exact fiberwise form
$C_0+\lambda(r)abc$.

Define the three trace functions
\[
 q_a=\frac{3-\operatorname{tr}\operatorname{Hol}(m_{12}m_{03})}4,
 \quad q_b=\frac{3-\operatorname{tr}\operatorname{Hol}(m_{23}m_{01})}4,
 \quad q_c=\frac{3-\operatorname{tr}\operatorname{Hol}(m_{45}m_{01})}4.
\]
On the three flat branches their formulas are respectively
$a^2/(1+a^2)$, $b^2/(1+b^2)$, and $c^2/(1+c^2)$.
Their normal Hessians at the common flag are diagonal in these branch coordinates.
For example $q_a$ is nonnegative on the full configuration space and
vanishes at that flag, so its Hessian is positive semidefinite.  It
vanishes identically along the other two flat branches and the flag;
their tangent directions therefore lie in the Hessian kernel,
including all mixed entries.  Its second derivative along the
$a$-branch is two.  The same argument applies to $q_b,q_c$.

Perturb first by $\epsilon(q_a+q_b-q_c)$.  The four Tait flag orbits
are exactly critical for this full function.  After solving the
invertible complement, the limiting normal Hessian at the common
flag is $\operatorname{diag}(2,2,-2)$; the elimination changes it only
by terms tending to zero.  The flat flag remains exactly critical,
so the reduced perturbation has zero normal gradient there.
Lemma~\ref{lm:mixed-sign} excludes all other nearby normal critical
points, uniformly over the flag, and makes the normal Hessian
invertible.

At the three outer Tait flags the fiber Hessians are respectively
$-2\epsilon,-2\epsilon,2\epsilon$.  On compact portions of the
open branches the restricted derivative is nonzero.  Ordinary
Morse--Bott reduction there, together with the preceding central
analysis and uniform small-perturbation compactness, proves that the
entire perturbed critical set is precisely four Morse--Bott copies of
$\mathcal F$.  Add $\delta f_{\mathcal F}$, with $\delta$ chosen
sufficiently small \emph{after} $\epsilon$ is fixed.  Each flag then
has its six coordinate critical points, all still flat.  The normal
inverse may grow as $\epsilon$ tends to zero; the stated order of
choices accounts for this.  There are exactly twenty-four
nondegenerate generators.  A further good perturbation supported
away from them completes the geometric Floer complex.

\subsection{Zero differentials, actions and the local chain relations}

We have constructed the critical points. To show that the differentials
vanish, we use lower bounds for the dimensions of the corresponding
homology groups. Each bound comes from a part of the local relations
in \cite{KM-web} that does not require the chain homotopies we are
trying to construct.

For a bigon, the initial bubble-bursting calculation in the proof of
\cite[Proposition 6.5]{KM-web} gives maps with
\[
 ca=db=1,\qquad cb=da=0.
\]
They inject two copies of the collapsed web's homology into the
expanded web's homology.  Starting from the theta rank six, this
gives lower bounds twelve for $L_2$ and twenty-four for $N$.
For $L_3$, the collapsed-side triangle identity $ca=1$, proved by
theta pairings in \cite[Proposition 6.6, Figure 10]{KM-web}, injects
the tetrahedron homology, of rank six by
\cite[Proposition 5.10]{KM-web}.  It does not use the triangle-side
inverse relation.  Finally the initial neck-cutting and
bubble-bursting identities in the proof of
\cite[Proposition 6.8]{KM-web} inject the direct sum of the two
twelve-dimensional square resolutions into the cube.  They give
the lower bound twenty-four before the cube-side inverse relation
is established.

Each lower bound equals the number of geometric generators just
constructed.  For a finite complex over $\F$,
$\dim H(C,d)=\dim C-2\rk d$, so $d=0$ in each case.  The marked
Hopf unit has the same conclusion immediately.  This proves the
generator and differential assertions of Proposition~\ref{lm:perfect}.

Each of the flat spaces above is connected, including the cube's
three branches with their common flag.  Along a lifted path of flat
spatial connections, the four-dimensional curvature in temporal gauge
is $dt\wedge\dot A$, so its Chern--Weil action is zero.  The same
calculation applies to loops closing by an allowed marked gauge
transformation.  The action cover is therefore trivial along the
flat locus, giving the common unperturbed lifts asserted in
Proposition~\ref{lm:perfect}.  The perturbed critical values generally
differ; they are not being identified.

For fixed critical endpoints and Fredholm index, the loop identity
$\operatorname{SF}=8\kappa$ of \cite[equation (7)]{KM-web} fixes the
topological action of all trajectory classes contributing to one
differential entry.  Thus its zero mod-two count remains zero if
that entry is weighted by its topological action.  This is an
entrywise cancellation statement, not an assertion that individual
trajectories are absent.  Cancellation among different filling
cobordisms requires their own index and dot comparisons.

We can now return to the purpose of this section. A foam filling of a
local web defines a relative invariant in its Floer complex. Once one
of the perfect complexes above is fixed, such cycles
$p_j$ satisfying $\sum_j[p_j]=0$ satisfy the literal chain equality
$\sum_jp_j=0$.  This applies to the local filling relations used
in the localization construction, with their actual boundary
identifications.  In particular the two triangle composites have
different local boundaries.  Doubling the three-legged star gives
$\Theta$, whereas doubling the triangle tangle gives $L_3$.
For the triangle-side relation one must use the $L_3$ complex and
the two fillings in \cite[Figure 11]{KM-web}.  The collapsed-side
identity and the rank-six calculation above imply that the
expansion--collapse projection on $\J(L_3)$ is the identity;
applying it to the standard filling gives the equality of those
two classes, and hence of their relative chains in this complex.
This argument supplies the local chain equality.  Its transport
through a marked exterior, with coherent regular data and the
claimed action control, remains the separate localization task.

%% file: latex source/figures/local_webs.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=.65pt,
 every node/.style={font=\small},
 localvertex/.style={circle,fill=black,inner sep=1.35pt}]
  \begin{scope}[xshift=-4.4cm]
    \coordinate (p) at (-.9,0); \coordinate (q) at (.9,0);
    \draw (p)--(q);
    \draw (p) .. controls (-.45,1) and (.45,1) .. (q);
    \draw (p) .. controls (-.45,-1) and (.45,-1) .. (q);
    \node[localvertex] at (p) {}; \node[localvertex] at (q) {};
    \node at (0,-1.25) {$\Theta$};
  \end{scope}
  \begin{scope}
    \coordinate (a) at (-.7,.6); \coordinate (b) at (-.7,-.6);
    \coordinate (c) at (.7,.6);  \coordinate (d) at (.7,-.6);
    \draw (a)--(c) (b)--(d);
    \draw (a) .. controls (-1.12,.25) and (-1.12,-.25) .. (b);
    \draw (a) .. controls (-.28,.25) and (-.28,-.25) .. (b);
    \draw (c) .. controls (.28,.25) and (.28,-.25) .. (d);
    \draw (c) .. controls (1.12,.25) and (1.12,-.25) .. (d);
    \foreach \p in {a,b,c,d} \node[localvertex] at (\p) {};
    \node at (0,-1.25) {$L_2$};
  \end{scope}
  \begin{scope}[xshift=4.4cm]
    \coordinate (a) at (-1,-.7); \coordinate (b) at (1,-.7);
    \coordinate (c) at (0,1);
    \coordinate (d) at (-.38,-.35); \coordinate (e) at (.38,-.35);
    \coordinate (f) at (0,.32);
    \draw (a)--(b)--(c)--cycle;
    \draw (d)--(e)--(f)--cycle;
    \draw (a)--(d) (b)--(e) (c)--(f);
    \foreach \p in {a,b,c,d,e,f} \node[localvertex] at (\p) {};
    \node at (0,-1.25) {$L_3$};
  \end{scope}
  \begin{scope}[xshift=-4.4cm,yshift=-3.25cm]
    \draw (-.85,-.85) rectangle (.85,.85);
    \draw (-.34,-.34) rectangle (.34,.34);
    \foreach \sx in {-1,1} \foreach \sy in {-1,1} {
      \draw (.85*\sx,.85*\sy)--(.34*\sx,.34*\sy);
      \node[localvertex] at (.85*\sx,.85*\sy) {};
      \node[localvertex] at (.34*\sx,.34*\sy) {};}
    \node at (0,-1.35) {$L_4$};
  \end{scope}
  \begin{scope}[yshift=-3.25cm]
    \coordinate (p) at (-1.25,0); \coordinate (q) at (1.25,0);
    \coordinate (r) at (-.5,.6); \coordinate (u) at (.5,.6);
    \coordinate (s) at (-.5,-.6); \coordinate (t) at (.5,-.6);
    \draw (p)--(q) (p)--(r) (p)--(s) (q)--(t) (q)--(u);
    \draw (r) .. controls (-.22,.99) and (.22,.99) .. (u);
    \draw (r) .. controls (-.22,.21) and (.22,.21) .. (u);
    \draw (s) .. controls (-.22,-.99) and (.22,-.99) .. (t);
    \draw (s) .. controls (-.22,-.21) and (.22,-.21) .. (t);
    \foreach \v in {p,q,r,s,t,u} \node[localvertex] at (\v) {};
    \node[left,inner sep=2pt] at (p) {$p$};
    \node[right,inner sep=2pt] at (q) {$q$};
    \node[above left,inner sep=2pt] at (r) {$r$};
    \node[above right,inner sep=2pt] at (u) {$u$};
    \node[below left,inner sep=2pt] at (s) {$s$};
    \node[below right,inner sep=2pt] at (t) {$t$};
    \node at (0,-1.35) {$N$};
  \end{scope}
  \begin{scope}[xshift=4.4cm,yshift=-3.25cm]
    \coordinate (p) at (-.42,0); \coordinate (q) at (.42,0);
    \draw (p)--(q);
    \draw (p) .. controls (-1.7,1.2) and (-1.7,-1.2) .. (p);
    \draw (q) .. controls (1.7,1.2) and (1.7,-1.2) .. (q);
    \node[localvertex] at (p) {}; \node[localvertex] at (q) {};
    \node at (0,-1.35) {Handcuff};
  \end{scope}
\end{tikzpicture}
\caption{The local boundary webs. Here $L_n$ denotes the $n$-sided prism,
so $L_4$ is the cube; these labels are distinct from the octahedral
labels in Figure~\ref{fig:octahedron}. Collapsing the two bigons of $N$
gives $\Theta$. All pictures show planar embeddings. The Hopf link
used to define $\J$ is omitted.}
\label{fig:local-webs}
\end{figure}

%% file: latex source/sections/localization.tex
\section{Local relations and geometric chain homotopies}
\label{loc:section}

The local relations for foams have a familiar consequence. Suppose several
foam cobordisms agree outside a ball, and that the relative invariants of
the pieces inside the ball sum to zero. Then the maps induced by the full
cobordisms also sum to zero; this is \cite[Corollary~4.5]{KM-web}. We need a
chain-level version of this statement, together with a geometric description
of the chain homotopy.

The reason for keeping track of the homotopy is the argument to come.
After attaching specified foams at its incoming and outgoing ends, each
term will be a count of instantons on a closed foam, with the metric
varying in a one-parameter family. The topology of this closed foam enters
the index formula. An arbitrary algebraic chain homotopy would not give
us the four-manifold and foam needed for that calculation.

We first describe the cobordisms and the families of metrics that will
supply these chain homotopies. The marking data, including the framed
arcs used to define $\J$, are part of this description.
Proposition~\ref{loc:family-data} states that the data can be chosen
compatibly for all the families; its analytic proof is deferred to
Section~\ref{en:section}. We then combine the resulting identities and
apply them to the successive local reductions of $K_0$. This will give a
specified chain whose differential is $sc$, for each of the two source
cycles needed in the scalar calculation.

All complexes are over $\F$. If $f:E\to F$ is any linear map between complexes,
write $\delta f=d_Ff+fd_E$. Thus $\delta(fg)=(\delta f)g+f(\delta g)$,
and the maps associated to fixed cobordisms are $\delta$-closed. No absolute
integer grading on $\J$ is used in these identities.

\subsection{Local fillings, marked arcs and the empty factor}

Let $Q\subset S^3$ be the web obtained by intersecting a local foam with
the boundary of a four-ball. Suppose that $(P_j,\Sigma_j)$ is a finite
collection of fillings in four-balls, with a fixed identification of their
boundaries with $(S^3,Q)$ and a common boundary collar. Removing a small
ball disjoint from $\Sigma_j$ turns a filling into a cobordism from the
empty web to $Q$. Fix the puncture and a framed arc to the basepoint
on $S^3$, common to these fillings and disjoint from every foam. The resulting
cobordism defines a chain map
\[
 p_j:U\longrightarrow D,\qquad
 U=\CF(\varnothing),\quad D=\CF(Q).
\]
Here $U=\F u_\varnothing$, with $d_U=0$, is the geometric Floer complex
for the empty web constructed in Section~\ref{lm:section}. Although it
has only one generator, its boundary three-sphere still carries the Hopf
link and marking used in the definition of $\J$. We keep this sphere in
all the cobordisms below. The puncture and framed arc are precisely the
additional data in \cite[Definition~3.11]{KM-web}; we do not assert that
the construction is independent of the arc.

Suppose the fillings are inserted in cobordisms from a web $K$ to a web $K'$,
with a common exterior. Put
\[
 E=\CF(K),\quad F=\CF(K'),\quad
 S=\CF(K\sqcup Q),
\]
where the split union defining $S$ lies in one connected three-sphere.
The letters $D,E,F$ in this local construction are names for complexes;
in particular $E$ here is not the four-ended exterior of
Section~\ref{alg:section}.
Join the local ball to the incoming boundary by a thin tube in the common
exterior, disjoint from the foam and all dots. A regular neighborhood of the
incoming collar, tube and ball gives an insertion cobordism. Its map and
the map of the remaining exterior have types
\[
 L_j:E\longrightarrow S,\qquad O:S\longrightarrow F.
\]
Write $F_j:E\to F$ for the map of the original cobordism. The local
zero-handle and the one-handle given by the joining tube cancel. Thus the
insertion cobordism is the boundary connected sum of the cylinder on $K$
and the punctured filling, with their specified arcs. The cylinder on $K$
will be called the \emph{spectator cylinder}: the local replacement does
not change its foam. Stretching a neck between the insertion cobordism
and the remaining exterior gives a one-parameter family. Its two limits
are the original cobordism and the broken composite, so its chain
homotopy satisfies
\begin{equation}\label{loc:composition}
 \delta R_j=F_j+OL_j.
\end{equation}
If $F_j$ is a product representative, comparison with the strict chain
identity requires its product-continuation homotopy as well.

We will also use the excision cobordism that joins two Hopf-marked
three-spheres. It transfers $K$ and $Q$ from separate spheres to their
split union in one sphere, leaving an empty-web sphere as the other
component. This cobordism, which we call the Hopf-excision core, gives
chain maps
\begin{equation}\label{loc:types}
 \Psi_{K,Q}:E\otimes D\longrightarrow S\otimes U,
 \qquad V=\Psi_{K,\varnothing}:E\otimes U\longrightarrow E\otimes U.
\end{equation}
Let $V'$ denote the reverse core map. Both tensor factors in
\eqref{loc:types} represent connected boundary components, including the
empty-web components. They cannot be discarded when specifying the
four-manifold, markings or bundle sectors.

\subsection{Moving the local filling past the excision cobordism}

There are two ways to combine the filling $p_j$ with excision. We can
first create $Q$ in a separate sphere and then apply $\Psi_{K,Q}$.
Alternatively, we can first apply $V$ and then insert the filling into
the sphere containing $K$. Moving the filling from one side of the
excision region to the other gives the chain homotopy between these
composites. We denote it by $N_j$; the required identity is
\begin{equation}\label{loc:naturality}
 \delta N_j=\Psi_{K,Q}(1_E\otimes p_j)+(L_j\otimes1_U)V,
 \qquad N_j:E\otimes U\longrightarrow S\otimes U.
\end{equation}
To describe this family, observe that the Hopf surgery in the excision
cobordism is disjoint from product regions containing the webs. Choose
one such spectator region $\mathbb R\times B_Q$ connecting
the second incoming sphere to the outgoing sphere containing the split web.
Place the compact transition of the punctured filling there, with empty
incoming web and outgoing web $Q$, and with product structure near the
lateral boundary. The puncture and framed basepoint arc lie outside this
product ball. Translate the transition along the $\mathbb R$ coordinate.
At one end it occurs before excision, and at the other it occurs after
excision. These are exactly the two compositions in
\eqref{loc:naturality}. There is one relative-position parameter. At finite
parameter values an isotopy supported in the spectator tube identifies the
underlying marked cobordism; the family can be viewed as a family of pulled
back metrics and perturbations on that fixed cobordism.

The smooth-core version of this translation is described in
\cite[Section~4, equation~(20)]{ISST}. The partial marking is checked
below, and the web compactification is treated in Section~\ref{en:section}.
The singular local filling never crosses the Hopf surgery, and the
translation preserves its facets, dots and prescribed normal collars.

Fix the bundle and the gauge subgroup on the excision core before making
this translation. Within the spectator region retain the ordinary partial
marking of $p_j$. In particular, do not enlarge the marking across the
whole complement of $Q$ and then require its classes to extend over an
arbitrary $P_j$. That stronger extension condition is neither given nor
needed.

The ordinary filling factor at either limiting composition has product
Hopf-tube marking. On each connected component its marking domain minus
the singular set is the product of an interval with a Hopf-ball complement.
Restriction to either endpoint is consequently an isomorphism on $H^0$
and $H^1$ over $\F$. It is both left- and right-proper in the sense of
\cite[Definition~3.5]{KM-web}. These proper factors supply the
Mayer--Vietoris condition of \cite[Proposition~3.4]{KM-web}; one need not
assert properness for an isolated excision block with disconnected ends.
The additional finite core quotient remains part of the auxiliary map.

For clarity, an elementary endpoint calculation explains why the core
marking does not introduce new ordinary critical generators. Let $H$ be
the Hopf link in a ball $B_H$ and let $B_1,\ldots,B_m$ be spectator balls,
where $m=1$ or $2$. Set
\[
 M_m=S^3\setminus\bigl(H\cup\textstyle\bigcup_a\operatorname{int}B_a\bigr),
 \qquad U_H=B_H\setminus H.
\]
Attaching the simply connected region outside $B_H$ along its boundary
sphere shows that restriction gives an isomorphism
\begin{equation}\label{loc:endh1}
 H^1(M_m;\F)\xrightarrow{\ \cong\ }H^1(U_H;\F)=\F^2.
\end{equation}
Hence the marking enlargement has zero covering kernel, by
\cite[Lemma~2.4]{KM-web}. The ranks of $H^2$ are $m+1$ and $2$,
respectively. For $m=2$ the extra bundle choice is detected by the sphere
separating the two spectator balls. Fix its $w_2$ evaluation to be zero.
Every flat connection has this value, since a flat bundle on $S^2$ is
trivial. Compactness of the small-perturbation critical set excludes
critical points in the other sphere sector for sufficiently small
perturbations. This verifies the endpoint identification; it is not a
claim that all marking classes extend across all local fillings.

The subgroup for a disconnected composition must include its
Mayer--Vietoris classes. The explicit calculation in
Section~\ref{loc:torus-geometry} specifies this subgroup and its
restrictions at all ordinary and torus ends.

\subsection{A geometric inverse and the correlated torus ends}
\label{loc:torus-geometry}

Next we compare the composite of the excision cobordism and its reverse
with the product cobordism. At the chain level we need a homotopy
$H_{\mathrm{exc}}$ satisfying
\begin{equation}\label{loc:inverse}
 \delta H_{\mathrm{exc}}=VV'+1_{E\otimes U}.
\end{equation}
As with the preceding comparison, an inverse on homology is not enough:
we need to know the cobordisms on which the homotopy counts instantons.
The geometric comparison cuts the composite along a three-torus and
fills its two new boundary components with copies of $T^2\times D^2$.
There is a marking issue in making this comparison. Each torus end has
two critical lifts, but the allowable change of marking exchanges the
two lifts at both ends at once. We must therefore keep track of the
pair of lifts, rather than identify the two lifts independently at
each end. We give the marking calculation first.

\paragraph{The excision cobordism and its marking.}

Write $W_H,\overline W_H$ for the forward and reverse Hopf-excision cores,
$X_c$ for their composite, $N=T^2\times S^1$ for its internal torus,
and $X_p$ for the result of cutting there and inserting two
$T^2\times D^2$ caps. Let $Z_{\mathrm{cut}}$ be the common cut exterior.
The ordinary incoming and outgoing manifolds each have two
three-sphere components, including the retained empty-web factor.

The excision block is described by $T^2\times\mathcal U$, where
$\mathcal U$ is a disk with corners. The four solid-torus pieces attached to its sides contain
the Hopf annuli. After deleting those annuli, their complements are
torus collars extending the sides of $\mathcal U$. Deleting the spectator
$B^3\times I$ tubes does not change $H^1$, by Mayer--Vietoris with
intersection $S^2\times I$. Thus the marking-domain complement has the
same $H^1$ as $T^2\times\mathcal U$. Ordinary end restriction
identifies its two $H^1$ generators with the Hopf meridians.
The underlying disk and spectator construction are the excision model
of \cite[proof of Theorem 5.6]{KM-unknot} and \cite[Section 4]{ISST}.

Gluing $\mathcal U$ to its reverse along the two intermediate intervals produces
an annulus $\mathcal A$. Use inverse torus identifications on the reverse core;
there is no torus monodromy around $\mathcal A$. If $z$ denotes its angular class,
the composite marking complement, denoted $C_c$, has
\[
 H^1(C_c;\F)=H^1(T^2;\F)\oplus\F z.
\]
Cutting the central circle gives two annuli $\mathcal A_1,\mathcal A_2$ and sends
$z$ to $(z_1,z_2)$. Each $z_i$ restricts to $ds$ on its torus boundary
and to zero on every ordinary end. Filling the central boundary circle
by a disk kills $z_i$.

The cohomology of the marking complement is not the same as the
cohomology that specifies the additional finite quotient by changes of
marking. For the latter we use the ambient cobordism. The individual four-ended core
has $H^1(W_H;\F)=0$, as does its reverse. The two-component intermediate
boundary gives one Mayer--Vietoris class $c$ on the composite:
\[
 H^1(X_c;\F)=\F c,\qquad H^1(X_p;\F)=0.
\]
The class $c$ evaluates to one on the core loop crossing the two
different intermediate components, so it restricts to $z$ in the
marking complement. It is precisely the extra class needed for
composition across that disconnected boundary. Writing $\Gamma$ for this finite group on each of the indicated pieces,
we obtain
\begin{equation}\label{loc:torus-groups}
 \Gamma_{W_H}=\Gamma_{\overline W_H}=0,\quad
 \Gamma_c=\F c,\quad
 \Gamma_{\mathrm{cut}}=\F(z_1,z_2),\quad
 \Gamma_p=0.
\end{equation}
Their restrictions to ordinary external ends are zero in the ordinary
marking quotient. This follows also by restriction through
$H^1(S^3;\F)=0$.

More explicitly, in the complement basis $(x_i,y_i,z_i)$ the ordinary
restriction has matrix
$\left(\begin{smallmatrix}1&0&0\\0&1&0\end{smallmatrix}\right)$,
up to the fixed meridian interchange, and torus restriction is the
identity. After capping, only $(x_i,y_i)$ remain and ordinary restriction
is injective. In ambient cohomology, restriction across $N$ is
$(a,b)\mapsto(a+b)ds$, whose kernel is the diagonal. These matrices
also show that no further endpoint-trivial partial-marking kernel
survives on the product side. The fixed product coordinates are used:
the meridian coefficient alone would not rule out extra $dx,dy$ terms
after an arbitrary change of torus framing.

The capped manifold $X_p$ has two product components. A connected cap
attached along one connected boundary cannot join two components of $Z_{\mathrm{cut}}$.
It follows that $Z_{\mathrm{cut}}=Z_1\sqcup Z_2$, with each $Z_i$ carrying the ordinary
strong ends of its product component. In particular $N$ separates $X_c$.
Its absolute dual in $H^1(X_c;\F)$ is zero. The nonzero class $c$ above
is the disconnected-composition class, not the dual of this separating
cut. Consequently the general trace hypothesis involving the class dual
to the cut imposes no further condition in this topology.

Fix the flat bundle $P_T$ on $T^2$ with orthogonal half-turn holonomies.
Use its product pullback over $\mathcal U$, its reverse, and both caps. The gluing
identifications are fixed to agree with this one reference. On $N$ this
gives
\[
 w_2(P_N)=\operatorname{pr}_{T^2}^*w_2(P_T);
\]
both mixed two-torus evaluations are zero. The third holonomy of the
flat connection is the identity. This specification is needed: merely
requiring nonzero $w_2[T^2]$ would leave other sectors.

The spectator region is excluded from this marking. Thus this core
construction preserves the ordinary marking, proper factors and framed
arcs of the translation in \eqref{loc:naturality}.

We also need to realize the class $z$ by a change of the marking
isomorphism, rather than merely record it in cohomology. This change is
made on the Hopf core; it need not extend as a gauge transformation
across the spectator foam. For existence, let $L_z$ be the real line
bundle with $w_1(L_z)=z$. A unit section of
$L_z\otimes(\mathbb R\oplus E_\mu)$ supplies local unit quaternions
whose conjugations patch to a marking automorphism with lift
obstruction $z$. The first obstruction is in $H^4(C_c;\mathbb Z)$,
which vanishes for this core with boundary, and there are no higher
obstructions in dimension four. Its square is liftable. This realizes
the indicated order-two deck action without imposing a new condition
on the spectator foam.

\paragraph{Retaining the two torus lifts jointly.}

In the specified bundle sector on $N$, the flat critical point has two
lifts when we take the quotient by determinant-one gauge transformations.
Denote them by $t_0,t_1$. The angular gauge class $ds$ exchanges them.
Each is acyclic: the cohomology with coefficients in its adjoint local
system is zero. Indeed, that local system is a sum of three real
characters, each nontrivial on $T^2$. The same argument proves
acyclicity on $T^2\times D^2$.

On the pair of oppositely oriented torus boundaries, the restriction
of \eqref{loc:torus-groups} acts by
\[
 (t_i,t_j)\longmapsto(t_{i+1},t_{j+1}).
\]
Thus the four ordered pairs of critical lifts give two orbits. The
complex for the pair of torus boundaries, with this quotient, is
\begin{equation}\label{loc:joint-torus}
 \mathcal T_\Delta=\F\mathfrak a\oplus\F\mathfrak b,\qquad
 \mathfrak a=[00]=[11],\quad \mathfrak b=[01]=[10].
\end{equation}
It has zero differential: the two orbits differ in grading by four
and admit no index-one trajectory. One may equivalently begin with
the two perfect determinant-one torus complexes and take their
diagonal quotient. Quotienting them separately would also identify
$\mathfrak a$ with $\mathfrak b$, which the geometry does not permit.

\begin{lemma}[The matching torus limits]\label{loc:matching-orbit}
Use the same exterior metric, equation, dot data and relative sectors on
$Z_{\mathrm{cut}}$, with perturbations and cuts invariant under the
indicated marking quotient. Let $\mathcal X_{ij}$ be its moduli problem with determinant-one
torus limits $(t_i,t_j)$, before the extra finite quotient. Let $G$ be
that extra quotient and $G_0$ the kernel of its boundary-lift action.
If its image is the diagonal exchange, then
\begin{equation}\label{loc:toruscontract}
 (\mathcal X_{00}\sqcup\mathcal X_{11})/G
 \;\cong\;\mathcal X_{00}/G_0.
\end{equation}
For \eqref{loc:torus-groups}, $G=\Gamma_{\mathrm{cut}}$ and $G_0=0$.
With the fixed product cap framings, the composite cylinder and the
two caps select the left and right sides of \eqref{loc:toruscontract},
respectively.
\end{lemma}

\begin{proof}
The generator is an actual marking-deck transformation induced by
$c|_{Z_{\mathrm{cut}}}$. It exchanges $\mathcal X_{00}$ and $\mathcal X_{11}$ and
preserves the equation and cuts. Each matching orbit has exactly one
representative in $\mathcal X_{00}$, modulo $G_0$. This proves the
bijection before counting. It is not division of a mod-two count by two.

The flat cylinder has matching lifts $00$ and $11$, interchanged by
its extending angular class. It selects the matching orbit $\mathfrak a$ once.
The product flat cap pair has the single lift $00$ in the chosen
boundary framings. The class $ds$ cannot extend across a disk cap.
Consequently the group extending across both caps is exactly $G_0$,
and the pair selects the right side of \eqref{loc:toruscontract}.
Both cap framings have been aligned with the same $P_T$ reference;
changing only one of them would select the other orbit.

There is no further determinant-central multiplicity. The incidence
graph for the original $W_H,\overline W_H$ composition has two vertices
and two edges, and its one-dimensional $H^0$ Mayer--Vietoris cokernel
is exactly the included class $c$. The torus-cylinder decomposition
has graph $Z_1$--cylinder--$Z_2$, a tree. The cap decompositions have
two disjoint single-edge graphs. Their corresponding cokernels are
zero. This is the central-lift issue in the composition convention of
\cite[Propositions 5.4--5.5]{KM-unknot}.
\end{proof}

The bijection is induced by marking-deck transformations on a fixed
exterior; these cover the same underlying connection problem.
It preserves curvature action, index and cut-down data. Both local
fillings are flat and have zero action. No trajectory switching $t_0$
and $t_1$ is inserted.

\paragraph{The common term in the two neck-stretching limits.}
Let
\[
 Q_{\mathfrak a},Q_{\mathfrak b}:E\otimes U\longrightarrow E\otimes U
\]
be the operations obtained by counting on the cut exterior with the
torus boundary condition $\mathfrak a$ or $\mathfrak b$, respectively.
The preceding lemma says that the flat cylinder and the two flat caps
both give the term $Q_{\mathfrak a}$. Let $W_c$ and $W_p$ be the maps
of the composite and product cobordisms before stretching the torus
necks. The four comparison homotopies then satisfy
\begin{align}
 \delta H_{\mathrm{comp}}&=VV'+W_c,\label{loc:foura}\\
 \delta H_{\mathrm{cut},c}&=W_c+Q_{\mathfrak a},\label{loc:fourb}\\
 \delta H_{\mathrm{cut},p}&=W_p+Q_{\mathfrak a},\label{loc:fourc}\\
 \delta H_{\mathrm{cont}}&=W_p+1.\label{loc:fourd}
\end{align}
Each line has one parameter on a fixed cobordism: ordinary composition,
neck stretching on the composite, simultaneous neck stretching at the
two product caps, and product continuation. The two middle broken terms
agree by Lemma~\ref{loc:matching-orbit}. Proposition~\ref{en:torus-gluing}
proves that they are the full torus ends in the dimensions being counted,
including the one-parameter diagonal of the two cap neck lengths.

Their sum is $H_{\mathrm{exc}}$ and satisfies \eqref{loc:inverse}.
The operation $Q_{\mathfrak b}$ is retained in the joint boundary model;
neither flat filling selects it, and no vanishing assertion about it is
needed. The replacement pieces $T^3\times I$ and $T^2\times D^2$ are
smooth and disjoint from the foam. This comparison changes no dot,
normal framing or parameter count. Its topological excess is computed
in Proposition~\ref{geo:allterms}.

\begin{proposition}[Geometric comparison families]\label{loc:family-data}
For the finite collection of local relations below, the identities
\eqref{loc:composition}, \eqref{loc:naturality} and
\eqref{loc:foura}--\eqref{loc:fourd} can be realized by the indicated marked
cobordisms and one-parameter families with shared endpoint data. The
local complexes are the actual perfect complexes used for the relative
chains $p_j$. On each common broken face, the metric, perturbation,
bundle restriction, marking quotient and dot data agree.

The zero- and one-dimensional cut-down spaces are regular. Their ends
are the stated parameter limits, ordinary Floer breakings and the even
local tetrahedral bubble branches of the bifold construction. The torus
limits use the matching coefficient $Q_{\mathfrak a}$ with multiplicity
one. Moreover, for any $\varepsilon>0$, the data can be chosen so that the
total perturbation error in the action estimate for each complete
capped term is less than $\varepsilon$, as in
Theorem~\ref{en:simultaneous-data}.
\end{proposition}

\begin{proof}
The constructions above specify the collared cobordisms, the actual
subgroups and their restrictions, the bundle sectors and the flat
matching terms. Ordinary fillings are proper at the required cuts.
Every ordinary comparison component, including each component of
$Z_{\mathrm{cut}}$, retains a strongly marked ordinary end.
The only additional isolated pieces are the torus cylinder and caps.

The analytic proof is supplied in Section~\ref{en:section}:
Proposition~\ref{en:collar} gives universal surjectivity by varying
additional time-dependent perturbations on ordinary end collars, with
the endpoint complexes fixed;
Proposition~\ref{en:torus-gluing} gives the torus compactification and
its gluing charts. The relative choice argument and quantitative bounds
in Theorem~\ref{en:simultaneous-data} then select one shared collection
of data. That argument uses the explicit geometries above and their
common boundary faces, not the localization identity or the value of
any scalar coefficient. Thus it introduces no circular dependence on the algebraic
consequences proved next.
\end{proof}

\subsection{The chain homotopy for a local relation}

We can now combine the preceding comparisons. The formula below has
three terms for each filling: the composition homotopy, the homotopy
that moves the filling past excision, and the homotopy that cancels
excision with its reverse. Keeping the one-generator complex $U$ in
the formula makes the domains and codomains explicit.

\begin{proposition}[The localization chain homotopy]
\label{loc:constructor}
Use the geometric comparison maps of
Proposition~\ref{loc:family-data}. Define a map on
$E\otimes U$ by
\begin{equation}\label{loc:K}
 \widetilde K=\sum_j\left(
 R_j\otimes1_U+(O\otimes1_U)N_jV'
 +(OL_j\otimes1_U)H_{\mathrm{exc}}\right).
\end{equation}
Then
\begin{equation}\label{loc:residual}
 \delta\widetilde K=
 \sum_jF_j\otimes1_U+
 (O\otimes1_U)\Psi_{K,Q}
       \left(1_E\otimes\sum_jp_j\right)V'.
\end{equation}
In particular, if $\sum_jp_j=0$ as actual chain maps $U\to D$, the
identification $U=\F u_\varnothing$ gives a homotopy $K_{\mathrm{loc}}$
with $\delta K_{\mathrm{loc}}=\sum_jF_j$. Every constituent of
\eqref{loc:K} has exactly one family parameter.
\end{proposition}

\begin{proof}
All fixed cobordism maps are $\delta$-closed. Apply the Leibniz rule and the
three identities to obtain, for each $j$,
\begin{align*}
 \delta\bigl(R_j\otimes1_U\bigr)
   &=F_j\otimes1_U+OL_j\otimes1_U,\\
 \delta\bigl((O\otimes1_U)N_jV'\bigr)
   &=(O\otimes1_U)\Psi_{K,Q}(1_E\otimes p_j)V'
       +(OL_j\otimes1_U)VV',\\
 \delta\bigl((OL_j\otimes1_U)H_{\mathrm{exc}}\bigr)
   &=(OL_j\otimes1_U)VV'+OL_j\otimes1_U.
\end{align*}
The repeated terms cancel over $\F$. Summing proves
\eqref{loc:residual}. The identification with $K_{\mathrm{loc}}$ is an
identification of linear map spaces; it is not a claim that each
underlying cobordism is a product with an empty factor. Only $R_j$, $N_j$
or one summand of $H_{\mathrm{exc}}$ varies in each constituent. All other
factors are fixed, so no second parameter is introduced.
\end{proof}

If $d_D=0$, equality of the relative invariants $\sum_j[p_j]=0$ implies
$\sum_jp_j=0$ literally. This is why the local complex must be a genuine
zero-differential Floer complex. If instead we replaced $D$ by its homology using an arbitrary chain
equivalence, the comparison would introduce further homotopies for which
we had not specified any cobordisms.
The relation is used over $\F$; no equality of action-weighted relative
invariants is asserted.

\subsection{The local relations used below}

We apply this construction to four kinds of local relation. To find the
boundary web $Q$, enclose the local foam in a four-ball and inspect its
intersection with the boundary sphere. In the present cases this amounts
to doubling the corresponding tangle. The results are:
\begin{center}
\begin{tabular}{lll}
\hline
Relation & Local boundary & Occurrences\\
\hline
Square decomposition & Cube & $4$\\
Triangle-side inverse & Triangular prism $L_3$ & $13$\\
Source comparison, $A$ component & Theta & $1$\\
Source comparison, $B$ component & Handcuff & $1$\\
\hline
\end{tabular}
\end{center}

For the triangle relation, let $T$ be the triangle tangle with three
external legs and $Y$ the three-legged star. Doubling $Y$ gives theta;
doubling $T$ gives $L_3$. The star-side composite and the triangle-side
composite therefore require different local complexes. The two relative
relations are the fillings in \cite[Figures~10--11 and
Proposition~6.6]{KM-web}. A rank-six identification alone cannot exchange
these boundaries.

For the source comparison, the local incoming tree has two vertices joined
by one edge and exterior pairs $(9,11)$ and $(10,2)$. The $A$ smoothing
pairs $(9,10)$ and $(2,11)$. Both smoothing arcs join the two vertices in
the doubled boundary, yielding theta. The $B$ smoothing pairs $(9,11)$
and $(10,2)$; each arc gives a loop at one vertex, leaving a connecting
bridge. Its boundary is the handcuff. The latter has no flat connection:
a sphere meeting the bridge once makes the bridge meridian trivial, while
bifold holonomy requires a nontrivial half-turn. Thus it has an empty
complex for sufficiently small perturbations.

The theta source filling has the collapsed-side triangle comparison.
The three seam paths between its two tetrahedra are, in the labelled local
movie,
\[
 t_1\!-!20\!-!t_2,\qquad
 t_1\!-!22\!-!24\!-!t_2,\qquad
 t_1\!-!23\!-!25\!-!t_2.
\]
The intervening facets are the prescribed planar disks, so this is the
relative filling of Figure~10, with its specified collars. Its equality
with the ordinary source filling is a relative theta relation. In an
actual perfect theta complex it is a literal chain equality. The
handcuff relative chain is zero in the empty complex. Application of
Proposition~\ref{loc:constructor} therefore gives the two components of
\[
 \delta L_H=P_X\widehat H I_Z+(s,0),
\]
with the common geometric data of Proposition~\ref{loc:family-data}.
The fourth square relation gives
$\delta T_X=1+I_XP_X$. These are the transfer homotopies used by the
normalized scalar formula.

\subsection{Combining the reductions of $K_0$}

Recall that the two cycles $c_1,c_3$ used in the finite calculation have
$[sc_1]=[sc_3]=0$. Thus each $sc_i$ is a boundary. We now construct a
single operator $T_A$ such that $T_Asc_i$ is a primitive for this boundary:
$d(T_Asc_i)=sc_i$. The point of using the reductions of $K_0$ is to
express $T_A$ as a sum of the geometric homotopies already described.

Let $A=\CF(K_0)$, with the two facial square reductions at
$(2,3,13,11)$ and $(8,9,10,18)$ in the labelled web. The second reduction
is made on both branches of the first. Write
\[
 P_i:A\to A_i,\quad I_i:A_i\to A,\qquad
 Q_{ij}:A_i\to A_{ij},\quad J_{ij}:A_{ij}\to A_i
 \quad (i,j\in\{0,1\}).
\]
The four subsequent routes contain $2,4,4,3$ triangle collapses,
respectively. Denote their composite collapses and reverse maps by
\[
 R_{ij}:A_{ij}\to D_{ij},\qquad S_{ij}:D_{ij}\to A_{ij}.
\]
The terminal webs are a double-bigon theta, theta, theta and $L_2$, with
actual zero-differential complexes of dimensions $24,6,6,12$, respectively,
as constructed in Proposition~\ref{lm:perfect}.

Let $K$, $L_i$ and $T_{ij}$ be the geometric homotopies supplied by
Proposition~\ref{loc:constructor}, so that
\begin{equation}\label{loc:routeidentities}
 \delta K=1+\sum_iI_iP_i,\qquad
 \delta L_i=1+\sum_jJ_{ij}Q_{ij},\qquad
 \delta T_{ij}=1+S_{ij}R_{ij}.
\end{equation}
The last homotopy is obtained by combining the successive triangle
relations. If $r_k:A_{k-1}\to A_k$ and
$s_k:A_k\to A_{k-1}$ are successive triangle maps and
$\delta h_k=1+s_kr_k$, then
\[
 T=h_1+s_1h_2r_1+\cdots+
 s_1\cdots s_{m-1}h_mr_{m-1}\cdots r_1
\]
satisfies $\delta T=1+(s_1\cdots s_m)(r_m\cdots r_1)$.
Indeed, the terminal term of each summand cancels the initial term of the
next. Every summand still has one parameter.

\begin{proposition}[Common source primitive]\label{loc:primitive}
With the actual maps and homotopies in \eqref{loc:routeidentities}, set
\begin{align*}
 T_A&=K+\sum_i I_iL_iP_i+
       \sum_{i,j}I_iJ_{ij}T_{ij}Q_{ij}P_i,\\
 \Pi&=\sum_{i,j}I_iJ_{ij}S_{ij}R_{ij}Q_{ij}P_i.
\end{align*}
Then $\delta T_A=1+\Pi$. If $z\in A$ is a boundary and every $D_{ij}$ has
zero differential, then $\Pi z=0$ and $d(T_Az)=z$.
\end{proposition}

\begin{proof}
The differential of the first summand contributes $1+\sum_iI_iP_i$.
The second contributes
$\sum_iI_iP_i+\sum_{i,j}I_iJ_{ij}Q_{ij}P_i$.
The third contributes
$\sum_{i,j}I_iJ_{ij}Q_{ij}P_i+\Pi$.
Cancellation gives the operator identity. Write $z=da$.
Since $R_{ij}Q_{ij}P_i$ is a chain map, its value on $z$ is
$d_{D_{ij}}(R_{ij}Q_{ij}P_i a)=0$. Hence $\Pi z=0$.
Finally $dz=0$ gives $dT_Az=(1+\Pi)z=z$.
\end{proof}

Apply this proposition to $z=sc_1$ and $z=sc_3$. The finite computation
says that the full cycles $c_1,c_3$ lie in $\ker H(s)$, so these full images
are boundaries. Individual half-foam summands need not be in that kernel.
The same $T_A$ works for both sources, and the construction asserts neither
$\Pi=0$ nor a contraction of the entire complex $A$.

For later use, the primitive on the augmented all-$L$ complex is
\begin{equation}\label{loc:augprimitive}
 \widehat x=T_X\widehat H I_Zc+
 I_X\bigl(L_Hc+(T_Asc,0)\bigr).
\end{equation}
Differentiation, before using the terminal vanishing, gives
\[
 d\widehat x=\widehat H I_Zc+I_{X,A}\Pi sc.
\]
Proposition~\ref{loc:primitive} removes the residual term. Thus
$d\widehat x=\widehat H I_Zc$. This is the primitive used in the normalized secondary operation of
the next section. Its construction adds no dots. Each expanded term contains
one of the comparison families described here, surrounded by fixed maps;
its capped topology is the subject of Proposition~\ref{geo:allterms}.

%% file: latex source/sections/operation.tex
\section{The secondary operation and its normalization}\label{op:section}

The definition of $h$ in Section~\ref{alg:section} is a diagram chase:
for a class $[c]\in\ker s$, choose a class $u\in\J(K_2)$ with
$r(u)=[c]$, apply $b$, and take its image in $\coker\gamma$. To use an
index calculation we need to express this procedure as a count on
specified cobordisms and one-parameter families. The primitive constructed
in the preceding section provides one part of this expression. The other
part is the chain homotopy used in the proof of the exact triangle.

There is a normalization to check. A chain homotopy between a composite
map and zero does not by itself ensure that the class it produces maps
back to $[c]$ under $r$. For the particular families in
\cite[Sections~6--8]{KM-tri}, this follows from the two-parameter
pentagon and the identification of one of its boundary operations with
the identity. We will spell out that argument and thereby identify our
geometric count with the map $h$ already defined.

In this section the geometric maps and homotopies are assumed to satisfy
the indicated boundary identities. Theorem~\ref{en:simultaneous-data}
constructs compatible auxiliary data for them. The algebra below states
precisely how those identities are used.

\subsection{Conventions and geometric reductions}
For complexes over $\F$, write $\delta U=dU+Ud$ for the differential on a
space of maps. All sums and formulas below are in characteristic two. We do
not impose an absolute integer grading on $\J$; the dimension of each
parametrized moduli space is supplied separately by its deformation index.

We use the exact triangle in which all three local webs are of
$L$-type, calling it the \emph{all-$L$ triangle} to distinguish it from
the triangles involving two $K$-type webs. Write its geometric complexes
and cobordism maps as
\[
 \widehat Z\xrightarrow{\widehat H}\widehat X
 \xrightarrow{\widehat F}\widehat Y
 \xrightarrow{\widehat G}\widehat Z.
\]
Choose the cyclic order so that the local reductions give
\[
 X=A\oplus B,\qquad Y=W\oplus B,\qquad Z=C.
\]
The hats distinguish the complexes before these local reductions.
The complexes without hats are the geometric Floer complexes on the
reduced webs; we have not replaced them by their homology. The triangle
expansion and collapse give maps $I_Z:C\to\widehat Z$ and
$P_Z:\widehat Z\to C$. Similarly, the two square resolutions give maps
$I_X,P_X,I_Y,P_Y$ between the other complexes and the displayed direct
sums. These are the geometric maps inducing the isomorphisms on homology
in \cite[Section~8]{KM-tri}. In the
notation of the split diagram in \cite[Section~8]{KM-tri}, the cyclic
relabelling is
\[
 K_2^{\mathrm{printed}}\mapsto K_0,\quad
 K_1^{\mathrm{printed}}\mapsto K_2,\quad
 K_0^{\mathrm{printed}}\mapsto K_1,\quad
 L_0^{\mathrm{printed}}\mapsto L_1.
\]
On homology, therefore, the three maps become $(s,0)^t$,
$\operatorname{diag}(a,1_B)$ and $(r,0)$, respectively. The crossing
conventions for the embedded foams are specified in
Section~\ref{geo:section}.

In particular, the comparison in \cite[Section~8]{KM-tri} gives
\begin{equation}\label{op:homology-comparison}
 H(P_ZI_Z)=1,\qquad H(I_YP_Y)=1,\qquad
 H(P_Z\widehat G I_Y)=(r,0).
\end{equation}
Using $H(I_YP_Y)=1$ in the last identity also gives
\begin{equation}\label{op:projection-comparison}
 H(P_Z\widehat G)=(r,0)H(P_Y).
\end{equation}
No chain-level equality between the transported map $\widehat G$ and
$(r,0)$ is required.

\subsection{A primitive on the unreduced complex}

We begin with a source cycle $c\in C$ for which $[sc]=0$. To carry out
the diagram chase on the all-$L$ triangle, we need a chain
$\widehat x\in\widehat X$ with
$d\widehat x=\widehat H I_Zc$. We obtain it by transporting the
primitive $T_Asc$ through the local reductions, keeping the comparison
homotopies explicitly.

Suppose, as in Section~\ref{loc:section}, that geometric homotopies
$T_X$ and $L_H$ have been chosen with
\begin{equation}\label{op:source-comparison}
 \delta T_X=1+I_XP_X,\qquad
 \delta L_H=P_X\widehat H I_Z+(s,0)^t.
\end{equation}
The first uses the square relation; the second has a theta local boundary
on its $A$ component and a handcuff local boundary on its $B$ component.
Their geometric construction is included in Section~\ref{loc:section}.
We use these equalities for the geometric chain maps themselves;
knowing only the corresponding identities on homology would not suffice
for the following formula.

Let $c$ be either of the full source cycles $c_1,c_3$ specified in
Section~\ref{alg:section}. The terminal reductions there and in
Section~\ref{loc:section} give
\begin{equation}\label{op:terminal}
 \delta T_A=1+\Pi,\qquad \Pi s c=0.
\end{equation}
In particular $y=T_As c$ satisfies $dy=s c$. Define
\begin{equation}\label{op:primitive}
 \widehat c=I_Zc,\qquad
 \widehat x=T_X\widehat H\widehat c+
 I_X\bigl(L_Hc+(T_As c,0)^t\bigr).
\end{equation}

\begin{lemma}\label{op:primitive-lemma}
Under \eqref{op:source-comparison} and \eqref{op:terminal},
$d\widehat x=\widehat H\widehat c$.
\end{lemma}
\begin{proof}
Since $c$ is a cycle and all $I,P,H,s$ maps in this calculation are chain
maps, differentiating \eqref{op:primitive} gives
\begin{align*}
 d\widehat x
 &=\widehat H\widehat c+I_XP_X\widehat H\widehat c
   +I_X\bigl(P_X\widehat H I_Zc+(s c,0)^t\bigr)
   +I_X\bigl(s c+\Pi s c,0\bigr)^t\\
 &=\widehat H\widehat c+I_X(\Pi s c,0)^t.
\end{align*}
The last term vanishes by \eqref{op:terminal}. Only its value on the full
source $c$ is used. It need not vanish on an individual half-foam summand.
\end{proof}

\subsection{Normalization by the pentagon}

In the proof of the all-$L$ exact triangle, the composite of two
successive foam cobordisms is equipped with a one-parameter family of
metrics. One end stretches along the intermediate web; the other
stretches along a local three-sphere. The associated map
$\widehat J:\widehat Z\to\widehat Y$ satisfies
$\delta\widehat J=\widehat F\widehat H$. For the next pair of
cobordisms in cyclic order there is a corresponding map $J_{GF}$ with
$\delta J_{GF}=\widehat G\widehat F$.

The two-parameter family over the pentagon compares these
nullhomotopies. Together with the calculation on its special face, it
gives a further chain homotopy $R$ satisfying
\begin{equation}\label{op:normalization}
 \delta R=\widehat G\widehat J+J_{GF}\widehat H+1_{\widehat Z}.
\end{equation}
Indeed, the pentagon boundary formula in
\cite[Section~6, equation~(12)]{KM-tri} has two ordinary composition
faces, two sphere faces and the $S^{2,1}$ face. The sphere terms vanish
by the stated connected-sum calculation, and Section~7 identifies the
special-face operation up to chain homotopy with the identity. Combining
that homotopy with the pentagon gives \eqref{op:normalization}.

\begin{proposition}[Normalized cycle formula]\label{op:formula}
Assume that the actual geometric families satisfy
\eqref{op:normalization}, that \eqref{op:homology-comparison} holds, and
that $\widehat x$ is as in Lemma~\ref{op:primitive-lemma}. Let $\ell$ be
an actual cap cocycle on $B$ whose homology functional annihilates
$\im\gamma$. Then
\begin{equation}\label{op:scalar}
 \ell h([c])=
 \widehat q\bigl(\widehat J\widehat c+\widehat F\widehat x\bigr),
 \qquad
 \widehat q=\ell b\operatorname{pr}_W P_Y.
\end{equation}
\end{proposition}
\begin{proof}
Set $\widehat w=\widehat J\widehat c+\widehat F\widehat x$.
The identity $\delta\widehat J=\widehat F\widehat H$ and
$d\widehat x=\widehat H\widehat c$ imply $d\widehat w=0$.
Applying the normalization identity \eqref{op:normalization} to this
cycle gives
\begin{equation}\label{op:actual-boundary}
 \widehat G\widehat w
 =\widehat c+d\bigl(R\widehat c+J_{GF}\widehat x\bigr).
\end{equation}
To check it, apply \eqref{op:normalization} to $\widehat c$, and apply
$\delta J_{GF}=\widehat G\widehat F$ to $\widehat x$; the two
$J_{GF}\widehat H\widehat c$ terms cancel.

Let $u$ be the $W$ component of $H(P_Y)[\widehat w]$. Applying $H(P_Z)$
to \eqref{op:actual-boundary} and using
\eqref{op:projection-comparison} yields $r(u)=[c]$.
By the definition of the secondary map,
$h([c])=b(u)\bmod\im\gamma$. Evaluating with $\ell$ proves
\eqref{op:scalar}. Its independence of the lift $u$ follows from
$ba=\gamma$ on homology, exactly as in the definition of $h$.
\end{proof}

\begin{remark}\label{op:no-arbitrary-homotopy}
The identity term in \eqref{op:normalization} is what ensures that the
class $u$ maps to $[c]$, rather than to its image under an unspecified
automorphism. Merely knowing that a cone comparison is a
quasi-isomorphism would leave this ambiguity. There is a related
ambiguity in choosing $\widehat J$: two solutions of
$\delta\widehat J=\widehat F\widehat H$ differ by a cycle in the
mapping complex, and its contribution to \eqref{op:scalar} need not
vanish. Finally, $\widehat x$ need not be a cycle. If we replace
$\widehat F$ by a chain-homotopic map when evaluating it on
$\widehat x$, we must include the correction from that homotopy.
Formula~\eqref{op:scalar} avoids these ambiguities by using the specified
normalized family and the original chain map $\widehat F$.
\end{remark}

\subsection{Which families enter the action estimate}
Substitution of \eqref{op:primitive} into \eqref{op:scalar} gives four
types of term:
\begin{equation}\label{op:four-types}
\begin{split}
 &\widehat q\widehat J I_Zc,\qquad
 \widehat q\widehat F T_X\widehat H I_Zc,\\
 &\widehat q\widehat F I_X L_Hc,\qquad
 \widehat q\widehat F I_X(T_As c,0)^t.
\end{split}
\end{equation}
Substitute into $T_A,T_X,L_H$ the expressions in
Section~\ref{loc:section}. Each resulting summand is a count on a
composition of fixed cobordisms with just one cobordism carrying a
one-parameter family. Attach the source filling and the cap specified
by $\ell$ to obtain the corresponding closed foam. The dots on these
fillings remain in place, and the construction introduces no new dots.
The two evaluations using $\ell_2$ have three dots in total. Each of
the two fixed cap summands of the evaluation using $\ell_1$ has two.
Although the latter summands can be counted separately within this
chosen expansion, only their sum defines a functional on
$\coker\gamma$.

The estimate in Section~\ref{en:section} will be applied to the
complete capped terms in \eqref{op:four-types}. It bounds how far the
perturbations can lower their topological action. The map $R$, the
interior of the pentagon, and the homotopy identifying the $S^{2,1}$
operation with the identity do not occur in these terms. They establish
the normalization, so they must be compatible with the counted families,
but they do not themselves need to satisfy this small bound on the action
error. Theorem~\ref{en:simultaneous-data} preserves this distinction.

We must make these choices in the right order. First fix the families
of metrics used in the published construction, including the local
sphere models, the allowed family on $S^{2,1}$, and their common
restrictions at the corners. Only then choose the additional
perturbations for the family $\widehat J$ that enters the count.
These perturbations are supported on collars of the ordinary external
ends, away from the isolated local pieces. The two faces corresponding
to ordinary composition therefore use the same maps at their common
corners, and their sphere limits agree with the local models already
chosen.

Theorem~\ref{en:simultaneous-data} extends the choices over the
remaining families while preserving these restrictions. The available
generic metrics are those of \cite[Proposition~7.1]{KM-tri}; we do not
assert such an extension for an arbitrary local model chosen in advance.
This order of choices keeps the normalization required in
Proposition~\ref{op:formula}.

%% file: latex source/sections/geometry.tex
\section{The index calculation for the closed foams}\label{geo:section}

The three scalar expressions in the preceding section are counts of
configurations on composites of foam cobordisms. A source foam closes
the incoming web and a cap closes the outgoing web. After identifying
the remaining marked ends, each composite determines a closed bifold.
We shall compute the topological term in its ASD index formula. The
answer, together with the number of dots and the one metric parameter,
will force any contributing configuration to have negative action.
Section~\ref{en:section} will exclude that possibility by an estimate
for small perturbations.

For this calculation, the choice of chain homotopy matters. A relation
between maps on homology does not specify the topology of a family
realizing that relation. We use the particular foam cobordisms and
families described in Proposition~\ref{loc:family-data}, keeping their
normal framings and the auxiliary four-manifolds introduced by excision.
The topological calculation can be made before choosing regular
perturbations; the compatible analytic choices are supplied later by
Theorem~\ref{en:simultaneous-data}.

\subsection{Conventions for normal numbers and gluing}

For a foam $\Sigma$ in an oriented four-manifold, write $\nu(\Sigma)$ for the
self-intersection number of \cite[Definition~2.5]{KM-web}, and let $\tau(\Sigma)$
be its number of tetrahedral points.  Thus $\nu$ is \emph{half} the relative
Euler number of the squared normal bundle of the normalized facets, with the
canonical seam section.  Put
\begin{equation}\label{geo:index}
 Q(\Sigma)=\chi(\Sigma)+\tfrac12\nu(\Sigma)-\tfrac12\tau(\Sigma),\qquad
 I_{\rm top}(X,\Sigma)=-\tfrac32\bigl(\chi(X)+\sigma(X)\bigr)+Q(\Sigma).
\end{equation}
The closed deformation index is $8\kappa+I_{\rm top}$ by
\cite[Proposition~2.6]{KM-web}.  Formula~\eqref{geo:index} is additive over
connected components.  In particular, no fixed value of $b_0(X)$ is implicit
when an auxiliary component is introduced.

For relative comparisons all boundary collars and their normal sections are
fixed.  Gluing foams along a web $K$ subtracts $\chi(K)$ from their summed
Euler characteristics.  The normal obstructions add when the prescribed
sections are identified; this condition is part of our gluing convention.
We write $\Delta(\chi,\nu,\tau)$ for the difference between two fillings of
the same collared boundary.  Such a notation is used only after an actual
relative geometric comparison has been specified.

\begin{lemma}[A hypersurface normal section]\label{geo:normalzero}
Suppose that a closed foam $\Sigma$ is contained in an oriented embedded
three-manifold $M$ in an oriented four-manifold, and that its seam and
vertex models are the standard models in $M$.  Then $\nu(\Sigma)=0$.
\end{lemma}
\begin{proof}
Let $F$ be a normalized facet and $N_F$ its ambient normal bundle.  The line
bundle $N_MF\subset N_F$ gives a nowhere-zero section of $N_F^{[2]}$: the
images of the two unit vectors in a fiber coincide in the squared bundle.
This construction does not require $F$ to be orientable.  At its boundary,
the three-plane used to define the canonical seam section is $TM$.  The
section just constructed consequently restricts to that canonical section.
It has zero relative Euler obstruction.  The same statement holds after
rounding the standard tetrahedral corners in $M$, and summing over the
normalized facets proves the claim.
\end{proof}

\subsection{A reference closed foam}

We begin with a simpler composite, using the standard planar maps $s$
and $\gamma$. Its index can be calculated directly from the reduction
foams in Section~\ref{alg:section}. We will then compare each composite
that occurs in the scalar formula with this reference foam. All the
comparisons are made relative to fixed boundary collars, so that the
normal numbers can be compared as well as the Euler characteristics.

Use the spherical embedding of the generalized Petersen graph $G(10,2)$,
with edges
\[
 \{i,i+1\},\quad \{i,10+i\},\quad\{10+i,10+(i+2)\},
 \qquad i\in\mathbb Z/10.
\]
The integer additions in the first and third families are taken modulo ten
within their respective sets of ten vertices.  Remove vertices $0,1$ and
their incident edges.  The remaining exterior has four ends in cyclic order
$(9,10,2,11)$.  The webs $K_0,K_1,L_1$ used for $A,B,C$ are obtained by
inserting, respectively,
\begin{align*}
 K_0:&\quad (9,10),(2,11),\\
 K_1:&\quad (9,11),(10,2),\\
 L_1:&\quad (20,21),(20,9),(20,11),(21,10),(21,2).
\end{align*}
These insertions use one common disk and the inherited spherical rotation
system.  In particular, the two adjacent matchings are not identified by
an unspecified permutation of their external ends.

Recall how the basis foams were constructed. Reduce a web by bigon,
triangle and square moves supported in faces of its planar diagram,
and finish by filling the resulting theta web. Each step is a standard
foam cobordism. The resulting foam, or its reflection with the direction
of the cobordism reversed, supplies a cap or a source respectively. A square branch
specifies one of its two adjacent pairings.  At each stage use the standard
untwisted local foam in the indicated face disk times an interval and the
product on its complement.  The triangle and square models are those of
\cite[Figures~10--13]{KM-web}.  The
complete reduction sequences, including intermediate vertex names and dot
positions, are in \texttt{support/geometry/movie\_manifest.txt}; the
accompanying rotation data fix their facial supports.

For example, the common undotted source underlying $C_{14},C_{19}$ reduces
by the successive faces
\[
 (2,12,10,21),\ (3,4,14),\ (5,6,16,21),\ (7,15,17),\
 (8,9,19,21),\ (11,20),
\]
followed by the theta on vertices $13,18$.  The three squares use the
pairings $(01)(23),(01)(23),(03)(12)$ in the displayed cyclic orders.
The cap underlying $B_{33}$ uses
\[
 (2,10,12),\ (9,11,19),\ (3,4,14,20),\ (5,6,16),\
 (7,8,18,22),\ (13,21),
\]
and then the theta on $15,17$; its two squares use $(03)(12)$.
The dot on $C_{14}$ is on terminal theta edge $1$, and that on $C_{19}$ is
on the selected bigon facet.  The two dots on $B_{33}$ lie on its selected
bigon facet and terminal theta edge $0$.

The \emph{reference closure}, denoted $\Sigma_{\rm raw}$, for a source $P$
and cap $R$ is
\begin{equation}\label{geo:rawclosure}
                  P\ ;\ s\ ;\ \gamma\ ;\ R.
\end{equation}
Here $s$ is the standard planar unzip, and $\gamma$ the standard planar
saddle between the adjacent matchings.  The literal composite $ba$ is not
used in this definition.

Figure~\ref{fig:reference-middle} shows the local slices of this planar
middle. The cap at its right end is read in the direction displayed in
Figures~\ref{fig:B-half-foams} and~\ref{fig:B33-half-foam}; a source at
its left end is read in the reverse direction, as in
Figure~\ref{fig:C-half-foams}. For the two summands in the test for
$\alpha$, the corresponding reference closures use $P=C_{14},C_{19}$
and $R=\operatorname{cap}(B_{33})$. This picture specifies the reference
foam whose topology is computed below. The cobordisms and metric families
defining $h$ require the subsequent relative comparisons; the picture
does not identify $h$ with the composite $\gamma s$.

\begin{figure}[htbp]
\centering
\input{figures/reference_middle}
\caption{The local slices of the planar middle in
$\Sigma_{\rm raw}=P\,;\,s\,;\,\gamma\,;\,R$.
The labels give the four attachment vertices in the common exterior.
The first cobordism unzips the edge joining vertices $20,21$; the
second is the ordinary saddle between the two adjacent matchings.}
\label{fig:reference-middle}
\end{figure}

\begin{proposition}[Index of the reference closure]\label{geo:raw}
Every source--cap pair used in the three scalar tests has a reference closure
with $Q=5/2$ and $\nu=0$.  Its framed closure has
$\chi(X)+\sigma(X)=0$.
\end{proposition}
\begin{proof}
Construct each facial move in $S^2\times I$, using disjoint time intervals
and the fixed product collars.  The induced child rotation is precisely
the rotation obtained by the prescribed local replacement.  Thus the
construction continues inductively through the reduction sequence.  Cap
its terminal theta by the standard three disks meeting along an interval
in a ball.  The source, the planar middle of \eqref{geo:rawclosure}, and
the cap consequently lie in $S^2\times I$ with a three-ball at each end,
an oriented $S^3$.  Lemma~\ref{geo:normalzero} gives $\nu=0$.  This argument
places the whole foam in one three-manifold; planarity of its individual
slices alone would not give the required normal section.

A local bigon or triangle reduction contributes zero to the Euler
characteristic of a half-foam relative to its outgoing web; a square
contributes $-1$.  Indeed the local foam has Euler characteristic $1$,
whereas the outgoing local web has characteristic $1,1,2$, respectively.
The half-theta has characteristic $1$.  A triangle contributes one
tetrahedral point, and the other moves contribute none.  Hence
\begin{equation}\label{geo:halfdata}
 \chi(P)=1-\#\{\text{squares in }P\},\qquad
 \tau(P)=\#\{\text{triangles in }P\}.
\end{equation}
The finite list reduces to the following table.  Branch numbers here are
zero-based; basis subscripts remain one-based.
\begin{center}
\begin{tabular}{c|c|r|r|r|r}
Web & branches & squares & triangles & $\chi$ & $\tau$\\\hline
$C$ & $0,1,4,5$ & 3&2&$-2$&2\\
$C$ & $2,3$ &2&4&$-1$&4\\
$B$ & $0$ &1&5&0&5\\
$B$ & $1,2$ &2&3&$-1$&3
\end{tabular}
\end{center}
One has $\chi(C)=-10$, $\chi(A)=\chi(B)=-9$.  The global $s$ and $\gamma$
foams each have characteristic $-10$.  Subtracting the three gluing webs
therefore gives
\[
 \chi(\Sigma_{\rm raw})=\chi(P)+\chi(R)+8,\qquad
 \tau(\Sigma_{\rm raw})=\tau(P)+\tau(R).
\]
Each $C$ row has $\chi-\tau/2=-3$, and each $B$ row has
$\chi-\tau/2=-5/2$.  Thus $Q=-3-5/2+8=5/2$ for all eighteen possible
branch pairs, including all the required pairs.

The underlying framed scalar is a cobordism from the empty Hopf object
to itself.  Joining its ordinary ends adds the time-circle handle to the
closed $S^4$ picture, giving $S^4\#(S^1\times S^3)$, with characteristic
and signature zero.  The marking Hopf annuli close to product tori; their
Euler and normal numbers are zero.  They do not change $Q$.
\end{proof}

The supporting calculation checks that each prescribed reduction takes
place in a face of the planar web obtained at that stage. This verifies
that the entire sequence can be realized as just described. The reason
that the normal number is zero is the geometric one in the proof: the
whole foam lies in an oriented three-manifold, and the resulting section
of the squared normal bundle extends the prescribed seam section.

\subsection{Comparing the augmented cobordisms}

The scalar formula uses cobordisms obtained from the all-$L$ triangle
by the inclusions and projections in the local reduction formulas.
We must compare these augmented cobordisms with the standard maps
used above. The crossing and the position of the added edge are part
of the comparison: they determine a normal number. We therefore
specify the change from the pictures in \cite{KM-tri} to our four
labelled boundary points before making the index calculation.

To compare the all-$L$ construction with the standard mixed triangle, fix
the printed introduction/Section~8 convention of \cite{KM-tri}.  Its four
ports are $NW,NE,SE,SW$; $K_0$ pairs horizontally, $K_1$ vertically, and
$K_2$ joins $NW$ to $SE$ over the other diagonal.  Identify these
ports with $(9,10,2,11)$ only after the following cyclic transport.
Set
\[
 p_{NW}=(-1,1,1),\quad p_{NE}=(1,1,-1),\quad
 p_{SE}=(1,-1,1),\quad p_{SW}=(-1,-1,-1).
\]
These are coordinates $(X,Y,Z)$ in oriented three-space, with $X$ to
the right, $Y$ upwards, and positive $Z$ towards the viewer. The
$NW$--$SE$ segment has depth $+1$, and the $NE$--$SW$ segment has
depth $-1$. Thus they realize the crossing in the published $K_2$.
The rotation
\[
 R_+(X,Y,Z)=(-Y,Z,-X),\qquad \rho=(NE\ SW\ SE),
\]
has determinant $+1$ and order three. It fixes $NW$ and acts on the
other vertices by $\rho$. Extend it over the local cobordisms by fixing
time. It transports the
printed $(K_2,K_1,K_0)$ to the actual $(K_0,K_2,K_1)$.  The printed top
augmentation edge travels to the left edge between ports $9,11$.
The printed bottom edge travels to the right edge between ports $2,10$.
Use tetrahedral representatives of the published local models.
We define the transported foams by applying $1\times R_+$ to these
actual embedded cobordisms, including their product collars,
augmentation strips and seam normal sections. Only afterwards do we
attach the fixed exterior. No symmetry of the exterior web is required.

This transport preserves four-dimensional orientation and the direction
of each cobordism. It therefore preserves signed relative normal numbers,
the positive models $\Psi_0,\Psi_2$, and the distinguished disk $D_+$ in
the Figure~9 comparison of \cite{KM-tri}. It also transports the metric
families without reversing their parameter directions. This construction
starts with the correct published crossing; it is not a reflection of
an undercrossing model. The different crossing in $L'_2$ in
Figure~\ref{fig:octahedron} should not be identified with that of $K_2$.

Write
\[
 Q_H=P_{X,A}\widehat H I_Z,\qquad
 Q_F=P_{Y,W}\widehat F I_{X,A}.
\]
These symbols in this subsection denote the actual composite foams.

\begin{proposition}[Three relative replacements]\label{geo:replacements}
For the standard embedded models with the transported collars just
specified, the following relative differences hold:
\begin{equation}\label{geo:shifts}
\begin{array}{c|rrr}
 \text{replacement}&\Delta\chi&\Delta\nu&\Delta\tau\\\hline
 ba-\gamma&-1&2&0\\
 Q_H-s&1&0&2\\
 Q_F-a&1&-1&1
\end{array}
\end{equation}
Each preserves $Q$.
\end{proposition}
\begin{proof}
The proof of \cite[Theorem~9.1]{KM-tri} identifies the literal $ba$ with
the saddle $\gamma$ summed in a facet with $\Psi_0$.  Since
$(\chi,\nu,\tau)(\Psi_0)=(1,2,0)$ and a facet sum subtracts two from
Euler characteristic, this gives the first row.

For $Q_H$, name the source vertices $20,21$ as above.  The triangle
inclusion expands $20$ to $(22,20,23)$, with the augmentation edge
$(22,23)$.  After $\widehat H$, the upper and lower square paths are
$9,22,24,10$ and $11,23,25,2$, with vertical edges $(22,23),(24,25)$.
The $A$ projection pairs $22$ with $24$, and $23$ with $25$.
The two tetrahedra are joined by the three seam paths through $20$,
through $22,24$, and through $23,25$.  The intervening facets are the
standard untwisted disks.  This is the collapsed-side triangle comparison
on a theta boundary: its two fillings have characteristics $2,1$ and
numbers of tetrahedra $2,0$.  Both lie in the same local three-dimensional
host, with the same collar framing, so their normal difference is zero.
This proves the second row.  This theta boundary must be distinguished
from the prism boundary for an inverse on the triangle side.

For the last row, use the embedded identity in the \emph{proof} of
\cite[Lemma~8.2]{KM-tri}, followed by its complete Figure~9 movie.
The middle band in that movie is the standard tetrahedral cobordism
summed with positive $\Psi_2$.  The surrounding square inclusion and
projection give
\begin{equation}\label{geo:embeddedidentity}
 Q_F\mathbin{\#}_{\rm tet}\Psi_2
       \cong a\mathbin{\#}_{\rm facet}\Psi.
\end{equation}
The source identifies the capping disk with $D_+$ of its
Proposition~4.7.  The identity therefore specifies both the foam and the
facet; equality of the resulting homology maps would not be sufficient.

From the definition $\Psi_n=\mathbb{RP}^2\cup D_1\cup\cdots\cup D_n$
in \cite[Section~4]{KM-tri}, one obtains
$\chi(\Psi_n)=1+n$, $\nu(\Psi_n)=2-n/2$, and
$\tau(\Psi_n)=n(n-1)/2$.  In particular positive $\Psi_2$ has tuple
$(3,1,1)$.  In a standard tetrahedral sum the two removed cones each
have characteristic $1$, and their common link $K_4$ has characteristic
$-2$.  The glued characteristic is therefore the sum minus four, and
the two tetrahedral points disappear.  The in-three-plane normal lines
on the removed facet sectors match under the specified cone-link gluing,
so $\nu$ adds.  Inserting $\Psi_2$ changes the tuple by $(-1,1,-1)$.
The source's description of $\Psi$ as
$\overline{\Psi}_2\#_{\rm tet}\Psi_2$ gives its tuple $(2,0,0)$, so a
facet sum with $\Psi$ changes none of the three numbers.
Solving \eqref{geo:embeddedidentity} now gives
$\Delta(Q_F-a)=(1,-1,1)$.  The normal sign is determined by this equation.
The external reflected cap is attached to both sides with the same collar;
it does not introduce a second reflection.  The final assertion follows
by substitution in \eqref{geo:index}.
\end{proof}

For the representative source and cap used to compute $\alpha$, the
reference foam has $(\chi,\nu,\tau)=(5,0,5)$.
The three replacements give successively
\[
 (5,0,5)\longmapsto(4,2,5)\longmapsto(5,2,7)
                 \longmapsto(6,1,8).
\]
There is a separate Euler check on the actual seven-piece augmented movie:
its pieces have characteristics $-2,-10,-11,-11,-10,-10,-1$, while the
six intermediate webs have characteristics $-10,-11,-11,-11,-9,-9$.
Thus $\chi=-55+61=6$; the tetrahedral counts sum to eight.  The augmented
foam need not lie in the three-sphere containing the reference foam.  Its normal number is supplied by
Proposition~\ref{geo:replacements}.

\subsection{Excision and the retained empty factors}

The construction in Section~\ref{loc:section} replaces a local foam
relation by a sum of one-parameter families on larger cobordisms.
We now check that the extra pieces introduced there do not change
$I_{\rm top}$ after the source and cap have been attached. By the
\emph{excess} of a piece we mean its contribution to the difference
between this closed index and the index of the corresponding original
cobordism. The comparison uses the punctures, framed arcs, product
spectator tubes and Hopf core specified in
Proposition~\ref{loc:family-data}. An arbitrary inverse of the excision
map on homology would not determine these data.

Keep the actual empty Hopf complex $U$ in the geometry, even when it is
suppressed from formulas for maps.  The reference comparison is with
$F_j\otimes1_U$.  Its closed $U$ product adds $S^1\times S^3$ with two
Hopf tori, and has zero ambient and singular contribution to
\eqref{geo:index}.

The standard four-ended Hopf core $W_H$ has relative handles of indices
$1,2,2,3$.  Its Kirby description gives
\[
 W_H\cong(I\times S^3)\#(I\times S^3)\#(S^2\times S^2),
 \qquad \chi(W_H)=\sigma(W_H)=0;
\]
see \cite[Section~4, Lemma~4.1 and Figures~6--8]{ISST}.  For completeness,
the zero normal contribution concerns the \emph{total} four annuli.
Label them $(i,\varepsilon)$ for $i=1,2$, $\varepsilon=+,-$.
The nonzero incoming linking entries pair equal $i$ and unequal
$\varepsilon$; the outgoing entries pair unequal $i$ and equal
$\varepsilon$.  Each entry is $+1$, and both ordered sums are four.
Their difference, the relative normal contribution, is zero.  The
reversed block has the same zero excess.  This uses the fixed boundary
framings, not merely the fact that the sheets are annuli.

A product spectator $K\times I$ has characteristic $\chi(K)$, which
must be retained.  If $P_j$ is a filling of $Q$ and $O$ its common
exterior, then for spectator $K$
\[
 \chi(L_j)=\chi(K)+\chi(P_j),\qquad
 \chi(\Psi_{\rm spectator})=\chi(K)+\chi(Q).
\]
Subtracting the intermediate web in either side of the naturality
comparison leaves $\chi(K)+\chi(P_j)$.  Attaching $O$ gives
\begin{equation}\label{geo:spectator}
           \chi(P_j)+\chi(O)-\chi(Q)=\chi(F_j).
\end{equation}
Thus the spectator has zero \emph{relative excess}.  The same product
collars identify the normal sections, and introduce no tetrahedra.

The local relative invariant punctures a four-ball away from the foam,
changing its ambient characteristic from one to zero.  The equivalent
boundary-connected insertion has a four-ball and a joining one-handle,
also with net ambient contribution zero.  No unpaired zero-handle is
lost in passing between these descriptions.

The inverse comparison uses the torus cut of
\cite[proof of Theorem~5.6, Figure~5]{KM-unknot}.  Its removed $T^3\times I$
and the two inserted $T^2\times D^2$ have characteristic and signature
zero and are disjoint from the foam.  The cuts are closed internal
three-manifolds, so ordinary signature additivity applies without a
corner correction.  Consequently composition comparison, either torus
stretching comparison, and product continuation have zero excess.
The matching-orbit identification of Section~\ref{loc:torus-geometry}
uses these same pieces with the same product bundle and cap framings.
It changes neither the topology nor the action of a matched
configuration; the torus-only reference factors are flat.
With the notation of the localization construction, every term
\[
 R_j,\quad ON_jV',\quad OL_jH_{\rm comp},\quad
 OL_jH_{\mathrm{cut},c},\quad OL_jH_{\mathrm{cut},p},\quad OL_jH_{\rm cont}
\]
has the same closed $I_{\rm top}$ as the corresponding capped $F_j$.
This is a calculation for sums of one-parameter families.  Two varying
families are never multiplied together.

\subsection{The index of every term in the scalar expressions}

It remains to combine these comparisons for the finite sum in
Proposition~\ref{op:formula}. There are two points to check: the
successive local reductions must preserve the topological term in the
closed index, and each term must still have just one family parameter.
The second point follows from the form of the sum: its homotopies are
added, and each composite contains only one varying factor.

\begin{proposition}[Index of the specified expansion]\label{geo:allterms}
For the localization families on the specified geometries, every
constituent of the capped three-scalar expression has
$\chi(X)+\sigma(X)=0$ and $Q=5/2$.  Each has one family parameter.  It
has three dots for $\alpha,\beta$ and two dots for either fixed cap
summand of $\chi$.
\end{proposition}
\begin{proof}
The two changes $ba-\gamma$ and $Q_F-a$ have sum $(0,1,1)$.
A previous triangle collapse followed by its reverse expansion adds
$(1,0,2)$; a square inclusion/projection branch has the same relative
triple as the square cylinder.  For a triangle-side inverse the local
boundary is $L_3$, of characteristic $-3$.  Its product filling has
$(\chi,\nu,\tau)=(0,0,0)$ and its collapse/expansion filling has
$(1,0,2)$.  In \eqref{geo:spectator}, one must subtract this prism
boundary, not a theta boundary.  The difference of the two resulting
closed triples is still $(1,0,2)$.

It follows that the change from the reference closure to any term in
the scalar expression is
\begin{equation}\label{geo:generalshift}
                  (\Delta\chi,\Delta\nu,\Delta\tau)=(n,1,2n+1),
\end{equation}
where the actual position of the local filling determines $n$:
\begin{center}
\begin{tabular}{l|c}
Constituent & $n$\\\hline
Main $\widehat J$, $T_X$, or $L_{H,B}$ &1\\
$L_{H,A}$, the $Q_H$ filling &1\\
$L_{H,A}$, the $s$ filling &0\\
A square term of $T_A$ &0\\
Triangle term at position $j$, product filling &$j-1$\\
Triangle term at position $j$, collapse/expansion filling &$j$
\end{tabular}
\end{center}
For the last two rows, $j-1$ counts the preceding paired triangle
collapses and expansions.  The channel lengths are $2,4,4,3$, so
$0\leq n\leq4$.  All terms in the local construction retain the value for
their chosen filling by the zero-excess calculation above.  Finally,
\[
 \Delta Q=n+\tfrac12-\tfrac12(2n+1)=0.
\]
Proposition~\ref{geo:raw} supplies the baseline.  Every homotopy is a
sum of one-parameter constituents, and all surrounding maps have zero
parameters.  The source has one dot, $B_{33}$ has two, and $B_2,B_7$
have one each; none of the constructions adds dots.
\end{proof}

The supporting term catalogue checks the sources and targets in every composite and assigns
\eqref{geo:generalshift} to each filling slot.  It verifies completeness
and arithmetic, but assumes the geometric identifications proved or
specified above.  Its entries do not constitute independent evidence for
an embedded isotopy or a normal framing.

There is a final distinction concerning closure.  A closed count equals
an algebraic trace only with the appropriate class dual to the glued
hypersurface included in the finite gauge subgroup;
\cite[Proposition~5.5 and its following remark]{KM-unknot} explains the
possible extra factor of two.  We do not use a trace-count equality.
Instead, a matched broken configuration provides bundle identifications
at its nondegenerate ends.  Splicing those data and closing the retained
empty factors gives closed bundle data to which the additive index
formula applies.  The spliced connection need not be anti-self-dual.
Finite gauge covers do not change its Chern--Weil action or local Fredholm
index; the Hopf restriction has zero stabilizer Lie algebra.

Thus, subject to the realization and regularity statements, a contribution
to a zero-dimensional, $k$-dotted, one-parameter constituent must satisfy
\begin{equation}\label{geo:requiredaction}
 0=8\kappa+\tfrac52-k+1,
 \qquad
 \kappa=\begin{cases}-1/16,&k=3,\\-3/16,&k=2.\end{cases}
\end{equation}
This is an index requirement on the specified contributions, not yet
an assertion that they vanish.  The uniform energy estimate is the
additional analytic input needed for that conclusion.

%% file: latex source/figures/reference_middle.tex
\input{figures/web_macros}
\begin{tikzpicture}[line width=.8pt,line cap=round,line join=round]
\foreach \x/\name in {0/L_1,4.4/K_0,8.8/K_1}{
  \begin{scope}[shift={(\x,0)}]
    \draw[black!35,dashed,line width=.45pt] (0,0) circle[radius=1.08];
    \node at (0,1.5) {$\name$};
    \node[font=\scriptsize,above left] at (-.76,.76) {$9$};
    \node[font=\scriptsize,above right] at (.76,.76) {$10$};
    \node[font=\scriptsize,below right] at (.76,-.76) {$2$};
    \node[font=\scriptsize,below left] at (-.76,-.76) {$11$};
    \draw (-.707107,.707107)--(-.763675,.763675)
      (.707107,.707107)--(.763675,.763675)
      (.707107,-.707107)--(.763675,-.763675)
      (-.707107,-.707107)--(-.763675,-.763675);
  \end{scope}}
\webLone
\node[font=\scriptsize,below] at (-.32,-.06) {$20$};
\node[font=\scriptsize,below] at (.32,-.06) {$21$};
\begin{scope}[shift={(4.4,0)}]\webKzero\end{scope}
\begin{scope}[shift={(8.8,0)}]\webKone\end{scope}
\draw[-{Latex[length=2mm]}] (1.42,0)--(2.98,0)
  node[midway,above=3pt] {$s$} node[midway,below=4pt,font=\footnotesize] {unzip};
\draw[-{Latex[length=2mm]}] (5.82,0)--(7.38,0)
  node[midway,above=3pt] {$\gamma$} node[midway,below=4pt,font=\footnotesize] {saddle};
\node[font=\small] at (4.4,-1.7) {The exterior $E$ is carried along by the product.};
\end{tikzpicture}

%% file: latex source/sections/energy.tex
\section{Perturbations and the action estimate}
\label{en:section}

An unperturbed anti-self-dual connection has nonnegative action. For a
perturbed equation the action may be negative, but its negative part can
be bounded in terms of the perturbation. We first prove a bound that is
uniform as the necks in our cobordisms become long. The important point
is to use the gradient-flow identity on a cylindrical region; estimating
the perturbation there by its four-dimensional $L^2$ norm alone would
introduce an unwanted factor of the neck length.

We must then choose perturbations that satisfy this bound and make all
the required moduli spaces regular. They must agree whenever two families
have a common boundary face, and they must preserve the chosen local
Floer complexes. The torus ends require the correlated marking data of
Section~\ref{loc:torus-geometry}. The construction of these simultaneous
choices occupies the rest of the section and is assembled in
Theorem~\ref{en:simultaneous-data}.

\subsection{A uniform estimate on stretched pieces}

We use the action normalization of \cite[Proposition~2.6]{KM-web}. On a compact
four-dimensional piece $Q$, with the orbifold integral and the corresponding
invariant inner product on $\mathfrak{so}(3)$, the Chern--Weil identity is
\begin{equation}
 \kappa_Q(A)=\frac{1}{32\pi^2}
       \bigl(\|F_A^-\|_{L^2(Q)}^2-\|F_A^+\|_{L^2(Q)}^2\bigr).
 \label{en:core-action}
\end{equation}
Consequently, a solution of $F_A^+=q(A)$ satisfies
\begin{equation}
 \kappa_Q(A)\geq-\frac{1}{32\pi^2}\|q(A)\|_{L^2(Q)}^2.
 \label{en:core-bound}
\end{equation}
The sign convention for $q$ is immaterial to this inequality.

Applying \eqref{en:core-bound} to an entire long cylinder would give an
unhelpful bound proportional to its length. The gradient structure gives a
better estimate. Normalize a lift $\mathcal C$ of the Chern--Simons functional
and the metric on configuration space so that its drop is the action on a
cylinder and its negative gradient equation is the unperturbed ASD equation.
A lift along a particular path suffices; no globally real-valued lift of
$\mathcal C$ is asserted. Perturbations $f_t$, in contrast, are globally defined
bounded gauge-invariant real-valued functions.

\begin{lemma}[Neck estimate]\label{en:neck}
Suppose $a(t)$ satisfies
\[
 \frac{d a}{dt}=-\operatorname{grad}(\mathcal C+f_t)(a(t)),
 \qquad t\in[t_-,t_+].
\]
Then
\begin{align}
 \kappa_{[t_-,t_+]}(a)
 &=\int_{t_-}^{t_+}\left\|\frac{da}{dt}\right\|^2dt
   +f_{t_+}(a(t_+))-f_{t_-}(a(t_-))
   -\int_{t_-}^{t_+}(\partial_t f_t)(a(t))\,dt,
 \label{en:neck-identity}\\
 \kappa_{[t_-,t_+]}(a)
 &\geq-\|f_{t_-}\|_\infty-\|f_{t_+}\|_\infty
          -\int_{t_-}^{t_+}\|\partial_t f_t\|_\infty\,dt.
 \label{en:neck-bound}
\end{align}
For a constant $f_t=f$, the last bound improves to $-\operatorname{osc}(f)$.
\end{lemma}
\begin{proof}
The chain rule gives
\[
 \frac{d}{dt}(\mathcal C(a(t))+f_t(a(t)))
 =-\left\|\frac{da}{dt}\right\|^2+(\partial_t f_t)(a(t)).
\]
Integration and the identification of the drop of $\mathcal C$ with the
Chern--Weil integral give \eqref{en:neck-identity}. Dropping the nonnegative
integral gives both inequalities. The calculation retains the chosen path
lift, including its action period. It makes no use of regularity or
nondegeneracy.
\end{proof}

Call a decomposition of a family into cylindrical regions and complementary
compact cores \emph{controlled} if its necks carry equations of this gradient
form and if there are constants $\eta,\epsilon\geq0$ such that
\begin{align}
 \sum_{\text{necks }j}\left(
   \|f_{j,t_-}\|_\infty+\|f_{j,t_+}\|_\infty
   +\int\|\partial_t f_{j,t}\|_\infty\,dt\right)&\leq\eta,
 \label{en:budget-neck}\\
 \sum_{\text{cores }Q}\|q_Q(A)\|_{L^2(Q)}^2&\leq\epsilon.
 \label{en:budget-core}
\end{align}
These bounds are required for every configuration in the relevant bundle
sectors and uniformly in the metric-family parameter, including arbitrary
neck lengths. The first expression may be replaced by its sharper telescoped
version when adjacent necks have the same end perturbation.

\begin{proposition}[Uniform action bound]\label{en:uniform-bound}
Every solution for controlled data satisfies
\begin{equation}
 \kappa_{\mathrm{total}}\geq
       -\eta-\frac{\epsilon}{32\pi^2}.
 \label{en:uniform-action}
\end{equation}
The same conclusion holds for endpoint-matched broken configurations if the
data on the matched ends agree and the displayed bounds apply to the
underlying finite collection of cobordism pieces.
\end{proposition}
\begin{proof}
The Chern--Weil integral is additive on the decomposition. Sum
\eqref{en:core-bound} over the cores and \eqref{en:neck-bound} over the necks.
For infinite ends, first truncate and then pass to the limit using convergence
to the prescribed critical points.

For a broken configuration the same argument applies to its pieces. At an
inserted Floer breaking, the endpoint values of $f$ in
\eqref{en:neck-identity} cancel, because the critical point and perturbation
are the same on the two sides. The nonnegative gradient energies add.
Thus subdividing a cylindrical trajectory into several levels does not
increase the perturbation error in the lower bound for action. This
cancellation is preferable to
assigning a separate oscillation bound to each level. The other compact
pieces and cutoff regions belong to the fixed finite construction and retain
their original bounds. This proves the assertion also for broken products.
\end{proof}

The required uniformity can be checked before making any regularity claim.
For example, put $f_t=\vartheta_t f$ on a neck, where $\vartheta_t$ is constant
on its long middle interval and has transitions in collars of fixed width.
Then
\[
 \int\|\partial_t f_t\|_\infty\,dt
 \leq\operatorname{TV}(\vartheta)\|f\|_\infty.
\]
The right-hand side does not depend on the length of the middle interval.
On a compact family of core metrics, a uniformly bounded holonomy
perturbation of size $O(\lambda)$ has squared $L^2$ norm $O(\lambda^2)$.
For finitely many such pieces, the total error in the action bound is therefore
$O(\lambda)+O(\lambda^2)$. This is an estimate on the admissible space of
perturbations. Scaling a particular regular perturbation need not preserve
regularity; regular data must be chosen inside the resulting small open
set.

\subsection{Transversality with the endpoint complexes fixed}
\label{en:collar-space}

The perfect local complexes of Section~\ref{lm:section} were obtained
by particular choices of perturbation. Those choices must remain fixed
on the infinite ends of each cobordism. There is nevertheless freedom
to perturb the equation on a finite cylindrical region inside the
cobordism. We use this freedom for transversality.

Fix a good endpoint functional $\mathcal C+f_\pi$, using the local and
terminal models of Proposition~\ref{lm:perfect} where required. This
fixes the critical points and the trajectory differential. On a finite
product subcollar $J\times Y$, add a time-dependent perturbation
of the form
\[
 h(t,a)=\sum_{i,j}c_{ij}\chi_i(t)f_j(a).
\]
Here $f_j$ are marked cylinder functions separating tangent vectors
of the configuration quotient, and the $\chi_i$ are dense among smooth
time bumps supported in $J$. We call $h$ a secondary perturbation,
to distinguish it from the perturbation already fixed on the end.
It is zero outside a finite cylindrical region. Within that region it
need not vanish near configurations that represent endpoint critical
points. Thus even a solution that is constant on this region can be
tested by all the cylinder-function directions, without changing the
Floer complex on the end.

Choose a weighted $\ell^1$ norm $\sum C_{ij}|c_{ij}|$, with weights
dominating the tame cylinder-function estimates and the time derivatives.
As in the usual diagonal construction of the perturbation space, the
weights can control every prescribed derivative order. In particular the
norm controls
\begin{equation}\label{en:collar-norm}
 \sup_t\|h_t\|_\infty+
 \int_J\|\partial_t h_t\|_\infty\,dt+
 \sup_{t,a}\|\operatorname{grad}h_t(a)\|_\infty.
\end{equation}
Every individual time bump times a cylinder function belongs to this
separable Banach space. Multiplying by parameter bumps gives the relative
family version. The marked cylinder functions are those of
\cite[Section 3.2]{KM-web}; their analytic estimates have the bounded-operator
form of \cite[Propositions 3.7 and 3.15]{KM-yaft}.

\begin{proposition}[Ordinary collar surjectivity]\label{en:collar}
Let $X$ be a completed bifold cobordism with fixed nondegenerate
asymptotic data. Suppose:
\begin{enumerate}
\item every connected component has an ordinary strongly marked end
      with a finite product subcollar admitting the secondaries above;
\item every nonlocal equation perturbation is a time-dependent gradient
      perturbation on a product cylindrical region; the complementary
      cores are unperturbed;
\item each finite gauge quotient used on a component has zero restriction
      in the marking quotient at its chosen ordinary end.
\end{enumerate}
Then the universal connection-and-secondary linearization is surjective
at every solution. The assertion holds with the endpoint complexes fixed,
in arbitrarily small open balls of secondary perturbations, and at
interior parameter points using variations vanishing on previously fixed
parameter-boundary collars.
\end{proposition}

\begin{proof}
Write the equation as $F_A^++q(A)=0$ and its linearization as
$L_A=d_A^++Dq_A$. On the usual unweighted Sobolev completions the
nondegenerate ends make the gauge-fixed operator
$D_A=(d_A^*,L_A)$ Fredholm. Let $(\phi,\eta)$ annihilate both its range
and every secondary direction. Thus
\[
 d_A\phi+L_A^*\eta=0.
\]
Gauge covariance at a solution gives $L_A d_A=0$. Testing against
compactly supported $d_A\xi$ yields $\Delta_A\phi=0$. Cutoff integration
by parts on the cylindrical ends gives $d_A\phi=0$. A nonzero parallel
section cannot be $L^2$ on an infinite end. Hence $\phi=0$, and the
remaining equation is
\begin{equation}\label{en:adjoint}
 L_A^*\eta=0.
\end{equation}

In temporal gauge on the control collar, write
$\eta=dt\wedge\zeta+*_Y\zeta$. The perturbation has no dependence on the
temporal component of $A$. The temporal component of
\eqref{en:adjoint} therefore says $d_a^*\zeta=0$. Orthogonality to the
variation $\chi_i(t)f_j(a)$ says
\[
 \int_J\chi_i(t)\,df_j|_{a(t)}[\zeta(t)]\,dt=0.
\]
Time localization implies that every $df_j$ annihilates $\zeta(t)$
at each $t$. Since $\zeta$ is horizontal and marked cylinder functions
separate tangent vectors, $\zeta=0$ on the entire subcollar.

On an unperturbed core, elliptic unique continuation propagates this
vanishing. On a nonlocal product collar use Lemma~\ref{en:temporal-uc} below,
rather than local unique continuation for a nonlocal equation. Alternating
these two arguments reaches the entire connected regular part of $X$;
orbifold smoothness extends the conclusion across its singular set.
Thus $\eta=0$ everywhere. The connection operator is Fredholm, so adding
the secondary directions to its range gives a closed subspace of finite
codimension. Its annihilator is zero, which proves surjectivity.

At an interior parameter point, multiply the secondary variation by a
parameter bump equal to one there and zero on the fixed boundary collars.
This proves the relative interior assertion.

The quotient restriction in the statement means restriction is zero in
the \emph{marked gauge quotient}, not merely that the quotient preserves
the endpoint critical set. All control-collar cylinder functions are
therefore already invariant. There is no averaging loss of directions.
If a quotient element fixes a connection class, its representative,
after composition with an allowed gauge transformation, is parallel.
At the strong end it is a marked automorphism and hence the identity;
parallel uniqueness gives the identity on the component. The effective
finite quotient acts freely, and the upstairs surjectivity descends.
\end{proof}

\begin{lemma}[Temporal continuation across a nonlocal collar]\label{en:temporal-uc}
Suppose a smooth Hilbert-space-valued section satisfies
$u'=B(t)u$, where $B(t)$ is self-adjoint on a common first-order
Sobolev domain and $B'(t)$ is bounded on $L^2$ on compact time intervals.
If $u$ vanishes on a nonempty time interval, it vanishes throughout
the connected interval of definition.
\end{lemma}

\begin{proof}
Where $h(t)=\|u(t)\|^2>0$, differentiation gives
\[
 h'=2\langle Bu,u\rangle,\qquad
 h''=2\langle B'u,u\rangle+4\|Bu\|^2,
\]
and consequently
\[
 (\log h)''\geq-2\|B'\|.
\]
If $\|B'\|\leq C$, the function $\log h+Ct^2$ is convex.
Its supporting tangent line at an interior point is a finite lower
bound at a finite endpoint. Thus $h$ cannot tend to zero at such an
endpoint of a positivity interval. This proves the assertion in
both time directions.
\end{proof}

For the adjoint equation above, put $u=(0,\zeta)$ in
$\Omega^0(Y;\operatorname{ad}E)\oplus\Omega^1(Y;\operatorname{ad}E)$.
The temporal constraint and spatial equation give such an evolution,
with extended Hessian, up to the fixed sign convention,
\[
 B(t)=
 \begin{pmatrix}
 0&d_a^*\\
 d_a&*_Yd_a+\operatorname{Hess}_a f_t
 \end{pmatrix}.
\]
The product metric is independent of physical time. Differentiating
$d_a$ contributes multiplication by $a'(t)$; differentiating the
perturbation Hessian gives a bounded $L^2$ operator, smoothly in $t$.
This verifies the hypotheses of the lemma. In particular, the proof
does not apply local unique continuation across a spatially nonlocal
holonomy term.

\subsubsection{Relative regularity and ideal configurations}

Sard--Smale gives regular secondary perturbations inside any sufficiently
small open ball of the permitted perturbation space. This is how we
obtain smallness and regularity at the same time; scaling a perturbation
after making it regular would not justify the assertion. The condition
that the endpoint differential vanish imposes no additional restriction
on these perturbations supported in finite collars. A uniform spectral
gap as the endpoint perturbation tends
to zero is also unnecessary: choose the endpoint perturbation first,
then use its fixed positive gap.

Relative boundary regularity still comes from the actual gluing theorem.
Surjectivity in a parameter interior cannot identify a torus-cut face
or prescribe its gauge quotient. These are addressed separately below.
All nonlocal perturbations can be kept on product collars, including
the collars inherited at a glued face. The compact cores can carry
the unperturbed ASD equation.

The freeness argument also applies to an ideal background retaining
the ordinary strong end. A sufficiently small neighborhood of that
background is disjoint from its nontrivial finite translates. Therefore
the quotient does not identify different branches over that same ideal
background. The four local tetrahedral bubble branches of
\cite[Proposition~2.9 and Section~3.4]{KM-web} retain their even multiplicity. This argument is local to an
open piece with a strong end; it asserts nothing about a closed quotient
without such an end.

\subsection{Compactification and gluing at the torus ends}
\label{en:torus-ends}

In the excision comparison, stretching the internal torus separates
an exterior cobordism from a cylinder or from two copies of
$T^2\times D^2$. We need to know that only the flat connections on
these torus pieces can occur at the ends of the zero- and
one-dimensional moduli spaces. We must also check the gluing
multiplicity, retaining the two boundary lifts together as in
Section~\ref{loc:torus-geometry}.

Keep the torus necks and caps unperturbed. Choose the secondary
perturbations on finite collars at the ordinary ends of the exterior,
and put all dots on the exterior factors. Proposition~\ref{en:collar}
then makes the exterior regular in every relevant relative bundle
class, with data invariant under the finite action used in
Lemma~\ref{loc:matching-orbit}. The next lemma provides the index gap
that excludes nonflat torus pieces.

\begin{lemma}[Flat cap inverse and index gap]\label{en:torus-gap}
Choose the cap metric as a flat $T^2$ times a disk completed with a
cylindrical end, with the product flat bundle fixed in Section~\ref{loc:torus-geometry}.
Its flat ASD deformation operator is invertible and has index zero.
Every nonflat finite-energy unperturbed ASD cap has index at least four.
Every nonconstant unperturbed ASD torus level has parameterized index
at least four.
\end{lemma}

\begin{proof}
Each of the three real characters in the adjoint local system is
nontrivial on a circle of $T^2$. The twisted torus Laplacian therefore
has a positive lower bound in every form degree. The product Laplacian
on the completed cap retains that bound. At a flat connection the
scaled ASD operator
\[
 D=d_A^*\oplus\sqrt2\,d_A^+
\]
has $D^*D$ equal to the twisted Hodge Laplacian on one-forms and $DD^*$
equal to its counterpart on zero-forms and self-dual two-forms.
The spectral bound gives a bounded inverse. This proves both kernel
and cokernel vanish, not just the vanishing of ordinary cohomology.
The same reasoning applies to the flat cylinder.

For the finite stabilizer, the three nonidentity elements of the
$V_4$ centralizer have lift obstructions $dx$, $dy$, and $dx+dy$.
They are excluded by the determinant-one marking, including its
extension by the angular class $ds$ alone. The latter exchanges
the two lifts and does not stabilize either. Thus no discrete
stabilizer factor has been concealed in the acyclicity statement.

Compare a cap solution with the oppositely oriented flat reference.
The double has underlying manifold $T^2\times S^2$. Writing $x,y$ for
its two degree-two generators, its bundle has
$w_2=x+\varepsilon y$, where $\varepsilon\in\{0,1\}$ records the
possible boundary lift. The Pontryagin square evaluates to
$2\varepsilon\bmod4$, so the relative action belongs to
$\tfrac12\mathbb Z$. The boundary adjoint operators of the two lifts
are conjugate; their spectral corrections agree. Relative to the
index-zero flat cap, the index is $8\kappa$.
Unperturbed ASD gives $\kappa\geq0$, with equality only for a flat
connection. Thus a nonflat cap has $\kappa\geq\tfrac12$ and index
at least four.

For a cylinder level, the corresponding mapping-torus comparison
is on $T^4$. The fixed $T^2$ class plus a class
$\lambda\smile[dt]$ again has even Pontryagin square, giving
half-integral action. Its relative index is $8\kappa$, with equal
adjoint spectral corrections at the two ends. A nonconstant ASD
level has positive action, proving the same bound. Equivalently,
the angular lift exchange has spectral-flow shift four.
\end{proof}

\begin{proposition}[Torus compactification and gluing]\label{en:torus-gluing}
For the composite and product torus-stretching families of
Section~\ref{loc:torus-geometry}, the torus ends of the zero- and one-dimensional
cut-down moduli spaces consist exactly of the regular matching
exterior configurations glued to the flat cylinder or to the two flat
caps. Both ends count $Q_{\mathfrak a}$ with multiplicity one. The assertion is
relative to the fixed ordinary boundary data and is compatible with
ordinary Floer breaking.
\end{proposition}

\begin{proof}
First exclude extra torus pieces. Fredholm indices add across the
acyclic torus ends. All cut-down constraints are on the exterior
$Z_{\mathrm{cut}}$. Let $D\leq1$ be the total cut-down family dimension,
let $r\geq1$ be the codimension of the parameter face, and let $p_\partial$
be its dimension. If $m$ is the cut-down degree, $j_h$ the cap indices
and $d_\ell$ the parameterized indices of genuine torus levels, the
exterior family has expected dimension
\begin{equation}\label{en:exterior-index}
 e_{\mathrm{ext}}=d_{Z_{\mathrm{cut}}}+p_\partial-m
 =D-r-\sum_h j_h-\sum_\ell d_\ell.
\end{equation}
There is no continuous torus matching space to subtract. A constant
flat cylinder is matching data and has no translation dimension to
subtract; a genuine nonconstant level contributes its parameterized
index in this formula. Any nonflat cap or nonconstant torus level
would make $e_{\mathrm{ext}}$ negative. The corresponding exterior moduli
space is empty by its independently achieved regularity. For a disconnected
exterior this means regularity of the
joint family, using independent collar directions on its components
and counting a shared parameter only once. At a torus breaking without
a parameter degeneration the same argument uses $r=0$. Additional
ordinary breakings only reduce the dimension available.
Smooth bubbles on the torus-only pieces also
force a negative-index exterior. No regularity assertion for
high-index unperturbed cap or torus moduli is needed here.

For a surviving flat broken configuration, the torus Hessian is
invertible with a fixed spectral gap. The exterior solution has
exponentially decaying tails. Choose a bounded right inverse to the
regular exterior operator on the complement of its finite-dimensional
kernel, including the linearized dot constraints. The flat local
piece has the inverse in Lemma~\ref{en:torus-gap}.

Splice the solutions and their inverses along necks of length $R$.
The equation error decays exponentially. The linear parametrix error
is the sum of exponentially small tail errors and cutoff commutators.
Allowing the \emph{parametrix} cutoff transitions to grow with $R$
makes the latter $O(R^{-1})$. These cutoffs are used only in solving
the linear equation; they do not lengthen any physical secondary
perturbation support. The absence of a torus zero mode prevents a
new small cokernel mode: a normalized approximate cokernel section
would limit either to a cokernel section on an exterior or cap, or
escape down the neck, where the spectral gap excludes it. Thus the
right-inverse estimate is uniform after the exterior kernel is split
off. For large $R$ the parametrix error has norm
less than one. A Neumann series gives a right inverse, and the
quadratic remainder estimate gives the unique nearby solution
modulo gauge by contraction mapping. The exterior kernel and the
neck length are the chart parameters.

These estimates are uniform on compact subsets of the regular broken
stratum. Uhlenbeck compactness and exponential convergence give the
converse: a sequence tending to the torus end approaches one of these
flat broken configurations, since the index argument has excluded
other torus or cap factors. Hence the gluing charts describe the full
end under consideration.

For the product family, there are two cap boundaries but only one
chosen stretching parameter. First allow independent lengths
$(R_1,R_2)$. Acyclic gluing gives the local chart
\[
 \mathcal M_{\mathrm{ext}}\times[R_0,\infty)^2,
\]
with submersive projection to the lengths. Restricting to
$R_1=R_2$ gives the required chart
$\mathcal M_{\mathrm{ext}}\times[R_0,\infty)$.
Thus this joint degeneration has codimension one, not two; the
diagonal restriction loses no regularity.

Construct the charts before the extra finite quotient. The matching
orbits on the composite are
$(\mathcal X_{00}\sqcup\mathcal X_{11})/G$, and the product selects
$\mathcal X_{00}/G_0$. Lemma~\ref{loc:matching-orbit} identifies these charts
and their counts once each. The tree and forest incidence graphs
there account for all central-lift multiplicities.

At an ordinary breaking use the fixed good ordinary endpoint data.
Splicing in disjoint cylindrical regions gives the ordinary gluing
parameters together with these torus parameters. In the dimensions
at issue an additional independent degeneration at a torus end has
codimension at least two and gives no new endpoint. This refers to
an additional breaking, not to the two prescribed cap lengths sharing
one parameter. Exterior tetrahedral bubbling retains the ordinary
four-branch local model and its even count, by the free-quotient
argument following Proposition~\ref{en:collar}.
\end{proof}

The underlying elliptic slice, Uhlenbeck compactness and cylindrical-end
nonlinear estimates are those of the bifold construction in
\cite[Section~3.4]{KM-web} and the broken-metric family framework in
\cite[Section~3.9]{KM-unknot}. The arguments above verify the additional
restricted perturbation directions, torus-only inverses, index gap,
diagonal length restriction and finite multiplicities needed for these
particular families.

\subsection{Compatible choices with a uniform action bound}
\label{en:choices}

We have established transversality for the permitted perturbations and
described gluing at the torus ends. We now choose the data for all the
cobordisms and families in Section~\ref{loc:section} at once. The
choices are made in an order that fixes each boundary face before the
interior of a family is treated. Their smallness will give a uniform
lower bound for the action of every configuration counted in the
three scalar expressions.

\subsubsection{Choose the local models in the normalization first}

Begin with the families of metrics used in the all-$L$ exact-triangle
argument of \cite{KM-tri}. These include the local sphere models and
the permitted metric choices on the special face. Take their
restrictions for the metrics on the ordinary all-$L$ cobordisms.
Thus we choose the map metrics as part of this family, rather than
prescribing them in advance and seeking an extension.

Fix the complete local $S^{2,1}$ and sphere models at this stage,
including their allowed generic metric families and their common
corner data. Subsequently, the secondary perturbations for the
counted all-$L$ operations will be supported on collars at ordinary
external ends, outside these local pieces. The local models can
therefore be used with the metric freedom allowed in the published
argument; no additional relative metric assertion for the special
face is required.

For clarity, the compactified pentagon has successive boundary faces
\[
 Y_2,\quad S_1,\quad S^{2,1},\quad S_2,\quad Y_1.
\]
These are the disjoint-cut adjacencies, not the cyclic intersection order
of the five hypersurfaces. The special face is adjacent to the two sphere
faces. The construction and permitted local metric freedom are those of
\cite[Sections 6--7]{KM-tri}. The two-parameter families used to prove the normalization do not
occur in the scalar expressions. We need not impose the smallness
bound for action on these auxiliary families, although their data
must agree with the selected data on the counted boundary faces.

Choose each remaining collared geometry before its equation perturbations.
A compact initial path from a prescribed metric to a neck-adapted metric
can be included before stretching. It is still a one-parameter family
on the same cobordism and changes neither its topological index nor
the number of parameters.

\subsubsection{A finite order of choices}

The order below is useful because it leaves no equation requiring a choice
to be invariant under its own subsequent compositions.
\begin{enumerate}
\item Choose the common endpoint data once for each labelled marked end.
      For a perfect local or terminal complex, choose the small model
      perturbation, then a good additional perturbation vanishing near
      its nondegenerate critical set.
\item Choose the ordinary maps, source and cap fillings, $p_j,O,L_j,F_j$,
      the excision maps, and the reduction maps. Repeated labels mean
      identical data.
\item Choose the common cut-open exterior with its correlated torus
      data, and finite reference composite and product cores.
\item Choose the interval families relative to their already chosen
      faces: composition, spectator translation, the two torus
      stretchings, product continuation, and the all-$L$ $J$ families.
\item Complete the all-$L$ normalization relative to its selected
      faces, within the families of metrics in the published construction.
\end{enumerate}
No interval interior is prescribed as another interval's endpoint.
The localization construction uses an algebraic sum and composition of
these homotopies. It does not assert that they are faces of a further
unconstructed higher-dimensional family.

The local relation needs no further choice constraint. If
$p_j:U\longrightarrow D$ are the relative maps into an actual perfect
local complex, then $d_U=d_D=0$. The homology relation
$\sum_j[p_j]=0$ implies the literal chain relation $\sum_jp_j=0$.
Interior changes of a filling map are chain homotopies and hence change
none of its entries with these endpoints. This is why the $p_j$ can be
made regular and small independently.

For relative extension, use collared identifications to view the permitted
perturbations as sections of the fixed Banach spaces. Pull back face data
over parameter collars and extend with a partition of unity in parameter
space. A parameter derivative is not a physical time derivative in the
energy identity. Finitely many extension charts have a finite total norm
loss. Choose successive generic corrections in smaller open balls,
vanishing on already fixed parameter collars. Proposition~\ref{en:collar}
supplies interior surjectivity; ordinary marked gluing and
Proposition~\ref{en:torus-gluing} supply regularity at the fixed
collars. The conditions for all relative bundle classes and endpoint
labels form a countable collection, so their residual regularity sets
can be intersected inside each small open ball.

Dot sections are chosen once on the ordinary factors and pulled back on
matched faces. Their relative extensions can be made transverse separately.
They change no equation perturbation and incur no action cost. Their
associated line bundles and the boundary identifications must be retained;
in this construction the dots lie on the ordinary source and cap pieces,
where the ordinary marking is fixed.

\subsubsection{The estimate on a whole capped constituent}

Apply the exact neck identity \eqref{en:neck-identity} and the core
bound \eqref{en:core-bound}. Fixed-width physical cutoffs give the
length-independent total-variation bound above. Translating such a
transition or lengthening the constant middle of a neck has the same
bound. The cap and torus equations remain exactly unperturbed.

Let $\rho$ bound the endpoint and secondary norms after the finite
extension losses. There are constants $C_1,C_2$, fixed by the chosen geometric
families and cutoff functions, so that each basic counted piece has a cylindrical
contribution to the action error at most $C_1\rho$ and a squared perturbation norm on the compact core
of at most $C_2\rho^2$. These are bounds on the whole configuration space in all
relevant sectors, not estimates for a selected solution.

Let $L$ bound the number of basic factors in a capped constituent.
The list of composites specified in Appendix~\ref{app:computation}
contains at most $18$ operators in any one term;
adding source and cap permits $L=20$, with fixed component multiplicities
absorbed in the constants. Thus every constituent satisfies
\begin{equation}\label{en:total-budget}
 \eta+\frac{\epsilon}{32\pi^2}
 \leq L C_1\rho+\frac{L C_2\rho^2}{32\pi^2}.
\end{equation}
For a prescribed $\delta>0$, choose $\rho$ so both summands are less than
$\delta/4$, leaving room for subsequent relative choices. Regularity is
obtained inside that open set. No lower bound on perturbation size is
imposed by the surjectivity argument.

At a Floer breaking, the two appearances of the same endpoint value of
$f$ in \eqref{en:neck-identity} cancel. Arbitrarily many trajectory levels therefore
do not create arbitrarily many oscillation penalties. The same applies at
ordinary matched ends of a composed word. There remain only the finitely
many prescribed transition regions and compact cores. The bound persists
on the broken faces.

The gluing threshold may grow as $\rho$ decreases and the local spectral
gaps shrink. Choose $\rho$ and the endpoint
data first; use their gluing threshold afterward. All the extra length is
assigned to gradient cylinders, where \eqref{en:neck-identity} is independent of
length, rather than to a volume estimate for an uncontrolled perturbation.

\begin{proposition}[Coherent regular data with quantitative control]\label{en:coherence}\label{en:relative-choice}
For the collared family geometries of Section~\ref{loc:section}, with the
ordinary marked gluing and the torus identifications proved above, the
fixed perfect endpoint complexes, ordinary regularity and agreement on
common faces can be imposed simultaneously with an arbitrarily small
uniform perturbation error in the action bound.
\end{proposition}

\begin{proof}
Use the finite order above, relative affine extension, and residual
regular choices in the open balls supplied by
Proposition~\ref{en:collar}. Use the flat models of Lemma~\ref{en:torus-gap}
on the isolated torus-only pieces and the published sphere and $S^{2,1}$ models on the
normalization faces. Formula \eqref{en:total-budget} applies to every word;
the endpoint cancellation proves the assertion on broken faces.
The local chain relations persist because their endpoints are perfect.
The auxiliary families proving normalization are completed relative to
the already chosen faces. They do not occur in the scalar expressions
and do not require this action bound.
\end{proof}

\subsection{Simultaneous geometric realization}

\begin{theorem}[Simultaneous geometric data]\label{en:simultaneous-data}
Use the actual local and terminal models of Proposition~\ref{lm:perfect},
the local fillings and framed arcs of Section~\ref{loc:section}, and the
product Hopf-core bundle and correlated torus boundary of
Section~\ref{loc:torus-geometry}. Choose the all-$L$ families of metrics and
their local sphere and $S^{2,1}$ models before the equation perturbations,
as above. Then for every $\delta>0$ the finite system of operations in
the three scalar expressions admits shared choices with the following
properties.
\begin{enumerate}
\item The local and terminal complexes are the asserted actual perfect
      models, with good ordinary endpoint perturbations. Every occurrence
      of a labelled marked end uses the same complex and perturbation.
\item The composition, spectator-naturality and inverse-excision families
      have regular zero- and one-dimensional cut-down moduli spaces,
      with common data on their faces. Their compactifications give
      precisely the identities \eqref{loc:composition},
      \eqref{loc:naturality} and \eqref{loc:foura}--\eqref{loc:fourd},
      with the common matching term $Q_{\mathfrak a}$.
      Ordinary Floer breakings are included, and tetrahedral bubble
      ends have even multiplicity over $\F$.
\item Every complete capped constituent of a scalar expression,
      including its ordinary source, cap and cobordism factors, has
      controlled data with
      $\eta+\epsilon/(32\pi^2)<\delta$.
      The bound is uniform through its stretched and broken faces.
\item The selected geometric all-$L$ operation extends to the
      normalization construction with its counted boundary data fixed.
      The auxiliary normalization families that do not occur in those
      expressions are not required to satisfy this action bound.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose the common endpoint data after the collared families of metrics.
For the local and terminal ends, Proposition~\ref{lm:perfect} supplies
arbitrarily small perfect models. The additional good endpoint
perturbations may vanish near the nondegenerate critical set, by
\cite[Section~3.2]{KM-web}, so those generators are retained.

The explicit core and restriction calculations in
Section~\ref{loc:torus-geometry} fix the partial marking, bundle
sector and finite quotient. The local filling transitions and their
framed arcs remain in product spectator regions. The product
Hopf-tube markings on the ordinary factors are proper at the relevant
ends. Thus the geometric composition and translation families have
exactly the stated marked limiting pieces. This uses the underlying
constructions, rather than assuming the analytic family statement of
Proposition~\ref{loc:family-data}.

Every ordinary component and every torus-cut exterior component
retains an ordinary strong end. The additional marking quotients
restrict trivially there. Choose all nonlocal secondaries on product
collars, leaving the complementary cores unperturbed.
Proposition~\ref{en:collar} gives universal surjectivity in these
permitted spaces, including the relative parameter interiors.
The finite quotient loses neither collar directions nor the four
local tetrahedral branches at an ideal background.

For ordinary separating compositions and spectator translations,
use the ordinary marked family compactification with the proper
factors just described. For the torus faces,
Proposition~\ref{en:torus-gluing} gives the flat gluing charts and
excludes additional torus-only pieces. Lemma~\ref{loc:matching-orbit}
identifies the two surviving terms once each as $Q_{\mathfrak a}$.
Their sum with ordinary composition and continuation gives the
geometric inverse homotopy. These are statements about actual
regular parameter ends; no homology excision isomorphism is being
substituted for them.

Now follow the finite order of choices above. Boundary values agree
because the same labelled factors and the same cut exterior were
chosen first. Pull those values over parameter collars and extend
relatively. Sard--Smale in the small open balls gives interior
regularity; the ordinary and torus gluing charts give regularity near
already fixed faces. Extend the dot sections compatibly and make
them transverse separately. Proposition~\ref{en:coherence} and
\eqref{en:total-budget} give the prescribed bound on every capped
constituent and its broken limits. In the perfect local complexes,
the relative homology relations are literal chain relations throughout
these choices.

For normalization, the complete local sphere and $S^{2,1}$ models,
including their permitted generic metric family and corner data,
were fixed before choosing the secondary perturbations in the families
that define the counted $J$ operations. These perturbations lie on
external ordinary collars, outside the local pieces. Their sphere
endpoints consequently agree with the fixed local corner models. The
two ordinary-composition faces agree at
their common corner because they use the same ordinary map data.
The sphere-face exterior data extend between those corners; the
isolated sphere model remains the published one. The special face
likewise retains its preselected local model, and only its exterior
perturbations require relative extension. The ordinary collar
argument supplies that extension and the pentagon interior
regularity. This completes the construction of
\cite[Sections~6--7]{KM-tri} and its identity comparison with the
counted faces fixed. Those additional families need not satisfy the smallness
condition imposed on the scalar expressions. All four assertions follow.
\end{proof}

The theorem concerns realization of the specified operations. Scalar
vanishing is obtained below by applying the uniform action estimate
to their separately computed capped indices.

\subsection{The action required by the index formula}

We finish by applying the estimate to the scalar expressions. A term
in one of these expressions counts configurations on several cobordism
pieces, with matching critical points on their common ends. Gluing
their bundle data determines a closed bundle class. Its action is the
sum of the actions on the pieces, even though a connection obtained
by splicing the solutions need not itself be anti-self-dual. This
allows us to combine the bound just proved with the closed index
calculation in Section~\ref{geo:section}.

For a closed bifold $(X,\Sigma)$ write
\begin{equation}
 I_{\mathrm{top}}(X,\Sigma)
 =-\frac32\bigl(\chi(X)+\sigma(X)\bigr)
       +\chi(\Sigma)+\frac{\nu(\Sigma)}2-\frac{\tau(\Sigma)}2.
 \label{en:top-index}
\end{equation}
Here $\nu(\Sigma)=\Sigma\cdot\Sigma$ is the self-intersection of
\cite[Definition~2.5]{KM-web}, namely half the relative Euler number of the
squared normal bundle with its canonical boundary section; $\tau$ is the
number of tetrahedral points. The uncut deformation index is
$8\kappa+I_{\mathrm{top}}$ by
\cite[Proposition~2.6]{KM-web}. This formula is additive over disconnected
components. In particular one must not replace its ambient term by
$-3(1-b_1+b^+)$ while silently changing the number of components.

Suppose a matrix-product term is represented by endpoint-matched solutions
on its marked pieces. Use the matching isomorphisms to glue the bundle data.
On a truncation, splice connections with a product collar at each matched
end; exponential convergence lets the resulting action tend to the sum of
the piece actions. This constructs a closed bundle class and gives
additivity of Chern--Weil action. Fredholm index additivity across
nondegenerate ends gives the corresponding index equation. The actual
empty Hopf factor and acyclic torus flat factors have no continuous
stabilizer or critical-manifold dimension to add to that equation.
Their product closures have zero action and zero $I_{\mathrm{top}}$.
The matching-orbit identification of Lemma~\ref{loc:matching-orbit}
preserves the exterior action and index; the two flat torus fillings
add zero action.

The spliced connection need not solve the ASD equation. The action bound is
applied to the original solutions on the pieces. Likewise, no equality
between a closed point count and the algebraic trace is used. A trace-count
identity would require the appropriate self-gluing class in the finite gauge
subgroup; omitting it can change a covering multiplicity. It cannot change
the local index or Chern--Weil integral of a given glued bundle class.
Different bundle sectors may have different actions, but then the index
equation assigns them different dimensions.

For the prescribed geometries, Proposition~\ref{geo:allterms} gives
\[
 \chi(X)+\sigma(X)=0,\qquad
 \chi(\Sigma)+\nu(\Sigma)/2-\tau(\Sigma)/2=5/2.
\]
Every constituent has one metric-family parameter. A dot imposes one real
codimension, as in \cite[Section~3.5]{KM-web}. Thus a zero-dimensional
contribution with $k$ dots must satisfy
\begin{equation}
 0=8\kappa+\frac52+1-k.
 \label{en:required-action}
\end{equation}
There is no additional parameter for each fixed ordinary factor in the
product. The sole counted parameter belongs to the one homotopy factor.

\begin{proposition}[Scalar vanishing]\label{en:vanishing}
For the normalized scalar expressions of Proposition~\ref{op:formula},
with the capped geometries and dot counts of
Proposition~\ref{geo:allterms}, one has
\[
 \alpha=\beta=\chi=0.
\]
\end{proposition}
\begin{proof}
For three dots, \eqref{en:required-action} requires $\kappa=-1/16$; for two
dots it requires $\kappa=-3/16$. Choose the data in
Theorem~\ref{en:simultaneous-data} with
$\eta+\epsilon/(32\pi^2)<1/16$.
Proposition~\ref{en:uniform-bound} rules out every matched configuration that
could contribute to any constituent. Hence each constituent count is zero
and so are their finite sums. The cap summands for $\chi$ are used inside the
fixed full expression; the argument does not require each summand to define
an independent functional on the quotient containing the secondary
operation.
\end{proof}

The scalar conclusion uses the realization theorem, the identity-normalized
formula and the capped topological calculation together. The analytic
construction supplies the small regular representatives; the fixed index
equation supplies the negative action that excludes their contributions.

%% file: latex source/sections/conclusion.tex
\section{Assembly of the proposed proof}\label{conclusion:section}

\begin{proof}[Proposed proof of Theorem~\ref{intro:main}]
Propositions~\ref{alg:finite-input} and \ref{alg:alternating} identify
the finite diagram and the three scalar tests. The local models
of Proposition~\ref{lm:perfect}, together with
Theorem~\ref{en:simultaneous-data}, supply the geometric complexes with zero differential
and compatible data for the local chain homotopies of
Proposition~\ref{loc:constructor}.

In the inverse-excision comparison, the two torus limits are
identified by the matching-orbit bijection of
Lemma~\ref{loc:matching-orbit} and the low-dimensional gluing theorem,
Proposition~\ref{en:torus-gluing}. They both give $Q_{\mathfrak a}$,
with multiplicity one. Summing the four comparison homotopies
therefore gives the geometric inverse relation used by that
construction. The nonmatching coefficient $Q_{\mathfrak b}$ is not
asserted to vanish and is not selected by either flat filling.

Proposition~\ref{loc:primitive} gives a common primitive for the two
full source boundaries. Lemma~\ref{op:primitive-lemma} transports it
to the augmented all-$L$ construction. The normalization clause of
Theorem~\ref{en:simultaneous-data} preserves the chosen local sphere
and $S^{2,1}$ models and completes the counted operation with its
boundary data fixed. Proposition~\ref{op:formula} consequently
identifies the resulting scalar expression with $\ell h([c])$
for each required source and cap.

Every constituent has the topology and dot count of
Proposition~\ref{geo:allterms}. Choose the simultaneous data with
total action error strictly less than $1/16$. Propositions~\ref{en:uniform-bound}
and \ref{en:vanishing} exclude all zero-dimensional contributions,
including matched broken products. Thus the three scalar coefficients
vanish, and \eqref{intro:reduction} gives $\dim\J(D)=64$.
\end{proof}

\subsection{Dependencies and the scope of review}

The proof has three distinct inputs beyond its formal assembly.
The matrices obtained by evaluating closed foams supply
the octahedral reduction. The actual local perfect complexes
allow homology relations to become literal chain relations.
The marked families, their normalization, and the absolute index
calculation identify the scalar counts to which the action estimate
applies. None of these roles is supplied by the numerical agreement
of the final ranks.

The simultaneous-realization argument is now included as a proof,
with its permitted perturbation space, finite marking quotients,
torus strata and choice order specified. It should be checked
together with the constructions to which it is applied.
In particular, one should follow the product Hopf
bundle through the diagonal quotient and the matching cap framings,
then through the local chain homotopies and the fixed local models
used to normalize the all-$L$ triangle. The resulting four-dimensional
constituents must
be the same ones whose signed normal data and indices are computed
in Section~\ref{geo:section}.

The local-model claims of Proposition~\ref{lm:perfect} remain a
separate substantive part of that review, especially the cubic
model at the central cube orbit. The finite extension calculation
has an independently written implementation; the entire geometric
pairing evaluator has not been independently reimplemented.
Appendix~\ref{app:computation} records these limits.

The dimension-$64$ conclusion remains provisional pending expert
examination of the complete construction. If a step of the proposed
argument fails, the finite calculation still leaves both $60$ and $64$.

%% file: latex source/sections/computation.tex
\section{Computational specification and reproducibility}\label{app:computation}

The supporting bundle is part of the finite specification of this draft.
Its contents are sufficient to run the checks without the earlier research
archives. Python~3, NumPy and SymPy are required. The manuscript can be
typeset independently with a standard \LaTeX\ installation. The command
\begin{verbatim}
python3 reproduce.py
\end{verbatim}
from the bundle root runs the checks and writes a report and transcripts
under \texttt{verification/}. It does not attempt to verify any analytic
claim in this manuscript.

\subsection{The independently reconstructed finite calculation}

The directory \texttt{support/finite/} contains the new program
\texttt{check\_finite.py}. Its inputs are exact binary arrays with
explicit inclusion, projection and quotient-lift maps. It imports no
module from the earlier implementation. In particular it neither solves
in the stored $48$-dimensional Hom basis nor restricts extension
variables by the auxiliary degree labels. All $25\cdot37=925$ entries
of $h$ are variables.

The program constructs a presentation using eleven independent exterior
edges, different from the earlier chosen generator set. The presentation
has $102$ relations: $55$ commutators, $18$ quadratic vertex relations,
$18$ cubic vertex relations, and eleven cube relations. It builds the
extension and intertwining equations directly, eliminates the extension
variables first, and projects the solution space to the $h$ coordinates.
The recorded exact results are
\begin{center}
\begin{tabular}{lrr}
\toprule
Quantity & Lower extension & Upper extension\\
\midrule
Variables & 7,548 & 12,900\\
Nonzero equations & 60,154 & 110,274\\
Rank of complete system & 6,928 & 11,868\\
Rank of constraints on $h$ & 922 & 922\\
Dimension of projected space & 3 & 3\\
\bottomrule
\end{tabular}
\end{center}
Both projected spaces equal $\iota\operatorname{Alt}_3(\F)\rho$.
The program writes its newly computed bases to
\texttt{independent\_obstruction\_bases.npz}, and checks the normal
form against them after solving the systems. It also checks the module
relations, induced subquotient maps, ranks of $s,\gamma$, the source classes
and the functionals defined by reflected foams, and all eight ranks of the alternating matrix.
A separate recursive coloring enumeration within this program gives
Tait counts $60,48,36,72$ for $D,K_0,K_1,L_1$.

The independence is precisely at the level of equation construction
and elimination from the retained matrices. It is not an independent
derivation of those matrices from gauge theory. The file
\texttt{independent\_finite\_result.json} states that scope and records
input hashes. Running the script is an exact finite calculation over
$\F$, with no floating-point rank tests or random sampling.

\subsection{Geometric matrix inputs}

The retained evaluator in \texttt{support/movies/} constructs the
closed pairing movies from their half-foam reductions. Its certificate
records local tetrahedral cancellations, disk-facet peels and residual
sphere evaluations, or the nonbipartite seam obstruction. The mathematical
evaluation rule is explained in Section~\ref{alg:section}.
Running
\begin{verbatim}
python3 verify_foam_geometry.py --dots
\end{verbatim}
within that directory checks the three Gram matrices, the two capped-map
matrices, and all stored edge operators against this evaluator.
The aggregate script also runs \texttt{check\_faces.py} to check the
facial supports. These are retained implementations. The transcripts
supplied here record the runs accompanying referee-draft version~1;
the unchanged finite checks have not been rerun merely for this
integration. They are not newly independent evaluators.

The $97$ undotted movie templates supply many matrix entries by changing
their dot decorations. Their inventory, reduction commands and basis
order are supplied in the JSON files in this directory. Binary matrix
inputs are stored in NumPy's \texttt{.npz} format; shape and basis
conventions are described in the root \texttt{README.txt} and the
manuscript. The raw file names containing the word
\texttt{combinatorial} are retained to preserve provenance; that name
does not assert a general comparison between two homology theories.

\subsection{Local and global geometric bookkeeping}

The directory \texttt{support/local\_models/} contains exact checks of
the cube axis equations, terminal-model equations, the doubled
theta/prism boundaries, and the four terminal reduction routes.
The doubled triangle is checked as a six-vertex, nine-edge prism;
its tangent calculation has eighteen variables and rank fifteen.
These checks support the explicit geometric proofs in
Section~\ref{lm:section}. They do not prove elliptic reduction or
small-perturbation compactness.

The directory \texttt{support/geometry/} contains the ordered source
and cap movies, the spherical rotation data, a check of every propagated
facial move, and the exact signed port rotation and crossing-depth
calculation. The arguments placing the foams in a common three-manifold and
constructing their normal sections remain the written proofs in Section~\ref{geo:section}.

Finally, \texttt{support/assembly/term\_assembly\_check.py} checks the
expansion of the scalar formula, with the domain and codomain of
each map, the differential of the primitive and its terminal residual,
the source and cap data, the local boundary assigned to each relation,
one-parameter and dot counts, and the rational action arithmetic.
Its catalogue counts labelled occurrences, not distinct moduli spaces.
The number of optional continuation homotopies is immaterial; the
mathematical statement is that the finite expansion is complete and
each constituent has the stated type and topological index.

\subsection{What the files do not certify}

The finite checks do not establish that every operation in the
formulas is realized by a regular marked family of metrics, that its compactification
has the asserted ends, or that all its auxiliary data can be chosen
with the required uniform bound on the perturbation error. Those are exactly the
geometric and analytic claims addressed by the written arguments in
Sections~\ref{loc:section} and~\ref{en:section}.
The supporting readiness notes record the scope of the earlier
reconstructed sections. Their historical statements of open
requirements are superseded, for this integrated proposed argument,
by the proofs now included here. They are not additional hypotheses
or additional proofs of the analytic statements.